\documentclass[a4paper,10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage[a4paper,hmargin=20mm,vmargin=17.5mm,footskip=9mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,needspace}
\usepackage{titlesec}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt plus 1pt minus 1pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt minus 1pt}{4pt plus 1pt minus 1pt}
\titlespacing*{\subsubsection}{0pt}{8pt plus 1pt minus 1pt}{3.5pt plus 1pt minus 1pt}
\usepackage[dvipsnames]{xcolor}
\definecolor{ink}{RGB}{22,69,101}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Shutao Bi},pdftitle={Categorical Reconstruction for Complete Intersections}]{hyperref}
\usepackage{bookmark}
\usepackage{accsupp}
\newcommand{\copyrelation}[2]{\BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}
\let\mathnotin\notin
\let\mathne\ne
\renewcommand{\notin}{\copyrelation{2209}{\mathnotin}}
\renewcommand{\ne}{\copyrelation{2260}{\mathne}}
\renewcommand{\mapsto}{\copyrelation{21A6}{\mapstochar\rightarrow}}
\renewcommand{\longmapsto}{\copyrelation{27FC}{\mapstochar\longrightarrow}}
\renewcommand{\hookrightarrow}{\copyrelation{21AA}{\lhook\joinrel\rightarrow}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\HH}{\operatorname{HH}}

\newcommand{\Dsg}{\mathrm D_{\mathrm{sg}}}
\newcommand{\m}{\mathfrak m}

\newcommand{\red}{\mathrm{red}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\RHom}{\mathrm R\!\operatorname{Hom}}
\newcommand{\RG}{\mathrm R\Gamma}
\newcommand{\hyp}{\mathbb H}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Ann}{Ann}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}

\AtBeginDocument{%
  \setlength{\topsep}{5pt plus 1.5pt minus 1pt}%
  \setlength{\partopsep}{1pt plus .5pt minus .5pt}%
  \setlength{\abovedisplayskip}{5pt plus 1.5pt minus 2pt}%
  \setlength{\belowdisplayskip}{5pt plus 1.5pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{1pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\jot}{2.4pt}}
\newcommand{\n}{\mathfrak n}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\K}{\mathcal K}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\Db}{\mathrm D^b}
\newcommand{\op}{\mathrm{op}}
\newcommand{\CC}{\operatorname{CC}}
\newcommand{\Lt}{\otimes^{\mathbf L}}
\newcommand{\hlim}{\operatorname*{holim}}
\newcommand{\cech}{\check{\mathcal C}}
\newcommand{\Com}{\mathsf{Com}}
\newcommand{\Ger}{\mathsf{Ger}}
\newcommand{\Br}{\mathsf{Br}}
\newcommand{\Cin}{C_\infty}
\DeclareMathOperator{\Map}{Map}

\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Cone}{Cone}
\newcommand{\Op}{\mathsf T}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Cat}{\mathcal C}
\newcommand{\V}{\mathcal V}
\newcommand{\p}{\mathfrak p}
\newcommand{\gen}[1]{\langle #1\rangle}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Thick}{Thick}
\DeclareMathOperator{\Spcl}{Spcl}
\DeclareMathOperator{\ecodim}{ecodim}
\newcommand{\Ze}{\mathsf Z}
\newcommand{\Gam}{\Gamma}
\newcommand{\sn}{\mathrm{sn}}
\newcommand{\rfr}{\mathfrak r}
\newcommand{\q}{\mathfrak q}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Frac}{Frac}

\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\proj}{proj}
\newcommand{\sEnd}{\underline{\operatorname{End}}}
\newcommand{\CM}{\underline{\mathrm{CM}}}
\newcommand{\der}{\simeq_{\mathrm{der},k}}

\title{Categorical Reconstruction for Complete Intersections}
\author{Shutao Bi}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup\centering
  {\LARGE\bfseries \@title\par}
  \vspace{4pt}
  {\large \href{https://shutaobi.github.io/}{\textcolor{black}{\@author}}\par}
  \vspace{1pt}
  {\small Shandong University\enspace$\cdot$\enspace\href{mailto:shutaobi@mail.sdu.edu.cn}{\texttt{shutaobi@mail.sdu.edu.cn}}\par}
  \endgroup}
\makeatother

\renewenvironment{abstract}{%
  \par\small\smallskip
  \leftskip=1.7em\rightskip=1.7em\relax
  \noindent\textbf{Abstract.}\enspace\ignorespaces
}{\par}
\begin{document}
\maketitle
\begin{abstract}
Let $R$ be a complete local complete intersection over $\C$ of embedding codimension at least two. We prove that the $\C$-linear dg Morita class of its singularity category determines $R$ among complete noetherian local $\C$-algebras with residue field $\C$. The singularity need not be isolated. We recover from Hochschild cochains the Tjurina module on the scheme defined by the maximal Jacobian minors. For a singular ring $S$, even a dg embedding of its singularity category into that of $R$ forces $S\cong R$. If $S$ has embedding codimension at least two, it suffices to embed the subcategory generated by its residue field. For isolated hypersurfaces of fixed odd dimension we recover the ring from the ordinary derived equivalence class of the stable endomorphism algebra of a cluster tilting object. This gives a proof of the Donovan--Wemyss conjecture for contractions of curves to a point.
\end{abstract}

\section{Introduction}\label{sec:intro}

Does the dg singularity category of a complete intersection determine its complete local ring? We ask this without marking the residue field or fixing the dimension. Only one of the two rings will be assumed to be a complete intersection of embedding codimension at least two.

Let $k=\C$. By a complete local ring we mean a commutative noetherian local $k$-algebra with residue field $k$, complete for the maximal ideal topology. We take ring isomorphisms over $k$. For such a ring $Q$ write
\[
               \D_Q=\Db_{\mathrm{dg}}(\mathrm{mod}_{\mathrm{fg}}Q)/
                         \Perf_{\mathrm{dg}}(Q)
\]
for its $k$-linear, $\Z$-graded dg singularity category and put $\ecodim Q=\dim_k(\m_Q/\m_Q^2)-\dim Q$.

\begin{theorem}\label{thm:unmarked}
Let $R$ be a complete local complete intersection of embedding codimension at least two and let $S$ be any complete local ring. Then
\[
                  \D_R\simeq_{\mathrm{Morita},k}\D_S
                  \quad\Longleftrightarrow\quad R\cong S .
\]
\end{theorem}

The theorem includes Artinian complete intersections and rings with a positive-dimensional singular locus. The equivalence need not identify an action of the local ring or a choice of cohomology operators. In codimension one, Kn\"orrer periodicity identifies the dg singularity categories of $f$ and $f+uv$ although the dimensions differ by two \cite{Knorrer,Kalck}.

How much of the equivalence do we need? Keep $R,S$ as in Theorem~\ref{thm:unmarked} and put $b=\ecodim R$, $a=\ecodim S$. For any complete local ring $Q$ let
\[
        \Dsg(Q)=H^0(\D_Q),\qquad D_Q=\Dsg(Q)^\natural,\qquad
        P_Q=\gen{k_Q}_{D_Q}.
\]
Here $(-)^\natural$ is idempotent completion and $\gen{-}$ denotes thick closure. We call $P_Q$ the closed-point category. In the dg category of perfect $\D_Q$-modules, whose homotopy category is $D_Q$ \cite[Corollary~3.7]{KellerDG}, let $\Pp_Q$ be the full dg subcategory on $P_Q$.

A triangle functor is an additive exact functor, with no linearity assumption. A dg embedding is a $k$-linear dg quasi-functor on perfect dg modules inducing a fully faithful triangle functor. We require no adjoint and write $\im F$ for the essential image.

\begin{theorem}\label{thm:ambient}
Let $S$ be singular. Every fully faithful triangle functor $D_S\to D_R$ is an equivalence. A dg embedding $\D_S\to\D_R$ exists if and only if $S\cong R$, and every such embedding is a dg Morita equivalence.
\end{theorem}

\Needspace{7\baselineskip}
We can also restrict the domain of the functor to $P_S$, leaving the image of $k_S$ unspecified.

\begin{theorem}\label{thm:point}
Suppose $a\ge2$. If $F:P_S\to D_R$ is a fully faithful triangle functor, then $S$ is a complete intersection and
\[
          a=b,\qquad \dim S=\dim R,\qquad \im F=P_R .
\]
A dg embedding $\Pp_S\to\D_R$ exists if and only if $S\cong R$.
\end{theorem}

A regular source has zero singularity category, which explains the hypothesis in Theorem~\ref{thm:ambient}. In Theorem~\ref{thm:point} even a singular hypersurface can give an exception. For example, the rings
\[
        R=k[[s,x,y]]/(x^2,y^2),\qquad S=k[[s,t,u,v]]/(uv)
\]
admit a dg embedding $\Pp_S\to\D_R$ although $\dim R=1$ and $\dim S=3$. In Section~\ref{sec:geometry} we construct this embedding and describe all possible images for a hypersurface source.

\subsection{Which scheme and which sheaf?}

For isolated hypersurfaces Hua--Keller \cite[Theorem~5.9]{HK} recover the Tjurina algebra from the dg singularity category and apply formal Mather--Yau in fixed dimension. See \cite[\S1]{MY} for the analytic theorem and \cite[Proposition~2.1]{GP} for formal power series. Kalck \cite[Theorem~1.4]{Kalck} determines the ambiguity in the dimension. Bi \cite[Theorem~A]{Bi} treats arbitrary hypersurfaces up to Kn\"orrer stabilization, even from the closed-point dg category.

In embedding codimension at least two, Puthenpurakal \cite[Theorems~1.1 and~1.4(1)]{Put} recognizes complete intersections, their codimension and their dimension under a triangle equivalence of stable maximal Cohen--Macaulay categories of Henselian Gorenstein rings. In Section~\ref{sec:growth} we show how to dispense with the Gorenstein hypothesis on $S$.

Choose a minimal presentation $R=k[[x_1,\ldots,x_n]]/(f_1,\ldots,f_b)$ and write $J=(\partial_i f_a)_{a,i}$. Our aim is to recover the pair
\begin{equation}\label{eq:target}
 A_f=R/I_b(J),\qquad T_f=\coker(J:R^n\longrightarrow R^b).
\end{equation}
The maximal minors of $J$ define the singular scheme $\Spec A_f$, on which the Tjurina module $T_f$ is a coherent sheaf. Liu--Zeng \cite[Theorem~1.1]{LZ} construct a finite cover of the reduced singular locus from a dg category. Here the scheme structure matters. In Section~\ref{sec:algebra} we recover the equations from \eqref{eq:target} by contact equivalence. We then exhibit a family in which replacing $\Spec A_f$ by the scheme-theoretic support of $T_f$ loses a parameter.

The equations give degree-two operators $t_1,\ldots,t_b$ in the Koszul model \cite[\S A3, Theorem~2]{Kontsevich}. Let $\K_f$ be the Koszul complex of $t^tJ$ on $\PP_R^{b-1}$. The two groups
\[
            \mathbb H^0(\K_f)=A_f,\qquad
            \mathbb H^0(\K_f(1))=T_f
\]
occur in weights zero and one of $H^0(Z_f)$ and $H^2(Z_f)$ respectively, for a commutative dg algebra $Z_f$ of derived sections. This use of projective Koszul complexes goes back to Buchweitz \cite{Buch92}, who credits J.~Mauji's thesis. Even for a product of two nodes, other twists contribute in the same degrees. An equivalence of dg categories gives us no preferred grading by twists.

We map $Z_f$ to a fixed square-zero extension on the punctured plane. Intersecting the kernels of all these maps on cohomology recovers two quotients, the cotangent space of $A_f$ and the space of minimal generators of $T_f$. This forces surjections of the complete pairs in both directions and hence an isomorphism. Section~\ref{sec:cech} gives the argument. Sections~\ref{sec:hk}--\ref{sec:assembly} construct $Z_f$ from the Hochschild cochains of either $\D_R$ or $\Pp_R$ and prove Theorems~\ref{thm:unmarked} and~\ref{thm:ambient}. Section~\ref{sec:excess} describes the other weights on the completed diagonal.

\subsection{Why the two embedding questions differ}

For the whole category the triangulated assertion of Theorem~\ref{thm:ambient} follows from two results on strong generators. Aihara--Takahashi \cite[Corollary~5.3]{AT} give a strong generator of $D_S$. Mifune \cite[Corollary~3.3(2)]{Mif} proves that every nonzero strongly generated thick subcategory of $D_R$ equals $D_R$. This argument breaks down at the closed point. If a complete intersection $S$ has a nonmaximal singular prime $\p$, every object of $P_S$ vanishes at $\p$, whereas $S/\p$ survives there. Thus $P_S$ is proper and, by Mifune's result applied to $S$, has no strong generator.

To prove Theorem~\ref{thm:point} we must show that $F(k_S)$ generates $P_R$. Growth of morphism spaces first gives $a\le b$. For $a\ge2$, Auslander--Reiten duality gives $\dim S=\dim R$. When $a=b$, the criterion of Liu--Pollitz \cite[Theorem~3.1]{LP} gives generation. Suppose $2\le a<b$. In Section~\ref{sec:operators} we use the stable cohomology algebra of $k_S$ to show that the support of $F(k_S)$ is a linear $a$-plane. A linear equation $v$ normal to this plane acts nilpotently on $F(k_S)$.

For each $q$ we construct an object in the image on which $v$ has nilpotence order at least $q$. Two independent parameters on the plane give a uniform bound on the nilpotence order of elements of $\m_S$ on morphisms from $k_R$ in high degrees. Taking Koszul complexes on fixed powers of generators of $\m_S$ then gives a uniform bound for $v$ on the same spaces. This contradiction proves $a=b$ without using a dg lift.

\subsection{Reconstruction from an ordinary algebra}\label{sec:ordinary-intro}

For an isolated hypersurface the closed-point category is the entire singularity category. Can one replace the dg category in the reconstruction problem by one ordinary finite-dimensional algebra?

Write $\CM(Q)$ for the stable category of finite maximal Cohen--Macaulay modules and $\sEnd_Q$ for endomorphisms modulo maps through finite free modules. Write $\add M$ for the summands of finite sums of $M$. In the categories below an object $M$ is cluster tilting if $\add M=\{Y:\Hom_{\CM(Q)}(M,Y[1])=0\}$. For finite-dimensional algebras $A,B$ write $A\der B$ if their bounded derived categories of finite right modules are $k$-linearly triangle equivalent.

\begin{theorem}\label{thm:stable}
Let $Q$ and $Q'$ be isolated complete local hypersurface singularities of the same odd dimension. Suppose that $M\in\CM(Q)$ and $M'\in\CM(Q')$ are cluster tilting objects. Then
\[
              \sEnd_Q(M)\der\sEnd_{Q'}(M')
                         \quad\Longleftrightarrow\quad Q\cong Q'.
\]
\end{theorem}

Given a derived equivalence, Rickard's theorem \cite[Theorem~6.4]{Rickard} realizes the second algebra as the endomorphism algebra of a tilting complex over the first. We realize this algebra, up to Morita equivalence, by a cluster tilting object over $Q$ for complexes of arbitrary length. The derived Auslander--Iyama correspondence \cite[Theorem~A]{JM} recovers the dg category. Theorem~\ref{thm:puncture} for one equation then gives the Tjurina algebra.

No grading or period is given. Kn\"orrer periodicity explains the fixed dimension. Corollary~\ref{cor:curve-point} recovers the reduction of Jasso, Keller and Muro \cite{JKM} in their proof of the Donovan--Wemyss conjecture.

\subsection{The geometry of the triangulated category}

Every object of $P_R$ vanishes off the closed point. Yet the nonnegative even graded centre of $P_R$ modulo nilpotents is a finite subintegral extension of $(\Sym_{A_f}T_f)_{\red}$ by Theorem~\ref{thm:subintegral}. This recovers the polarized projectivized singular scheme up to seminormalization, including the directions over all singular primes. In Section~\ref{sec:support} we show that dg equivalences preserve quadratic ranks on the closed fibre and determine the image of the action for diagonal quadrics.

We use cohomological shifts $X[j]^i=X^{i+j}$. A finite module is a finitely generated module. We differentiate formal power series continuously and take Hochschild cochains algebraically over $k$.

\section{The closed point and the complete intersection property}\label{sec:growth}\label{sec:recognition}

An equivalence need not send the residue field to the residue field. We first recognize the thick subcategory it generates and then compare the growth of morphism spaces inside this subcategory. Write $\End^i(X)=\Hom(X,X[i])$ and $\End(X)=\End^0(X)$. Unless we specify another field, dimensions of vector spaces are over $k$.

The following criterion is due to Matsui \cite[Lemma~4.5]{Mats} under Buchweitz's equivalence. Matsui asks that the endomorphism ring be right Artinian. For a finite algebra $E$ over $Q$ this is equivalent to $\dim_k E<\infty$. Indeed, stabilization of the right ideals $\m_Q^iE$ and Nakayama's lemma give $\m_Q^iE=0$ for $i\gg0$.

\begin{lemma}\label{lem:finite}
If $Q$ is Gorenstein then
\[
               P_Q=\{X\in D_Q:\dim_k\End(X)<\infty\}.
\]
Each $\Hom(X,Y[i])$ for $X,Y\in P_Q$ is finite dimensional.
\end{lemma}
\begin{proof}
Buchweitz's equivalence \cite{Buch}, in the form of \cite[Proposition~4.8, Theorem~4.11 and Remark~4.13(1)]{CW}, identifies $\Dsg(Q)$ with the stable category of finite maximal Cohen--Macaulay modules. Stable morphism spaces are quotients of finite $Q$-modules. We explain why passing to $D_Q$ adds no objects up to isomorphism.

The endomorphism ring $E$ of a finite $Q$-module is semiperfect. Indeed $E$ is $\m_Q$-adically complete, $\m_Q E$ lies in its radical and $E/\m_Q E$ is Artinian. To lift an idempotent modulo $\m_Q E$, iterate $u\mapsto3u^2-2u^3$. If $u^2-u\in\m_Q^r E$, the new error lies in $\m_Q^{2r}E$. Finite modules therefore decompose into summands with local endomorphism rings. The maximal Cohen--Macaulay condition passes to summands, and the stable quotient takes a local endomorphism ring to a local ring or to zero. The stable category is thus Krull--Schmidt and idempotent complete \cite[Corollary~4.4]{Krause}.

In $D_Q$ each $\Hom(k_Q,k_Q[i])$ is a finite $Q$-module killed by $\m_Q$. Closing under shifts, cones and summands in each variable gives the asserted finiteness for $P_Q$.

Conversely, suppose $\End(X)$ is finite dimensional. It has finite length over $Q$, so $\m_Q^s\id_X=0$ for some $s$. Choose generators $x_1,\ldots,x_e$ of $\m_Q$. Tensor $X$ with the Koszul complex on $x_1^s,\ldots,x_e^s$. This operation descends to $D_Q$ since the Koszul complex is perfect. At each step multiplication by $x_i^s$ is the tensor product of the zero map on $X$ with the preceding Koszul factors. Each cone therefore splits, and $X$ is a summand of the result. Tensoring a bounded finite representative of $X$ with this Koszul complex gives finite-length cohomology. Hence the result belongs to $P_Q$ and so does $X$. Compare Takahashi \cite[Corollary~2.6]{Taka} for maximal Cohen--Macaulay modules free off the closed point.
\end{proof}

\subsection{Recognizing a Gorenstein ring}

A fully faithful triangle functor can transport the scalars on a morphism space to a second $k$-action on the target. We need to know when the two dimensions agree.

\begin{lemma}\label{lem:two-fields}
Let $V$ be a finite module over a complete local ring $Q$ as above. Give $V$ a second $k$-vector space structure by a unital ring map $\sigma:k\to\End_Q(V)$. If $\dim_{\sigma}V$ is at most countable, both $k$-dimensions of $V$ are finite and equal.
\end{lemma}
\begin{proof}
Suppose $V$ has infinite length. Nakayama's lemma gives $\m_Q^iV\ne\m_Q^{i+1}V$ for all $i\ge0$. Choose $v_i\in\m_Q^iV\setminus\m_Q^{i+1}V$. Completeness gives a $\sigma$-linear injection
\[
          k^{\mathbb N}\longrightarrow V,\qquad
                 (a_i)_{i\ge0}\longmapsto\sum_{i\ge0}\sigma(a_i)v_i .
\]
Each $\sigma(a)$ is continuous by $Q$-linearity, and the first nonzero coefficient acts invertibly on the corresponding filtration quotient. The sequences $(\lambda^i)_{i\ge0}$ for $\lambda\in k^\times$ are linearly independent by the Vandermonde determinant. This contradicts countable dimension. Thus $V$ has finite length.

For its original scalar action $V$ is now finite dimensional. Since $k$ is algebraically closed, the commuting operators $\sigma(k)$ preserve a full flag. On each one-dimensional quotient the second action is given by a field embedding $\tau:k\to k$. Suppose $z\in k\setminus\tau(k)$. Then $z$ is transcendental over the algebraically closed field $\tau(k)$. The elements $1/(z-a)$ for $a\in\tau(k)$ are linearly independent over $\tau(k)$, as we see by clearing denominators and evaluating the resulting polynomial identity at each of the chosen $a$'s. This quotient would have uncountable dimension for the second action. Thus each $\tau$ is surjective, and each factor of the flag has dimension one for both actions.
\end{proof}

Kalck \cite[Theorem~2.1]{Kalck} uses Hom-finiteness to recognize isolated Gorenstein singularities. For a general complete local ring $S$, a single negative self-extension group of $k_S$ distinguishes the Gorenstein case. In degree $-2$ the two ordinary Ext groups adjacent to the singular term in Chen--Wang \cite[Corollary~4.4]{CW} vanish. Their exact sequence and the bounded cohomology formula of Avramov--Veliche \cite[Lemma~1.3.3 and Theorem~6.1]{AV} give
\begin{equation}\label{eq:countable}
\begin{aligned}
 \Hom_{D_S}(k_S,k_S[-2])
 &\cong H^{-1}\big(\RHom_S(k_S,S)\Lt_S k_S\big)\\
 &\cong\bigoplus_{i\ge0}\Ext_S^i(k_S,S)\otimes_k\Tor^S_{i+1}(k_S,k_S).
\end{aligned}
\end{equation}
For the second isomorphism take an injective resolution $I$ of $S$ and a free resolution $G$ of $k_S$ in nonpositive degrees. Since $\m_S$ kills $\Hom_S(k_S,I)$, the tensor product is represented by $\Hom_S(k_S,I)\otimes_k(k_S\otimes_S G)$, with direct sums along the diagonals.

If $S$ is not Gorenstein, its Bass numbers are nonzero in every degree above its depth \cite[\S6.2]{AV}. Moreover $S$ is singular, so the minimal free resolution of $k_S$ has a nonzero term in every nonpositive degree. The sum in \eqref{eq:countable} then has infinitely many nonzero finite-dimensional summands. Thus $\End^{-2}(k_S)$ has countably infinite dimension. For a Gorenstein ring this dimension is finite by Lemma~\ref{lem:finite}.

\begin{proposition}\label{prop:recognition}
Let $Q,Q'$ be complete local rings with $D_Q\simeq D_{Q'}$ as triangulated categories. If $Q$ is Gorenstein so is $Q'$. If $Q$ is a complete intersection of embedding codimension at least two then $Q'$ is a complete intersection of the same embedding codimension and dimension.
\end{proposition}
\begin{proof}
Let $F:D_{Q'}\to D_Q$ be an equivalence. If $Q$ is Gorenstein, $\End^{-2}(F(k_{Q'}))$ is finite over $Q$ by Buchweitz's equivalence. Precomposition by the images of scalars on $k_{Q'}$ gives a second $k$-action by $Q$-linear maps. If $Q'$ were not Gorenstein, \eqref{eq:countable} for $S=Q'$ would give countably infinite dimension for this action, contrary to Lemma~\ref{lem:two-fields}. We can therefore identify both categories with stable categories of maximal Cohen--Macaulay modules, as in Lemma~\ref{lem:finite}. Both rings are Henselian. For a complete intersection $Q$ of embedding codimension at least two, Puthenpurakal \cite[Theorems~1.1 and~1.4(1)]{Put} now gives the remaining assertions.
\end{proof}

\subsection{Growth at the closed point}

We return to the notation of the introduction. Let $R$ be a complete intersection of embedding codimension $b\ge2$ and put $a=\ecodim S$. The argument with the negative self-extension group applies to a functor defined just on $P_S$.

\begin{proposition}\label{prop:growth}
Let $S$ be singular and suppose there is a fully faithful exact functor $F:P_S\to D_R$ of triangulated categories, with no linearity assumption. Then $S$ is a complete intersection and $1\le a\le b$. The essential image of $F$ is $\gen{M}\subseteq P_R$, where $M=F(k_S)$.
\end{proposition}
\begin{proof}
For every $i$, precomposition by $F(\lambda\id_{k_S})$ for $\lambda\in k$ defines a second scalar action on the finite $R$-module $\End^i(M)$ by $R$-linear maps. Full faithfulness and the shift isomorphism identify this vector space with $\End^i(k_S)$ over its original field.

If $S$ were not Gorenstein, \eqref{eq:countable} would give countably infinite dimension for the second action on $\End^{-2}(M)$, contrary to Lemma~\ref{lem:two-fields}. Hence $S$ is Gorenstein. Lemma~\ref{lem:finite} now gives finiteness of every $\End^i(k_S)$. Applying Lemma~\ref{lem:two-fields} in each degree yields
\[
                    \dim_k\End^i(M)=\dim_k\End^i(k_S)
\]
for the original scalars. In particular $M\in P_R$. The image of $F$ is thick by full faithfulness and idempotent completeness of the source. Since $P_S=\gen{k_S}$, the image is $\gen{M}$.

To compare these dimensions with Betti numbers, let $Q$ be Gorenstein and write $\bar N$ for the image of $N\in\Db(\mathrm{mod}\,Q)$ in $D_Q$. The quotient functor induces an isomorphism
\begin{equation}\label{eq:tail}
 \Ext_Q^i(k_Q,N)\ \xrightarrow{\ \sim\ }\ \Hom_{D_Q}(k_Q,\bar N[i])
                          \qquad(i\gg0).
\end{equation}
Indeed $\RHom_Q(k_Q,Q)\simeq k_Q[-\dim Q]$, so the evaluation term $\RHom_Q(k_Q,Q)\Lt_Q N$ of Chen--Wang \cite[Theorem~4.3]{CW} is bounded above. For $N=k_Q$ all $i>\dim Q$ suffice.

We use the growth argument of Puthenpurakal \cite[Corollary~4.2 and Theorem~4.3]{Put}, cf.\ Lank \cite[Proposition~1.3]{Lank} for proper schemes. By Tate's formula \cite{Tate} the Poincar\'e series of $k_R$ is $(1+t)^{\dim R}/(1-t)^b$, cf.\ \cite[proof of Theorem~6.7]{AV}. It follows that $\dim_k\End^i(k_R)=O(i^{b-1})$. The long exact sequences in the two variables extend this bound to $\dim_k\Hom(X,Y[i])$ for all $X,Y\in P_R$. Taking $X=Y=M$ and using \eqref{eq:tail} for $S$ bounds the Betti numbers of $k_S$ by $O(i^{b-1})$. Gulliksen's criterion \cite[Theorem~2.3]{Gul}, in the quantitative form of Avramov \cite[Remark~8.1.1(2) and Theorem~8.1.2]{Avr}, gives the complete intersection property and $a\le b$. Since $S$ is singular we have $a\ge1$. Tate's formula over $S$ now shows that
\begin{equation}\label{eq:growth}
              \dim_k\End^i(M)\ \text{is not }O(i^{a-2}).
\end{equation}
\end{proof}

\begin{corollary}\label{cor:dimension}
Under the hypotheses of Proposition~\ref{prop:growth}, if $a\ge2$ then $\dim S=\dim R$.
\end{corollary}
\begin{proof}
For a Gorenstein ring $Q$ of dimension $d$ and $X\in P_Q$ put $h_X(i)=\dim_k\End^i(X)$. A maximal Cohen--Macaulay representative of $X$ is free off the closed point \cite[Lemma~4.5]{Mats}. Indeed $k_Q$ vanishes after localization there, so the representative becomes perfect and hence free. Auslander--Reiten duality in the form of Celikbas--Takahashi \cite[Corollary~3.5]{CT} gives
\[
                         h_X(i)=h_X(d-1-i)
                    \qquad (i\in\Z).
\]
Here stable morphisms in all shifts compute Tate cohomology, and Matlis duality preserves the length of finite-length modules. The formula also holds for $d=0$.

The two reflections of the same sequence $h_{k_S}=h_M$ compose to translation by $\dim R-\dim S$. A nonzero period would make this sequence bounded. Tate's formula excludes boundedness for $a\ge2$. Compare Puthenpurakal's use of Auslander--Reiten triangles under a stable equivalence \cite[\S6]{Put}.
\end{proof}

\subsection{The whole singularity category}
For a functor defined on $D_S$ we can prove essential surjectivity at once. Recall that a strong generator is an object from which all objects can be obtained by shifts, finite sums, summands and a uniformly bounded number of successive extensions. Its existence is equivalent to finite Rouquier dimension.

\begin{proposition}\label{prop:dense}
Suppose $R'$ is any complete local complete intersection and $S$ is singular. Every fully faithful triangle functor $D_S\to D_{R'}$ is an equivalence.
\end{proposition}
\begin{proof}
Aihara--Takahashi \cite[Corollary~5.3]{AT} give a strong generator of $\Dsg(S)$ since $S$ is complete, contains a field and has perfect residue field. The same bound works after taking summands. The image of $D_S$ is thick by full faithfulness and idempotent completeness, and nonzero since $k_S$ has infinite projective dimension. It has finite Rouquier dimension. By Lemma~\ref{lem:finite} the target is $\Dsg(R')$. Mifune \cite[Question~1.1, Theorem~1.3(2) and Corollary~3.3(2)]{Mif} proves that over a Henselian local complete intersection every nonzero thick subcategory of finite Rouquier dimension equals the whole singularity category. This applies to the complete ring $R'$.
\end{proof}

\section{The singular scheme and the Tjurina module}\label{sec:algebra}

Proposition~\ref{prop:recognition} reduces Theorem~\ref{thm:unmarked} to comparing two complete intersections. We first show how the pair \eqref{eq:target} determines the equations up to contact equivalence.

Let $R$ be a complete intersection of dimension $d$ and embedding codimension $c$. In this section and Section~\ref{sec:cech} we assume $c\ge2$. The Hochschild comparisons in Sections~\ref{sec:hk} and~\ref{sec:quot} also apply when $c=1$. Lifting a basis of $\m_R/\m_R^2$ gives a minimal presentation
\[
 P=k[[x_1,\ldots,x_n]],\quad \n=(x_1,\ldots,x_n),\quad
 R=P/(f_1,\ldots,f_c),\quad d=\dim R=n-c.
\]
The entries of the column $f=(f_1,\ldots,f_c)^t$ form a regular sequence in $\n^2$. Write $J=(\partial_i f_a)_{a,i}$ both for the formal Jacobian over $P$ and for its reduction over $R$. The conormal complex $[R^c\xrightarrow{J^t}R^n]$ in degrees $-1,0$ has zeroth cohomology $\widehat\Omega^1_{R/k}$, the module of continuous differentials. The $d$th Fitting ideal of this module is $I_c(J)R$, cf.\ Iyengar--Takahashi \cite[Example~3.3]{IT}. The first cohomology of the dual complex is $T_f$.

\subsection{Vector fields fixing the origin}

For isolated analytic complete intersections Gaffney--Hauser \cite[Part~I, \S2]{GH} recover the germ from the Tjurina module over the ambient ring, up to a change of coordinates. See Buchweitz--Flenner \cite[Corollary~4.4.6]{BF} for this formulation. In the general case we use vector fields vanishing at the origin. To distinguish their image under $J$ from the image of all vector fields, put
\[
 \begin{array}{ll}
 N=(f)P^c+JP^n, & N^0=(f)P^c+\n JP^n,\\
 I=(f)+I_c(J), & L=\Ann_P(P^c/N).
 \end{array}
\]
Thus $A_f=P/I$ and $T_f=P^c/N$. Put $B_f=P/L$ and $A_f^\sharp=P/(I+\n L)$. The ring $B_f$ acts faithfully on $T_f$. An isomorphism of pairs consists of a unital $k$-algebra isomorphism and a module isomorphism semilinear over it.

\begin{proposition}\label{prop:contact}
The isomorphism class of $(A_f,T_f)$ determines $R$. In fact $(A_f^\sharp,T_f)$ suffices.
\end{proposition}
\begin{proof}
Let $D$ be a maximal square submatrix of $J$. Its adjugate has entries in $\n^{c-1}\subseteq\n$, so $(\det D)P^c\subseteq\n JP^n$. In particular $I\subseteq L$ and $A_f^\sharp=A_f/\m_{A_f}\Ann_{A_f}T_f$. Since $LP^c\subseteq N$, the same calculation gives
\begin{equation}\label{eq:pointed}
 N^0=IP^c+\n N=(I+\n L)P^c+\n N .
\end{equation}
In particular we can recover $N^0$ from $N$ and the ideal defining $A_f^\sharp$ in $P$.

Suppose $(A_f^\sharp,T_f)\cong(A_g^\sharp,T_g)$. The inclusions $I+\n L\subseteq\n^2$ and $N\subseteq\n P^c$ show that the two algebras have embedding dimension $n$ and the two modules require $c$ generators. Lift the images of the variables to the second power series ring. The substitution has invertible linear part. It induces the given algebra isomorphism, since a local homomorphism is continuous. We can therefore identify the ambient rings and the two ideals defining $A^\sharp$.

The module isomorphism is now $P$-linear. Lifting the images of the standard generators gives a matrix in $\GL_c(P)$ since the images form a basis modulo $\n$. This matrix carries $N_f$ onto $N_g$ and hence $N_f^0$ onto $N_g^0$ by \eqref{eq:pointed}.

Thus the two tangent quotients $P^c/N^0$ for contact equivalence fixing the origin are isomorphic over the chosen ambient coordinate change. This is the hypothesis of Kerner's formal contact criterion \cite[Theorem~7.1(1)]{Kerner}. We include the pencil argument, following Gaffney--Hauser \cite[Part~I, \S2]{GH} and Kerner.

The chain rule transports $N_f^0$ under a change of variables, and the product rule gives $N_{Uf}^0=UN_f^0$ for $U\in\GL_c(P)$. We may thus assume $N_f^0=N_g^0=N_0$ inside $P^c$. Put $F=f+t(g-f)$. The columns $F_a e_b$ and $x_i\partial_j F$ lie in $N_0[t]$. At $t=0$ and $t=1$ their images span $N_0/\n N_0$. In a basis of this vector space take the greatest common divisor $h(t)$ of the maximal minors of the matrix of these columns. Then $h(0)h(1)\ne0$. Over $k[t,1/h]$ the minors generate the unit ideal. Nakayama's lemma for the ideal $(x)$ of $P'=k[t,1/h][[x]]$ shows that the columns generate $N_0P'$. Since $g-f\in N_0$, we can write
\[
 \partial_t F=J_F v+UF,\qquad v\in(x)(P')^n,\quad U\in\End_{P'}((P')^c).
\]

Choose a piecewise smooth path from $0$ to $1$ in $\C\setminus V(h)$. The operators $D=\partial_t-\sum_i v_i\partial_i$ on the ring and $D-U$ on the free module preserve every power of $(x)$. On each finite jet the horizontal sections along our path solve linear ordinary differential equations. The Leibniz rule and uniqueness of solutions make parallel transport an algebra isomorphism on the ring and a semilinear isomorphism on the module. These isomorphisms commute with truncation. Since $(D-U)F=0$, the module transport takes $f$ to $g$. Passing to the inverse limit gives a formal change of coordinates and an invertible change of generators, hence an isomorphism of complete local rings.
\end{proof}

The maximal ideal kills the kernel of $A_f^\sharp\to B_f$. Can we discard this kernel as well? We give an example in which the kernel has dimension one and the extension varies in a family.

\subsection{A parameter lost by the faithful action}\label{sec:examples}

In this family $a,b$ denote nonzero scalars. We use two copies of the same plane curve, with equations $H$ and $G$. Put
\[
 h(X,Y)=X^5+Y^5+X^3Y^3,\qquad H=h(x,y),\quad G=h(u,v),
\]
\[
 R_a=k[[x,y,u,v,z,t]]/(H-z^6,(a+t)G-z^6).
\]
The initial forms of the two equations involve disjoint sets of variables and form a regular sequence. Hence $R_a$ is a complete intersection of dimension four. The Jacobian minor on $z,t$ is $-6z^5G$, a unit where $z$ is invertible. On $z=0$ the rows have disjoint supports, and the initial forms of the two partials of $h$ cut out the origin set-theoretically. Thus the reduced singular locus is the union of the reductions of $V(z,x,y,G)$ and $V(z,u,v,H)$, both of dimension two.

\begin{proposition}\label{prop:family}
The pairs $(B_f,T_f)$ are isomorphic for all $a$. The sixth jet of $A_f^\sharp$ determines $a$ up to inversion, and $R_a\simeq R_b$ if and only if $b=a$ or $b=a^{-1}$.
\end{proposition}
\begin{proof}
Write $f$ for the displayed equations of $R_a$ and put $D_1=(H_x,H_y)$, $D_2=(G_u,G_v)$. The $t$-column of $J$ gives $G e_2\in N$, so the second equation gives $z^6e_2\in N$. The $z$-column gives $z^5(e_1+e_2)\in N$, whence $z^6e_1\in N$ as well. Substitution gives
\[
 N=(H,G,z^6)P^2+D_1e_1+D_2e_2+Pz^5(e_1+e_2).
\]
Thus $N$, and with it the pair $(B_f,T_f)$, is independent of $a$. To determine how much larger $A_f^\sharp$ is, we compute
\[
 L=(H,G,z^6)+D_1D_2+z^5(D_1+D_2).
\]
Indeed, work modulo $(H,G,z^6)$ and compare coefficients of $z$. Below degree five the annihilator is $D_1\cap D_2=D_1D_2$. To see the equality, truncate the two curve rings separately modulo powers of their maximal ideals and truncate $k[[t]]$ as well. In the tensor product of these finite-dimensional spaces, the two ideals act on separate factors, so their intersection is their product by choosing bases adapted to the two ideals. Passing to the limit gives the equality because the product ideal is closed. At degree five the relation $z^5(e_1+e_2)=0$ gives the annihilator $D_1+D_2$.

Restriction to the two coordinate planes with coordinates $(x,y)$ and $(u,v)$ and to the $z$-axis gives $(H)$, $(G)$ and $(z^6)$ respectively. Divide by these generators and take constant terms. The resulting surjection $L/\n L\to k^3$ maps $(I+\n L)/\n L$ onto the span of $(1,0,-1)$ and $(0,a,-1)$. Thus $z^6$ survives in $L/(I+\n L)$. It spans this quotient since the minors contain $D_1D_2+z^5(D_1+D_2)$ and the two equations express $H,G$ in terms of $z^6$. Hence $\dim_k\ker(A_f^\sharp\to B_f)=1$.

The three restrictions depend on coordinates. We next recover the unordered pair $\{a,a^{-1}\}$ from the abstract sixth jet. Since $I_2(J)\subseteq\n^8$ and $\n L\subseteq(f)+\n^7$, the rings $A_f^\sharp,A_f,R_a$ have the same quotient modulo the seventh power of their maximal ideals. For the second inclusion use $H,G\in (f)+(z^6)$.

Write $X_1=(x,y)$, $X_2=(u,v)$, $p(X,Y)=X^5+Y^5$ and $r(X,Y)=X^3Y^3$. Divide the second equation by $a+t$. The equations of the sixth jet are
\[
 p(X_i)+r(X_i)-c_i(a)z^6,\qquad (c_1(a),c_2(a))=(1,a^{-1}).
\]
An isomorphism of sixth jets lifts to an invertible substitution modulo $\n^7$. In the pencil of initial quintics, precisely the two lines $k p(X_i)$ have first partials spanning a space of dimension two. The linear part of the substitution therefore takes $p(X_i)$ to $\lambda_i p(X_{\pi(i)})$ for a permutation $\pi$. The directions annihilating $p(X_{\pi(i)})$ are exactly those on which both its coordinates vanish. Thus the linear part sends $X_i$ to a pair depending only on $X_{\pi(i)}$. Since the Hessian determinant of $p$ is proportional to $X^3Y^3$, each binary change preserves the union of the axes. Up to exchanging the axes it is diagonal, with entries $\alpha_i,\beta_i$ satisfying $\alpha_i^5=\beta_i^5=\lambda_i$.

Suppose the substitution takes the equations for $b$ into the ideal for $a$. Write $Z$ for the linear part of the image of $z$. In degree six, modulo $(x^4,y^4,u^4,v^4)$, we get
\[
 (\alpha_i\beta_i)^3r(X_{\pi(i)})-c_i(b)Z^6
       \equiv\lambda_i\big(r(X_{\pi(i)})-c_{\pi(i)}(a)z^6\big).
\]
The ideal removes the contributions of quadratic substitutions in the quintics and of linear coefficients in a change of generators. Comparing first $z^6$, then $z^5w$ for $w=x,y,u,v,t$, gives $Z=\rho z$ with $\rho\ne0$. The coefficients of $r(X_{\pi(i)})$ now give $(\alpha_i\beta_i)^3=\lambda_i$. Taking fifth powers yields $\lambda_i^6=\lambda_i^5$, so $\lambda_i=1$. Taking the ratio of the equalities $c_i(b)\rho^6=c_{\pi(i)}(a)$ gives $b=a$ or $a^{-1}$.

For $b=a$ use the identity. For $b=a^{-1}$ exchange the two pairs of variables and substitute $t\mapsto(a+t)^{-1}-a^{-1}$ and $z\mapsto(a+t)^{-1/6}z$ in the equations for $b$. This invertible substitution identifies the two ideals in the complete rings.
\end{proof}

For instance, $R_2$ and $R_3$ have the same faithful action on the Tjurina module. In $B_f$ all three elements $H,G,z^6$ vanish separately. In $A_f^\sharp$ the relations between them distinguish the two rings. We shall therefore recover the scalar algebra $A_f$ along with its action.

\section{Recovering the pair without choosing the operators}\label{sec:cech}

The pair \eqref{eq:target} has a geometric description. Let $X=\PP_R^{c-1}$ with coordinates $t_1,\ldots,t_c$ corresponding to the equations of $R$. Consider the Koszul algebra
\[
 \K_f=\operatorname{Kosz}_X\!\left(R^n\otimes\OO_X(-1)
                    \xrightarrow{\,t^tJ\,}\OO_X\right).
\]
Its term in degree $-p$ is $\bigwedge^p R^n\otimes\OO_X(-p)$. The ordinary zero scheme is $\Proj_R\Sym_R T_f$. For a finite type complete intersection this is the projectivization of the scheme of singularities of Arinkin--Gaitsgory \cite[\S2.3.3]{AG}. In the formal case we use the displayed complex with continuous derivatives. Jiang's description of a derived projectivization by a cosection \cite[Proposition~4.33]{Jiang} gives precisely this Koszul algebra for $[R^n\xrightarrow{J} R^c]$.

We shall find $A_f$ and $T_f$ in the zeroth hypercohomology of $\K_f$ and $\K_f(1)$ respectively. The construction in Sections~\ref{sec:hk}--\ref{sec:assembly} gives the derived sections of all twists together, graded by total cohomological degree. To recover the pair we must compare these algebras without asking an equivalence to preserve the individual twists.

\subsection{Derived sections off the origin}
We use unbounded unital commutative dg $k$-algebras, or cdgas, in characteristic zero \cite[Propositions~7.1.4.10--11]{HA}. The weak equivalences are quasi-isomorphisms and the fibrations are degreewise surjections. Write $\Map$ for derived mapping spaces. Homotopy limits are computed on the underlying complexes \cite[Corollary~3.2.2.4]{HA}. The underlying complex of a homotopy pushout is the derived tensor product of modules. A relatively semifree resolution of either algebra over the base computes both, since the filtration makes it $K$-flat. By free-forgetful adjunction the components of the space of maps from the free cdga on one generator of degree $a$ to $Y$ are indexed by $H^aY$, and its higher homotopy groups are $H^{a-i}Y$ for $i>0$.

For a cdga $C$ and a nonempty finite list $v=(v_1,\ldots,v_b)$ of cocycles of positive even degrees put
\begin{equation}\label{eq:puncture}
 \cech(C;v)=\hlim_{\varnothing\ne I\subseteq\{1,\ldots,b\}}
                 C[v_i^{-1}:i\in I].
\end{equation}
The subsets are ordered by inclusion. Ordinary localization computes derived localization here. Indeed we extend scalars along a map from a graded polynomial algebra to its localization, a filtered colimit of shifts of free modules of rank one. The map from the polynomial algebra to $C$ depends up to homotopy only on the classes $[v_i]$.

The alternating \v Cech complex, with the summand for $I$ in degree $|I|-1$, computes the underlying complex of \eqref{eq:puncture}. To see this, resolve the constant diagram $k$ in homological degree $p$ by the sum of covariant representables indexed by subsets of size $p+1$, with the alternating boundary. Evaluation at $I$ gives the augmented chain complex of the simplex on $I$.

We call $v$ sufficient if every positive even homogeneous element of $H^*C$ has a power in $([v_1],\ldots,[v_b])$. This condition will allow us to dispense with the chosen coordinates on the space of operators.

\begin{lemma}\label{lem:cover}
Any two sufficient lists give equivalent cdgas in \eqref{eq:puncture}. Suppose $C\to C'$ induces an isomorphism on cohomology in every sufficiently high degree. It takes a sufficient list in $C$ to a sufficient list in $C'$ and induces an equivalence on the corresponding cdgas of sections.
\end{lemma}
\begin{proof}
Let $v,w$ be sufficient. On inverting any $v_i$ the classes of the $w_j$ generate the unit ideal in cohomology. The augmentation from the localized algebra to its \v Cech complex on $w$ is a quasi-isomorphism. Indeed, taking internal cohomology first gives the augmented localization complex for a unit ideal. This complex becomes exact on inverting each $w_j$, and hence is exact. The \v Cech filtration is finite. Interchanging $v,w$ identifies both algebras of sections with the same double homotopy limit.

For a map as in the statement, a sufficiently high power of each positive even class in $H^*C'$ lifts to $H^*C$. The image of a sufficient list is therefore sufficient. On each nonempty localization the induced map is a quasi-isomorphism, since a high power of the denominator takes any fixed degree into the range of the isomorphism.
\end{proof}

When a sufficient list exists, write $\cech^+(C)$ for the resulting cdga up to equivalence. We will also need uniqueness of extensions across the map to derived sections. For any list $v$ put $D=\cech(C;v)$. The map $C\to D$ becomes an equivalence after inverting any $v_i$. Its cone therefore tensors to zero with every term of \eqref{eq:puncture}, hence also with $D$ by exactness of the derived tensor product and finiteness of the totalization. Thus multiplication gives an equivalence $D\Lt_C D\simeq D$. For any cdga $Y$ the restriction
\begin{equation}\label{extraction:mono}
                 \Map(D,Y)\longrightarrow\Map(C,Y)
\end{equation}
has empty or contractible homotopy fibres. Indeed its diagonal is an equivalence by the pushout property. In particular restriction is injective on connected components.

\subsection{The least weights in degrees zero and two}
Let $Q_c=k[t_1,\ldots,t_c]$ with $|t_a|=2$ and put $B(c)=\cech(Q_c;t)$. For $R=P/(f)$ as in Section~\ref{sec:algebra} set
\begin{equation}\label{eq:Koszul}
\begin{aligned}
 C_f&=P[t_1,\ldots,t_c]\otimes\bigwedge(\eta_1,\ldots,\eta_c,\xi_1,\ldots,\xi_n),\\
 |\eta_a|&=-1,\quad d\eta_a=f_a,\qquad
 |\xi_i|=1,\quad d\xi_i=\sum_a t_a\partial_i f_a,\qquad d(P[t])=0,\\
 Z_f&=\cech(C_f;t)\simeq C_f\Lt_{Q_c}B(c).
\end{aligned}
\end{equation}
The last equivalence follows by base change in the finite homotopy limit \eqref{eq:puncture}. Setting each $\eta_a$ equal to zero and reducing modulo $(f)$ gives a quasi-isomorphism $C_f\to R[t]\otimes\bigwedge(\xi)$. Indeed the filtration by the number of $\xi_i$ reduces this claim to the Koszul resolution of $R$. Since $R[t]\otimes\bigwedge(\xi)$ is finite free over the noetherian ring $R[t]$, its cohomology is finite over $R[t]$. The quotient of this cohomology by $(t_1,\ldots,t_c)$ is bounded above, so the list $t$ is sufficient.

\begin{theorem}\label{extraction:theorem}
Let $f$ and $g$ be minimal complete intersection presentations, each with at least two equations. An equivalence $Z_f\simeq Z_g$ of cdgas implies an isomorphism $(A_f,T_f)\cong(A_g,T_g)$.
\end{theorem}

First fix a presentation. In the \v Cech complex for $B(c)$, a Laurent monomial occurs for precisely the nonempty subsets containing every index at which its exponent is negative. If this set of indices is nonempty and proper, insertion of a fixed index outside it gives a contraction. The surviving monomials are the polynomial monomials in \v Cech degree zero and the monomials $t_1^{-b_1}\cdots t_c^{-b_c}$ with all $b_i\ge1$ in \v Cech degree $c-1$. The latter have total degree at most $-c-1$. Since $c\ge2$,
\begin{equation}\label{extraction:B}
 H^0B(c)=k,\qquad H^2B(c)=\bigoplus_a kt_a,\qquad
 H^{-2}B(c)=H^{-1}B(c)=H^1B(c)=0.
\end{equation}

Give $t_a,\xi_i$ weight one and $x_i,\eta_a$ weight zero. The induced $\mathbb G_m$-action on the diagram \eqref{eq:puncture} makes the weight decomposition of cohomology multiplicative. The decomposition is a direct sum since Laurent polynomials have finite support and the cover is finite. In weight $j$ and exterior length $p$ we obtain the \v Cech complex on the standard affine cover of $X$ for $\bigwedge^pR^n\otimes\OO_X(j-p)$ in internal degree $2j-p$. Hence
\begin{equation}\label{eq:twists}
                 H^i(Z_f)_j=\mathbb H^{i-2j}(X,\K_f(j)).
\end{equation}

Taking \v Cech cohomology first gives two rows. In row zero we have $p\le j$, and in row $c-1$ we have $p\ge j+c$. For total degree $i=2r\ge0$ the equation $2r=2j-p$ in the first row gives $j\ge r$. In the second row $2r=2j-p+c-1$ gives $j\ge2r+1$. In either row $j-r\le n/2$. In degree $2r$ we can therefore project onto weight $r$.

We need two cases of Jiang's projective bundle calculation \cite[Theorem~5.6(2) and Remark~5.9]{Jiang}. We give the maps explicitly. In weight zero the only term in total degree zero is $R$. The only possible incoming differential is the transgression on page $c$ from a quotient of $\bigwedge^cR^n\otimes H^{c-1}(X,\OO_X(-c))$.

Choose $c$ columns of $J$, forming a matrix $J'$. The Koszul complex of $t^tJ'$ maps into $\K_f$ and, by $J'$, to the Koszul complex of $t_1,\ldots,t_c$. The latter complex is exact on $X$, and the first page for its hypercohomology has just the two terms joined by the transgression. Its transgression is therefore an isomorphism. The map induced by $J'$ on the two terms is multiplication by $\det J'$ at the source and the identity at the target. Naturality gives the transgression for the chosen columns. As the columns vary, the corresponding wedges generate the source on page $c$ since there are no earlier outgoing differentials there. The image in $R$ is exactly $I_c(J)R$.

In weight one and total degree two, $R^c$ receives the differential $J$ from $R^n$. The source of the possible transgression vanishes since $H^{c-1}(X,\OO_X(1-c))=0$. We have proved
\begin{equation}\label{extraction:pieces}
                 H^0(Z_f)_0=A_f,\qquad H^2(Z_f)_1=T_f.
\end{equation}
The classes in \eqref{extraction:pieces} have polynomial representatives, so cup product induces the ordinary action of $A_f$ on $T_f$. Inclusion of these weight spaces and projection onto them both give maps of algebra--module pairs. The bound on weights makes the kernel of $H^0(Z_f)\to A_f$ nilpotent. Thus $H^0(Z_f)$ is local, with maximal ideal $\m_0$ the inverse image of $\m_{A_f}$.

\subsubsection{A product of two nodes}\label{sec:nodes}

Why can we not simply use $H^0Z_f$ and $H^2Z_f$? Take $R=k[[x,y,u,v]]/(xy,uv)$. The singular locus consists of the four coordinate axes. The maximal minors generate $(xu,xv,yu,yv)$ in $R$ and $T_f=R/(x,y)\oplus R/(u,v)$. Complete at the generic point of the $x$-axis. There $y=0$, the residue field is $K=k((x))$ and the completed ring is $B=K[[u,v]]/(uv)$. Both $A_f$ and $T_f$ become one-dimensional over $K$.

Make the same flat base change in \eqref{eq:Koszul} after reducing modulo the equations. The differential $d\xi_y=xt_1$ makes the chart $t_1\ne0$ acyclic. On $t_2\ne0$ we can eliminate $\xi_y,t_1$. What remains is the Koszul complex of $v,u$ with differential multiplied by $t_2$ and one extra exterior generator $\xi_x$ of zero differential. The Koszul homology of $v,u$ over $B$ computes $\Tor^{K[[u,v]]}_*(K,B)$, of dimensions $1,1,0$ since $B$ is defined by the single equation $uv$. Its first homology is generated by $u\xi_u$. Consequently
\[
  H^0(Z_f)\otimes_R B=K\cdot 1\oplus K\cdot t_2^{-1}u\xi_x\xi_u,\qquad
  H^2(Z_f)\otimes_R B=K\cdot t_2\oplus K\cdot u\xi_x\xi_u .
\]
Only the first summand in each degree comes from \eqref{extraction:pieces}. The others arise because the Jacobian was formed over $k$, before passing to $K$.

\subsection{A square-zero extension on the punctured plane}
We want maps out of $Z_f$ that detect the linear parts of the two summands in \eqref{extraction:pieces}. There is a further difficulty. For $R=k[[x,y,z,w]]/(xy,xz+w^3)$ the relations $d\xi_y=t_1x$ and $d\xi_z=t_2x$ make $x$ a boundary on each standard chart. Yet $x$ gives a nonzero cotangent vector at the origin of $\Spec A_f$ by \eqref{extraction:pieces}. To detect it we need a square-zero element which is locally a boundary and survives in derived sections.

Write $Q'=k[u_1,u_2]$ with $|u_i|=2$. Form the square-zero extension
\[
 E=Q'\ltimes M,\qquad M=Q'\epsilon\oplus Q'\lambda_1\oplus Q'\lambda_2,
 \qquad |\epsilon|=0,\quad |\lambda_i|=1,\quad d\lambda_i=u_i\epsilon,
\]
where $d\epsilon=0$. Put $Y=E\Lt_{Q'} B(2)$, using $u_1,u_2$ in the definition of $B(2)$. Give $u_i,\lambda_i$ weight one and $\epsilon$ weight zero. Then
\begin{equation}\label{extraction:Y}
 H^0Y=k[\epsilon]/(\epsilon^2),\qquad H^2Y=ku_1\oplus ku_2,\qquad H^{-1}Y=H^1Y=0.
\end{equation}
To compute these groups, filter $M$ with $Q'\epsilon$ first. This shows that $M$ and $E$ are $K$-flat over $Q'$. Tensoring a $Q'$-algebra model of $B(2)$ with $E$ gives a square-zero extension by $M\Lt_{Q'}B(2)$. In this module the quotient by $B(2)\epsilon$ is $B(2)\lambda_1\oplus B(2)\lambda_2$. The connecting map from degree one of the quotient to degree two of the subcomplex is the isomorphism
\[
 k^2\longrightarrow H^2(B(2))\epsilon,\qquad
 (a,b)\longmapsto (a u_1+b u_2)\epsilon .
\]
Now \eqref{extraction:B} gives \eqref{extraction:Y}. In particular $\epsilon H^2Y=0$, and $H^0Y,H^2Y$ have pure weights zero and one respectively.

With one variable the primitive $\lambda/u$ would kill $\epsilon$ globally. On the punctured plane the two local primitives need not agree. We next show that every derived map to $Y$ respects the relevant weights on cohomology.

\begin{lemma}\label{extraction:unique}
Two points of $\Map(Z_f,Y)$ lie in the same connected component if they give the same cohomology classes on $x_i,t_a$.
\end{lemma}
\begin{proof}
By \eqref{extraction:mono} we can restrict both maps to $C_f$. We first compare their restrictions to the power series ring $P$. Put $P_0=k[x_1,\ldots,x_n]$ and $P_2=k[z_1,\ldots,z_n]$ with $z_i\mapsto x_i^2$. Every $k$-algebra map $P\to H^0Y$ sends each $x_i$ into $k\epsilon$, since composition with $H^0Y\to k$ gives the residue map. Thus any derived map $P\to Y$ restricts to the augmentation component of $\Map(P_2,Y)$.

Compare $\Map(P,Y)\to\Map(P_0,Y)$ over $\Map(P_2,Y)$. On the homotopy fibres over the augmentation we have an equivalence because
\[
 P_0\Lt_{P_2} k \ \xrightarrow{\ \sim\ }\ P\Lt_{P_2} k
       \ \simeq\ k[x_1,\ldots,x_n]/(x_1^2,\ldots,x_n^2).
\]
Indeed, since $\Map(k,Y)$ is contractible, the fibres are the mapping spaces from these pushouts into $Y$. The squares form a regular sequence in both $P_0$ and $P$, so their Koszul complexes compute the same quotient. Transport along paths gives equivalences on all fibres over the augmentation component, hence on the spaces over this component. The components of $\Map(P_0,Y)$ are determined by the classes of the $x_i$. This proves uniqueness on $P$ without assuming continuity of a derived map.

Freeness in the $t_a$ gives uniqueness on $P[t]$. To extend a map to $C_f$ we must choose nullhomotopies of the $f_a$ and $\sum_a t_a\partial_i f_a$. Indeed, let a polynomial algebra on $c$ generators of degree zero and $n$ of degree two map to $P[t]$ by these elements and to $k$ by the augmentation. A free Koszul resolution of the augmentation identifies the homotopy pushout with $C_f$. Over a fixed map from $P[t]$ the space of nullhomotopies, when nonempty, is connected. Indeed the choices for each generator, up to homotopy, form a torsor under the corresponding fundamental group $H^{-1}Y$ or $H^1Y$. Both vanish by \eqref{extraction:Y}.
\end{proof}

Let $\rho_f(s),\rho_Y(s)$ denote the weight actions for $s\in k^\times$. For every $h:Z_f\to Y$ the maps $h$ and $\rho_Y(s)h\rho_f(s)^{-1}$ agree on the classes of $x_i,t_a$ by \eqref{extraction:Y}. Lemma~\ref{extraction:unique} therefore identifies their maps on cohomology. It follows that $H^*(h)$ preserves weights. This is the only equivariance we need.

\subsection{Comparing two presentations}
Let $h$ run over all unital maps $Z_f\to Y$ in the homotopy category of cdgas. Put
\begin{equation}\label{extraction:intersections}
 K^0=\bigcap_h\ker(H^0(h)|_{\m_0}),\qquad K^2=\bigcap_h\ker H^2(h).
\end{equation}
Precomposition with any equivalence identifies these subspaces for the two source algebras. We can compute them using one presentation at a time.

\begin{proposition}\label{extraction:linear}
The subspaces $K^0,K^2$ are the respective kernels of the maps
\[
 \m_0\longrightarrow\m_{A_f}/\m_{A_f}^2,\qquad
 H^2(Z_f)\longrightarrow T_f/\m_{A_f}T_f
\]
obtained by projecting to \eqref{extraction:pieces} and passing to the indicated quotients.
\end{proposition}
\begin{proof}
Each $h$ kills both kernels. Indeed, by weight preservation and \eqref{extraction:Y} only the least weights can contribute. Composition with $H^0Y\to k$ gives the residue map, so $\m_0$ maps into $k\epsilon$ and $\epsilon^2=\epsilon H^2Y=0$.

Conversely, fix distinct $a_1,a_2\in\{1,\ldots,c\}$ and $v=(v_1,\ldots,v_n)\in k^n$. Define a map $C_f\to E$ by
\begin{equation}\label{extraction:map}
 \begin{aligned}
 x_i&\longmapsto v_i\epsilon,\qquad
 t_{a_l}\longmapsto u_l,\qquad t_a\longmapsto0
        \quad(a\notin\{a_1,a_2\}),\\
 \eta_a&\longmapsto0,\qquad
 \xi_i\longmapsto\sum_{l=1}^2\sum_j
       (\partial_j\partial_i f_{a_l})(0)\,v_j\lambda_l .
 \end{aligned}
\end{equation}
On $P$ this map factors through $P/\n^2$. Minimality gives $f_a(v\epsilon)=0$. The equations $d\lambda_l=u_l\epsilon$ give the required images of $d\xi_i$ by the linear Taylor expansion of $\partial_i f_{a_l}$. Restrict the diagram defining $Z_f$ to the nonempty subsets of $\{a_1,a_2\}$ and apply \eqref{extraction:map} on the corresponding localizations. Taking homotopy limits gives $Z_f\to Y$.

As $I\subseteq\n^2$, varying $v$ gives all functionals on $\m_{A_f}/\m_{A_f}^2$. As $N\subseteq\n P^c$, the space $T_f/\m_{A_f}T_f$ is $k^c$. Its projections onto pairs of coordinates separate vectors. Hence the indicated maps to $Y$ detect both quotients.
\end{proof}

\begin{example}\label{ex:localzero}
For $f=(xy,xz+w^3)$ the second equation lies in neither minimal prime of $(xy)$, so the sequence is regular. Taking $v_x=1$ and the other entries zero in \eqref{extraction:map} sends $x$ to $\epsilon$ and $(\xi_y,\xi_z)$ to $(\lambda_1,\lambda_2)$. The two local primitives of $\epsilon$ differ by $\lambda_1/u_1-\lambda_2/u_2$ on the overlap. By \eqref{extraction:Y} there is no global primitive. Thus the map detects $x$ although $x$ vanishes in the cohomology of each chart.
\end{example}

\begin{proof}[Proof of Theorem~\ref{extraction:theorem}]
Choose an equivalence $Z_f\simeq Z_g$. Using the weight decompositions at the two ends, form the composite
\[
 (A_f,T_f)\longrightarrow (H^0Z_f,H^2Z_f)
       \xrightarrow{\ \sim\ }(H^0Z_g,H^2Z_g)
       \longrightarrow (A_g,T_g)
\]
of inclusion, the induced isomorphism and projection. All three algebra maps are local since the projection kernels are nilpotent. Thus we have a local algebra map $a:A_f\to A_g$ together with an $a$-linear map $b:T_f\to T_g$. We claim that $a$ is invertible on cotangent spaces and $b$ on spaces of minimal generators. Indeed, Proposition~\ref{extraction:linear} identifies these two spaces with $\m_0/K^0$ and $H^2(Z_f)/K^2$ by projection. Inclusion induces the inverse identifications. The middle arrow identifies the intersections of kernels, even if it mixes the weights.

The local map $a$ is continuous. Since the cotangent map is invertible and the defining ideals are contained in the squares of the maximal ideals, lifting the images of the variables gives an invertible formal substitution. Thus $a$ is surjective, and Nakayama's lemma gives surjectivity of $b$.

The inverse equivalence gives compatible surjections in the reverse direction. The composites on the two rings are surjective endomorphisms of noetherian rings and hence injective, by stabilization of the kernels of their iterates. The same proof works for a surjective semilinear endomorphism of a finite module over an algebra automorphism, since the kernels are submodules. Thus $a,b$ are isomorphisms.
\end{proof}

For the family in Section~\ref{sec:examples}, maps to $Y$ directly detect only the two linear quotients. Surjectivity in both directions forces an isomorphism of the complete pairs, which in turn preserves the sixth-order relations distinguishing the parameters.

\section{Hochschild cochains of a formal complete intersection}\label{sec:hk}

We now construct $Z_f$ from the dg category, allowing $c\ge1$. We start with the algebraic Hochschild cochains of $R$. Rectifying their homotopy commutative structure will give $C_f$ of \eqref{eq:Koszul} up to an extra field factor, which disappears on localization. Section~\ref{sec:quot} will compare these cochains with those of the singularity category. For both steps we need a homotopy commutative multiplication that is compatible with restriction to full dg subcategories.

We use the construction with functions and derivations of Dolgushev--Tamarkin--Tsygan \cite[\S2]{DTT} and Hinich--Lemberg \cite[\S\S3.3--3.5]{HL}. Hinich--Lemberg prove formality as homotopy Gerstenhaber algebras for smooth dg algebras over a smooth degree-zero base \cite[Theorem~1.1]{HL}. We need the commutative part of their construction over a power series ring. We will compute the algebraic cochains with successive Artinian coefficients and use the internal grading to introduce the differential of the Koszul resolution.

\subsection{The choice of operations}
For a small dg category $\A$ write $\CC(\A)$ for the Hochschild complex over $k$ with coefficients in the diagonal bimodule. We take products over arities, including arity zero. The total degree is arity plus internal degree.

Fix morphisms of reduced dg operads
\begin{equation}\label{eq:operad}
 \Cin\longrightarrow\Ger_\infty\longrightarrow\Br ,
\end{equation}
where $\Cin$ and $\Ger_\infty$ govern homotopy commutative and homotopy Gerstenhaber algebras respectively, and $\Br$ is the operad of admissible brace trees. We use the restriction of \cite[(1.26)--(1.28)]{DTT} for the first arrow. For the second choose a normalized quasi-isomorphism as in Dolgushev--Paljug \cite[Condition~1.2, (1.9) and (2.1)--(2.2)]{DP}. Its binary product is the symmetrized cup product. Existence follows as in \cite[\S2]{DP} from formality of the little two-discs operad \cite{Tamarkin,KontForm} and the solution of the Deligne conjecture for braces \cite[\S9.3]{DW}. Reduced here means that the operads have no nullary operations. The cochains themselves can have arity zero.

Dolgushev--Willwacher \cite[Appendix~B, (B.1) and (B.10)--(B.17)]{DW} give the action for an algebra with internal differential. For a dg category we apply the same formulas to strings of composable morphisms. On a finite set of objects these are the formulas for the morphism algebra relative to the object idempotents. Evaluating a tree uses only the objects of the given string. Restriction to any full dg subcategory therefore preserves the operations.

Write $m_j$ for the $j$-ary operation on tensor words modulo signed shuffles \cite[(1.27)--(1.28)]{DTT}. A tree with $j$ labelled vertices and $r$ neutral vertices has degree $1-j+r$. For $j\ge2$ the degree of $m_j$ is $2-j$, so each tree in $m_j$ has one neutral vertex. In a dg category this vertex can only carry binary composition. On cochains of arities $p_i$ the output has arity $\sum_i p_i+2-j$. Thus only finitely many tuples contribute to each output arity. The operations add internal degrees, and their formulas are independent of the internal differential.

For a $\Cin$-algebra $V$ let
\[
 \U(V)=\Omega_{\Com} B_{\Com^\vee}(V)
\]
be its nonunital commutative bar--cobar algebra, where $\Com^\vee$ denotes the Koszul dual cooperad. The bar construction is the cofree conilpotent shifted Lie coalgebra with differential encoding the $m_j$. The cobar construction is the free nonunital graded commutative algebra on these Lie words, with differential induced by the bar differential and the cobracket. Both constructions use direct sums over word lengths.

Inclusion of letters gives a natural quasi-isomorphism of complexes $V\to\U(V)$ by Ginzburg--Kapranov's Koszulity theorem for the commutative operad \cite[Theorem~4.2.5 and Corollary~4.2.7]{GK} and the rectification of Dolgushev--Tamarkin--Tsygan \cite[Propositions~3--4]{DTT}. For clarity, filter by the total number of letters, in increasing order. Beyond one letter the graded pieces are the acyclic terms of the operadic Koszul resolution tensored with the input complexes and taken modulo symmetric groups. Tensoring over $k$ and taking coinvariants are exact. Induction on finite stages and passage to their union work even for unbounded complexes.

The differential of a two-letter word identifies the product on cohomology with the binary operation. If $V$ is a strict nonunital cdga, evaluation on letters, extended by zero on longer word generators, gives a quasi-isomorphism of nonunital cdgas $\U(V)\to V$.

For a nonunital algebra $D$ let $D^+=k\oplus D$ denote unitalization. Define
\[
 \F(\A)=\U(\CC(\A))^+ .
\]
We use the same operations \eqref{eq:operad} for every category. Thus restriction of cochains to a full dg subcategory gives a map of cdgas after applying $\U(-)^+$. Naturality of the inclusion of letters shows that this construction preserves quasi-isomorphisms.

\begin{theorem}\label{thm:hk}
View $R=P/(f)$ as a one-object dg category. For the operations \eqref{eq:operad} there is an equivalence of unital cdgas
\[
                 \F(R)\simeq k\times C_f.
\]
\end{theorem}

Buchweitz--Roberts \cite[Theorem~2.11 and Remark~2.12]{BR} compute the graded Hochschild algebra for polynomial complete intersections under their hypotheses. Theorem~\ref{thm:hk} identifies the cdga obtained from \eqref{eq:operad}. An identification with the usual associative cup algebra would require a separate comparison, cf.\ Turchin--Willwacher \cite[Theorem~1]{TW} on operadic and relative formality. We will see in Section~\ref{sec:assoc} a concrete obstruction for the associative dg algebra of the stable diagonal.

\subsection{Functions and derivations}
Put $A=P\otimes\bigwedge(\eta_1,\ldots,\eta_c)$ with $|\eta_a|=-1$, $Q\eta_a=f_a$ and $Q(P)=0$. The augmentation $\pi:A\to R$ is a quasi-isomorphism. We compare the operations on the two cochain complexes through pairs $(F,G)$ satisfying $\pi F=G\pi^{\otimes p}$ in each arity $p$. Brace trees preserve this condition.

For the internal differential alone, projection to cochains of $R$ is surjective with kernel $\Hom_k(A^{\otimes p},\ker\pi)$. Projection to cochains of $A$ is injective with cokernel $\Hom_k(\ker(\pi^{\otimes p}),R)$, up to the arity shift. Both the kernel and the cokernel are acyclic over $k$. Since $A$ is concentrated in $[-c,0]$, only arities $p\le i+c$ occur in total degree $i$. The decreasing arity filtration now gives quasi-isomorphisms for both projections.

Call an element of $A$ viewed as a zero-ary cochain a function. Let $M$ be the space of graded derivations of $A$ viewed as unary cochains, with the arity shift. A derivation sends $(x)^r A$ into $(x)^{r-1}A$ by the Leibniz rule. It is therefore continuous and determined by its values on the coordinates. Thus $M$ is graded free over $A$ on the shifted coordinate derivations in degrees one and two.

We specify the signs in this identification. Use $\Hom_k((A[1])^{\otimes p},A)$ and write $\bar a$ for $a$ in $A[1]$, of degree $|a|-1$. With the degree $-1$ suspension on internal edges the multiplication vertex is $\mu(\bar a,\bar b)=(-1)^{|a|}ab$. On suspended blocks the cup product is $(F\smile G)(w,z)=(-1)^{|G||w|}F(w)G(z)$. For a derivation $v$ set $v^\#(\bar a)=v(a)$. Then $d_{\rm int}v^\#=[Q,v]^\#$ and $a\smile v^\#=(av)^\#$. Reversing the order gives the graded commutativity sign. Taking $\xi_i=-\partial_{x_i}^\#$ and $t_a=\partial_{\eta_a}^\#$ gives
\begin{equation}\label{eq:Sym}
                  \Sym_A M=C_f
\end{equation}
as cdgas, since $[Q,\partial_{x_i}]=-\sum_a(\partial_i f_a) \partial_{\eta_a}$ and $[Q,\partial_{\eta_a}]=0$.

\begin{lemma}\label{lem:oneletter}
In the Lie bar construction of $\CC(A)$ the words in functions and at most one derivation form a dg subcoalgebra $L$. On these words the differential is precisely that for the ordinary cdga and module $(A,M)$.
\end{lemma}
\begin{proof}
We follow Dolgushev--Tamarkin--Tsygan \cite[Theorem~3, (2.14) and (2.18)--(2.20)]{DTT}, spelling out the signs for graded inputs in the setting of \cite[\S3.4]{HL}. The ordinary Hochschild differential vanishes on functions and derivations, and the internal differential preserves each space. The symmetrized cup product gives multiplication of functions and the module action above. For $j\ge3$ the output arity is at most $3-j$. We need only check the ternary operation on a derivation and two functions.

Take all three inputs of internal degree zero. On a word $(v,a,b)$ the ternary operation has the form
\[
 m(v,a,b)=\alpha a v(b)+\beta b v(a).
\]
Indeed the tree requires one insertion and the derivative of a product expands by the Leibniz rule. The coefficients are universal. Squaring the bar differential on $(v,a,b,c')$ with internal differential zero gives
\[
 c'm(v,a,b)-m(av,b,c')+m(v,ab,c')-m(v,a,bc')=0.
\]
Substitution gives $\beta bc'v(a)-\alpha abv(c')=0$. Take $v=\partial_x$ on $k[x]$, $b=1$ and successively $(a,c')=(x,1),(1,x)$. Then $\beta=\alpha=0$. The shuffle identities give the other orders.

For homogeneous inputs multiply each letter by a distinct indeterminate of the opposite internal degree in a free graded commutative algebra. Extend $v$ over this algebra of scalars. The new inputs have internal degree zero. The tree formulas use tensor products, permutations and compositions of homogeneous multilinear maps. After extension of scalars they are graded multilinear over the auxiliary algebra, with a common Koszul sign for moving the scalars to the front. The product of the three distinct indeterminates is nonzero even when some are odd. Its coefficient gives the required vanishing. The Lie cobracket splits words, so the subspace is a subcoalgebra.
\end{proof}

Following the commutative cobar construction of Hinich--Lemberg \cite[(18)]{HL}, put $D'=\Omega_{\Com} L$. Inclusion and evaluation on letters give maps of nonunital cdgas
\begin{equation}\label{eq:span}
 \U(\CC(A))\ \longleftarrow\ D'\ \longrightarrow\ \Sym_A M .
\end{equation}
The right arrow sends word generators of length at least two to zero. For two-letter words Lemma~\ref{lem:oneletter} gives exactly the differential relation needed for this prescription to be a chain map. For longer words every term maps to zero. We first verify this comparison over the formal base.

\begin{lemma}\label{lem:right}
The right arrow of \eqref{eq:span} is a quasi-isomorphism.
\end{lemma}
\begin{proof}
Apply $\U$ to the ordinary square-zero extension $A\ltimes M$. Write $A',M'$ for the summands with zero and one occurrence of $M$ respectively. They form an algebra and a module. The counit preserves the number of occurrences and induces quasi-isomorphisms $A'\to A$ and $M'\to M$. Each free algebra generator of $D'$ contains at most one derivation. The differential of a word with one derivation is linear in the generators containing a derivation. Hence
\[
 D'=A'\oplus\bigoplus_{j\ge1}\Sym_{(A')^+}^j M'.
\]
To compute the symmetric powers, filter $M'$ by the length of the bar word containing the derivation, allowing arbitrary coefficients in $(A')^+$. The successive quotients are free modules on complexes of vector spaces, with the tensor differential. Hence $M'$ is $K$-flat over $(A')^+$. Likewise $M$ is $K$-flat over $A^+=k\times A$ by the two-step filtration with the $\partial_{\eta_a}$ first.

Extension along the quasi-isomorphism $(A')^+\to A^+$ thus preserves $M'$ and all its tensor powers up to quasi-isomorphism. The resulting map $A^+\otimes_{(A')^+} M'\to M$ is a quasi-isomorphism by the counit comparison. Both are $K$-flat over $A^+$, so the same holds for the maps on tensor powers. Taking symmetric coinvariants is exact, and positive symmetric powers of $M$ over $A^+$ agree with those over $A$.
\end{proof}

\subsection{Algebraic cochains on the formal graded algebra}
To prove that the left arrow of \eqref{eq:span} is a quasi-isomorphism we first set the internal differential equal to zero. Write $A_0=P\otimes\bigwedge(\eta)$ for this graded algebra and $M_0$ for its shifted derivations. The Hochschild--Kostant--Rosenberg calculation in \cite[\S3.5, (19)]{HL} starts with a smooth degree-zero algebra. Shaul \cite[Corollaries~4.3 and~4.5]{Shaul} compares ordinary and completed calculations for complete noetherian algebras. We need the graded calculation on specified algebraic cocycles.

\begin{lemma}\label{lem:formalHKR}
Functions and coordinate derivations induce an algebra isomorphism
\[
                  \Sym_{A_0} M_0\xrightarrow{\sim}\HH_k^*(A_0).
\]
\end{lemma}
\begin{proof}
For a graded symmetric $A_0$-bimodule $N$ compare $N\otimes_k\bigwedge(\xi)\otimes_k k[t]$, with zero differential, to $\CC(A_0,N)$. Send a monomial to the ordered cup product of the corresponding coordinate derivations, multiplying the output by its coefficient in $N$. These products are cocycles. We may use normalized cochains by the usual contracting homotopy for degeneracies.

For $N=k$ the target is the dual of the reduced bar complex for the augmentation $A_0\to k$. A free resolution of $k$ is
\[
 \begin{gathered}
 A_0\otimes\bigwedge(e_1,\ldots,e_n)\otimes\Gamma(u_1,\ldots,u_c),
 \qquad |e_i|=-1,\quad |u_a|=-2,\\
 de_i=x_i,\qquad d u_a^{[r]}=\eta_a u_a^{[r-1]}\quad (r>0).
 \end{gathered}
\]
Indeed the $x_i$ form a regular sequence in $P$ and each divided-power factor resolves $k$ over a one-generator exterior algebra. Tensoring with $k$ kills the differential. This gives the desired dimensions in each degree. To identify the map, take shuffle products of the bar letters $[x_i],[\eta_a]$, using each $[x_i]$ at most once and dividing by the factorials of the multiplicities of the $[\eta_a]$. They are cycles by graded commutativity. Pairing with the ordered cup monomials gives the identity matrix up to suspension signs, since the coordinate derivatives evaluate to the Kronecker deltas.

Each $N=A_0/(x)^r$ has a finite filtration with quotients shifts of $k$. By exactness in the coefficients the comparison is a quasi-isomorphism for each such $N$. Both towers of complexes are degreewise surjective. The product sequence for a tower shows that the inverse limit of the acyclic cones is acyclic. On the left only finitely many monomials occur in each total degree, since the coefficients have degrees in $[-c,0]$. On the right ordinary $\Hom_k$ into the coefficient module commutes with inverse limits. Completeness gives the comparison for $A_0$ itself. Graded commutativity of the cup product on cohomology gives multiplicativity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hk}]
First set the internal differential $Q$ equal to zero. Lemma~\ref{lem:right} identifies $H^*(D')$ with $\Sym_{A_0}M_0$, and inclusion of letters identifies $H^*\U(\CC(A_0))$ with $\HH_k^*(A_0)$. The induced homomorphism $\Sym_{A_0}M_0\to\HH_k^*(A_0)$ sends each function and each coordinate derivation to its own class. Lemma~\ref{lem:formalHKR} identifies it as an isomorphism.

When we restore $Q$, functions and derivations need no longer generate the cohomology of $\Sym_A M$. Instead, filter all three complexes in \eqref{eq:span} by internal degree at least $a$, denoted $F^a$. The internal degree of a product or a bar word is the sum of the internal degrees of its original letters. The differential induced by $Q$ raises this degree by one and all other terms preserve it. On associated graded pieces we obtain the internal-degree components of the two quasi-isomorphisms for $Q=0$.

We justify passage from the graded pieces to the complexes, since the rectifications involve arbitrarily long words. For every $a$, inclusion $F^a\CC(A)\to F^a\U(\CC(A))$ is a quasi-isomorphism. In the filtration by the total number of letters, the same operadic Koszul complexes as before are now tensored with $F^a$ of the tensor product of the inputs. They are still acyclic beyond one letter. For the right arrow of \eqref{eq:span}, fix the number $j$ of derivation letters. Internal degree is bounded above by $j$, since a derivation has internal degree at most one. Descending induction on $a$ gives a quasi-isomorphism on $F^a$ for this $j$. Taking the direct sum over $j$ proves the assertion for the whole right arrow.

It follows that $H^i(F^b)$ vanishes for $b>i$ on both sides of the left arrow. Indeed we may use $\CC(A)$ and $\Sym_A M$ respectively, where internal degree never exceeds total degree. For $a<b$ the left arrow induces a quasi-isomorphism on $F^a/F^b$ by the finite filtration. Taking $b>i+1$ gives the isomorphism on $H^i(F^a)$. Each letter of fixed total degree $i$ has finite arity support by $p\le i+c$, and products and Lie words are finite. Thus the $F^a$ exhaust the complexes as $a$ decreases. This proves that the left arrow is a quasi-isomorphism.

The two projections from the complex of compatible cochain pairs identify $\F(R)$ and $\F(A)$ up to equivalence. Applying unitalization to \eqref{eq:span} and using \eqref{eq:Sym} now gives $\F(R)\simeq C_f^+$. The isomorphism $C_f^+\to k\times C_f$ sends $(a,z)$ to $(a,a1_{C_f}+z)$.
\end{proof}

\section{Hochschild cochains and the completed diagonal}\label{sec:quot}

The calculation of Section~\ref{sec:hk} starts from $R$. We need a comparison with $\D_R$ which respects the operations \eqref{eq:operad}. Write $\B_R$ for a small model of the dg category of bounded-above complexes of finite free $R$-modules with bounded cohomology. In this model $\D_R$ is the dg quotient by the bounded complexes of finite free modules. The quotient functor need not be fully faithful. Keller's triangular category $\G$, defined in Section~\ref{sec:graph}, replaces a direct comparison by restrictions of cochains.

\begin{theorem}\label{thm:high}
There is a zigzag of restrictions to full dg subcategories
\begin{equation}\label{eq:cochainmaps}
 \CC(R)\xleftarrow{\sim}\CC(\B_R)
 \xleftarrow{\sim}\CC(\G)\longrightarrow\CC(\D_R)
\end{equation}
in which the two left arrows are quasi-isomorphisms and the right arrow induces an isomorphism on cohomology in each degree $i>d$.
\end{theorem}

Keller's comparison for singular Hochschild cohomology \cite[Theorem~1.1 and \S4]{KelSing} uses the ordinary enveloping algebra. Its isomorphism assertion assumes smoothness of the bounded dg derived category. For the formal germ we work over $D=R\widehat\otimes_k R$. We compute the homotopy fibre of the right arrow in \eqref{eq:cochainmaps} as the complex $(R\Lt_D R)[-d]$. Each arrow in \eqref{eq:cochainmaps} preserves the operations of Section~\ref{sec:hk} because it is a restriction.

A right dg module is a dg functor from the opposite category to complexes. Our bimodules $M(X,Y)$ are contravariant in $X$ and covariant in $Y$. Write $\RHom_{\A^e}$ for derived Hom of $\A$-bimodules and $\RHom_{\B,\D}$ when $X$ belongs to $\B$ and $Y$ to $\D$. For $\Delta_\A(X,Y)=\A(X,Y)$ the bar resolution computes $\CC(\A)=\RHom_{\A^e}(\Delta_\A,\Delta_\A)$.

We use dg Yoneda and compact generation by representables \cite[\S3.5 and Lemma~3.10]{KellerDG}. To prove that an exact coproduct-preserving functor between derived module categories is an equivalence, it suffices to check the maps on shifted morphisms between representables and to show that their images are compact generators. With an extra dg variable we apply the same criterion to exterior tensor products of representables over $k$.

\subsection{The graph of the quotient functor}\label{sec:graph}
For a complete intersection $Q$ and $X,Y\in\B_Q$ write $X^*=\Hom_Q(X,Q)$ and put
\[
 F_Q(X,Y)=X^*\otimes_Q Y .
\]
Use the Vogel model of the projection $q:\B_Q\to\D_Q$. One divides the Hom complex by the maps with only finitely many nonzero components, the bounded homomorphisms of Avramov--Veliche \cite[\S1.3]{AV}. Chen--Wang \cite[Theorem~3.13(2) and Proposition~4.1]{CW} identify this projection as a dg quotient in the sense of Drinfeld \cite{Drinfeld}. The evaluation in the proof of \cite[Theorem~4.3]{CW} gives an exact sequence of $\B_Q$-bimodules
\begin{equation}\label{eq:eval}
 0\longrightarrow F_Q\longrightarrow \Delta_{\B_Q}
 \xrightarrow{u}(q,q)^*\Delta_{\D_Q}\longrightarrow0.
\end{equation}
The first arrow sends $\phi\otimes y$ to $x\mapsto(-1)^{|x||y|}\phi(x)y$. Since $X$ is finite free in each degree, the direct sum totalization on the left identifies with the ideal of finite-component maps inside the product totalization of Hom.

Put $\B=\B_R$, $\D=\D_R$. Let $G(X,S)=\D(qX,S)$ be the graph bimodule. The triangular dg category $\G$ has full subcategories $\B,\D$, morphisms from $\B$ to $\D$ given by $G$, and zero morphism complexes in the reverse direction. Keller's square \cite[\S\S4.3--4.6, (4.5.1)]{KelMor} is homotopy cartesian in complexes
\[
 \begin{matrix}
 \CC(\G)&\longrightarrow&\CC(\D)\\
 \downarrow&&\downarrow\\
 \CC(\B)&\longrightarrow&\RHom_{\B,\D}(G,G).
 \end{matrix}
\]
The corresponding long exact sequence goes back to Happel for a one-point extension, as recalled in \cite[p.~2]{KelMor}. To see the square, separate the strings in $\CC(\G)$ into those lying in $\B$, those lying in $\D$ and those crossing once from $\B$ to $\D$. The mixed strings give the shifted Hom from the two-sided bar resolution of $G$. The two end faces give the difference of the two actions on $G$. This decomposition works for any small set of objects, with products also in arity zero.

The right vertical map is a quasi-isomorphism. Indeed the graph $G$ is the restriction of $\Delta_\D$ in the contravariant variable. Restriction along the quotient is fully faithful on derived modules by Drinfeld \cite[Propositions~4.6(ii) and~1.6.3]{Drinfeld}. This remains true with an extra dg variable since the ground ring is a field. In particular $\D(S,S')\to\RHom_\B(G(-,S),G(-,S'))$ is an equivalence, and the same restriction on derived endomorphisms of $\Delta_\D$ is the right vertical map. The homotopy cartesian square now gives the left vertical quasi-isomorphism.

It remains to compute the fibre of the top arrow, or equivalently of the bottom arrow. By co-Yoneda the graph $G$ is the derived extension of $\Delta_\B$ along $q$ in the covariant variable. Adjunction identifies the bottom arrow with
\[
 \RHom_{\B^e}(\Delta_\B,\Delta_\B)\longrightarrow
 \RHom_{\B^e}(\Delta_\B,(q,q)^*\Delta_\D).
\]
Indeed the coefficient map for this action is
\[
 \B(X,Y)\longrightarrow
 \RHom_{\D^{\op}}(G(Y,-),G(X,-))\simeq\D(qX,qY).
\]
Covariant Yoneda identifies this map with $u$. By \eqref{eq:eval} the required fibre is therefore
\begin{equation}\label{eq:fibre}
                 \RHom_{\B^e}(\Delta_\B,F_R).
\end{equation}
We shall first restrict both variables of \eqref{eq:fibre} to complexes supported at the closed point. This step will also give the leftmost quasi-isomorphism in \eqref{eq:cochainmaps}.

\subsection{Restriction to finite-length cohomology}
Let $\T_Q\subset\B_Q$ be the full dg subcategory of complexes with finite-length cohomology. The residue field generates this subcategory under shifts, cones and summands. We use the following finiteness property. For $X,Y\in\B_Q$ the complexes $\B_Q(X,Y)$ and $F_Q(X,Y)$ have finite cohomology modules in every degree. For the first complex, replace $Y$ by a bounded complex of finite modules. For the second we may make the analogous replacement for $X^*$ since $Y$ is $K$-flat and $X^*$ has bounded finite cohomology. Indeed if $Q$ is cut out by a regular sequence of length $a$ in a power series ring $S$, self-duality of the Koszul resolution and adjunction give
\[
 \RHom_Q(X,Q)[-a]\simeq\RHom_S(X,S)
\]
after forgetting to $S$, and $S$ has finite global dimension.

Restriction to $\T_Q$ is related to categorical completion along a closed subscheme as in Efimov \cite[Remark~5.3 and Theorem~5.4]{Efimov}. For a Koszul tower on a stabilized hypersurface diagonal see Bi \cite[proof of Lemma~2.2]{Bi}. We need to apply such a tower to both sides of the evaluation map. Choose generators $b_1,\ldots,b_e$ of $\m_Q$ and set $K_r=K_Q(b_1^r,\ldots,b_e^r)$ in degrees $[-e,0]$. The transition $K_{r+1}\to K_r$ is the identity in degree zero and multiplies the $i$th exterior generator by $b_i$.

\begin{lemma}\label{lem:tower}
For a complex $V$ of $Q$-modules with each $H^jV$ finite over $Q$, the units of the Koszul complexes induce an equivalence
\[
            V\longrightarrow\hlim_r(V\otimes_Q K_r).
\]
\end{lemma}
\begin{proof}
This is the Koszul description of derived completion \cite[Tags \texttt{091N} and \texttt{0BKH}]{Stacks}. We include the argument for unbounded $V$. For one element $b$ the $j$th cohomology at stage $r$ is an extension of $(0:_{H^{j+1}V}b^r)$ by $H^jV/b^rH^jV$. On the torsion terms the transition is multiplication by $b$. The annihilators stabilize, so this system is pro-zero. The quotient system has surjective transitions and limit $H^jV$. Indeed compatible representatives are Cauchy in the maximal ideal topology, and each $b^rH^jV$ is closed by Krull intersection. The Milnor exact sequence proves the assertion.

For several elements take independent exponents and iterate. Tensoring with a bounded finite free complex commutes with homotopy limits. The diagonal tower has the same limit since the diagonal functor on the descending index posets is left adjoint to the maximum.
\end{proof}

\begin{lemma}\label{lem:restriction}
For $X,Y\in\B_Q$ write $h_X=\B_Q(-,X)|_{\T_Q}$. If $M=\Delta_{\B_Q}$ or $F_Q$, the action in the first variable induces a quasi-isomorphism
\begin{equation}\label{eq:post}
 M(X,Y)\longrightarrow
 \RHom_{\T_Q}\big(h_X,M(-,Y)|_{\T_Q}\big).
\end{equation}
Consequently restriction gives
\begin{equation}\label{eq:restbim}
 \RHom_{\B_Q^e}(\Delta_{\B_Q},M)
 \simeq\RHom_{\T_Q^e}(\Delta_{\T_Q},M|_{\T_Q^e}).
\end{equation}
For the diagonal alone one may also restrict to the single object $Q$.
\end{lemma}
\begin{proof}
Put $K=K_r$. The functors of tensoring with $K$ and with $K^*$ are adjoint in both orders. They preserve $\T_Q$, and $X\otimes K^*$ and $Y\otimes K$ belong to $\T_Q$ since their cohomology is supported at the closed point. For either choice of $M$ we have
\[
 M(-,Y)\otimes K\simeq M(-\otimes K^*,Y).
\]
These tensor adjunctions for finite complexes also hold for the product totalization. On right modules, precomposition by $-\otimes K$ is left adjoint to precomposition by $-\otimes K^*$. Both preserve objectwise quasi-isomorphisms. Thus, with restrictions understood,
\[
 \RHom_{\T_Q}(h_X,M(-,Y)\otimes K)
 \simeq\RHom_{\T_Q}(h_{X\otimes K^*},M(-,Y))
 \simeq M(X\otimes K^*,Y)\simeq M(X,Y)\otimes K .
\]
The second step is Yoneda. To check the map, put $T=X\otimes K^*$. Under tensor adjunction $\id_T$ corresponds to evaluation $T\otimes K\to X$. Acting by this evaluation and then using the unit $T\to T\otimes K\otimes K^*$ recovers the original element of $M(X,Y)\otimes K$ by the triangle identity. Thus the displayed equivalences invert the action map. They commute with transitions because the adjoints of the transition maps use the dual maps.

Apply Lemma~\ref{lem:tower} objectwise. Derived Hom preserves homotopy limits in its second argument, giving \eqref{eq:post}. For restriction of the diagonal to the single object $Q$, the analogous map is the usual comparison with derived Hom computed on the resolutions $X,Y$.

For either restriction, \eqref{eq:post} implies that restricting the first variable induces an equivalence on derived Hom from any bimodule into $M$. Indeed on a source $\B_Q(-,X)\otimes_k\B_Q(Y,-)$ the claim is \eqref{eq:post} by Yoneda in the second variable. Extend to all sources by cones and coproducts. After the first restriction the diagonal is the derived extension of the smaller diagonal in the second variable by co-Yoneda. Adjunction in that variable gives exactly the restriction map \eqref{eq:restbim}.
\end{proof}

\subsection{The completed exterior product}
We now compare bimodules over $\T=\T_R$ with modules on the completed product. Let $R_1,R_2$ be two copies of $R$ and put
\[
 D=R_1\widehat\otimes_k R_2
   =k[[x,y]]/(f(x),f(y)),\qquad \T=\T_R .
\]
We also write $R$ for the diagonal $D$-module. Let $\m_2$ be the maximal ideal of $R_2$. For any finite $R_2$-module $N$ we have
\[
 D\otimes_{R_2}N
   =\varprojlim_s R_1\otimes_k(N/\m_2^sN).
\]
Indeed the left side is a finite $D$-module and hence complete for the $\m_2D$-adic topology by the closedness argument of Lemma~\ref{lem:tower}. Reduction modulo $\m_2^s$ gives the indicated quotient. Splitting the transitions between the finite-dimensional $k$-spaces $N/\m_2^sN$ exhibits the limit as a product of finite free $R_1$-modules. This product is flat by the ideal criterion, since ideals of the noetherian ring $R_1$ are finitely presented. The argument applies to any two complete local quotients of power series rings, in either order. In particular $D$ is flat over either factor. After imposing $f(x)$, flat base change from $k[[y]]$ shows that $f(y)$ is still a regular sequence.

\begin{lemma}\label{lem:external}
The dg functor
\[
 \T\otimes_k\T\longrightarrow\T_D,\qquad
       (X,Z)\longmapsto X\boxtimes Z=X\otimes_{R_1}D\otimes_{R_2} Z
\]
is a Morita equivalence.
\end{lemma}
\begin{proof}
Each total degree involves a finite sum since both complexes are bounded above. Let $V$ be a bounded-above resolution of $k$ by finite free $R$-modules. Then $V\boxtimes V$ resolves $k$ over $D$. Indeed $D\otimes_{R_2}V$ resolves $R_1$ and $V$ is $K$-flat over $R_1$. Generation by $k$ in each variable shows that the functor lands in $\T_D$. Postcomposing with the augmentations reduces the comparison of endomorphisms at $(V,V)$ to
\[
 \Hom_R(V,k)\otimes_k\Hom_R(V,k)\longrightarrow
                 \Hom_D(V\boxtimes V,k),
\]
an isomorphism by finite freeness and finiteness of the total diagonals. The augmentations induce quasi-isomorphisms on Hom since the sources are homotopically projective. The representable at $(V,V)$ generates the derived module category under shifts, cones and coproducts by generation in each variable. Its image generates on the right. The Morita criterion applies.
\end{proof}

To pass from a bimodule to a right module on $\T\otimes_k\T$ we must make the covariant variable contravariant. Duality on finite-length complexes reverses the second variable. To compare the evaluation arrows we need a dg model of this operation. Fix a bounded-above resolution $L\to R$ by finite free $D$-modules. For $Y,Z\in\T$ put
\[
 W(Z)=L\otimes_{R_2} Z^*,\qquad
 U(Y,Z)=\Hom_{R_1}(Y,W(Z)).
\]
We first check that $W$ gives a contravariant $K$-flat model of the dual.

\begin{lemma}\label{lem:W}
The complex $W(Z)$ is $K$-flat over $R_1$. The natural maps
\[
 Z^*\ \xleftarrow{\ \sim\ }\ W(Z)
 \ \xrightarrow{\lambda_Z}\ \Hom_{R_2}(Z,L),\qquad
 \lambda_Z(l\otimes\psi)(z)=\psi(z)l ,
\]
are quasi-isomorphisms of $R_1$-complexes.
\end{lemma}
\begin{proof}
For a finite $R_2$-module $N$ the complex $L\otimes_{R_2}N$ is bounded above and termwise flat over $R_1$ by the preceding calculation. Its augmentation to $N$ is a quasi-isomorphism since $L\to R$ is a quasi-isomorphism between bounded-above complexes of flat $R_2$-modules. The same assertions follow for bounded complexes of finite modules by finite filtrations.

Now $Z^*$ is the filtered union of the good truncations $\tau_{\le a}Z^*$. These are bounded complexes of finite modules since $Z^*$ is bounded below and $R_2$ is noetherian. Filtered colimits are exact and preserve $K$-flatness \cite[Tags \texttt{064K} and \texttt{06Y3}]{Stacks}. This proves $K$-flatness of $W(Z)$ and the assertion about the left arrow. Augmentation after $\lambda_Z$ gives this same arrow. Since $Z$ is homotopically projective, the augmentation on Hom is a quasi-isomorphism as well.
\end{proof}

\begin{lemma}\label{lem:variance}
There is an equivalence from the derived category of $\T$-bimodules to that of right $\T_D$-modules under which
\[
 \big(\Delta_\T,\ F_R|_{\T^e}\big)
 \quad\longmapsto\quad
 \big(\B_D(-,L)|_{\T_D},\ F_D(-,L)|_{\T_D}\big).
\]
It takes the evaluation arrow to the evaluation arrow.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:external} we can restrict right $\T_D$-modules along $\boxtimes$. To obtain a right module on $\T\otimes_k\T$ from a $\T$-bimodule $M$, take the derived coend
\[
 (\Psi M)(X,Z)=
       \int^{Y\in\T}_{\mathbf L} U(Y,Z)\otimes_k M(X,Y).
\]
The two-sided bar complex computes the coend. Both remaining variables are contravariant. By Lemma~\ref{lem:W},
\[
 U(Y,Z)\simeq\Hom_R(Y,Z^*)\cong\Hom_R(Z,Y^*),
\]
where the last isomorphism uses graded symmetry of the tensor product. Thus $U(Y,-)$ represents the derived dual of $Y$ up to quasi-isomorphism. Duality on $H^0(\T)$ is an anti-equivalence. Indeed $\RHom_R(k,R)\simeq k[-d]$ by the Koszul resolution over $P$ and adjunction. The biduality map on $k$ is adjoint to the identity of the dual and hence nonzero. It is therefore invertible. Since $k$ generates, biduality holds on all of $H^0(\T)$.

The coend takes $\T(-,X_0)\otimes_k\T(Y_0,-)$ to $\T(-,X_0)\otimes_k U(Y_0,-)$. On shifted morphisms in the second variable it acts by this duality. The images form a set of compact generators, so $\Psi$ is an equivalence.

For $M=\Delta_\T$ or $F_R|_{\T^e}$ the formula for $M(X,-)$ makes sense on arbitrary complexes. The action gives a map $\Psi M\to M(X,W(Z))$. On the bar complex it is the augmentation to the ordinary coend followed by composition. For $F_R$ the formula in bar length zero is $a\otimes\phi\otimes y\mapsto(-1)^{|a||\phi|}\phi\otimes a(y)$. These maps of right dg modules in $X,Z$ commute with evaluation by associativity.

To test them at a fixed $Z$, choose a bounded-above resolution $V_Z\to W(Z)$ by finite free modules. Such a map exists because we can lift a resolution of $Z^*$ through the quasi-isomorphism $W(Z)\to Z^*$ up to homotopy, using homotopical projectivity. By duality $V_Z$ belongs to $\T$. Replacing $W(Z)$ by $V_Z$ induces quasi-isomorphisms on the coends and the two targets. For Hom use homotopical projectivity of the sources. For tensor use $K$-flatness of both $V_Z$ and $W(Z)$. With $V_Z$ the comparison is co-Yoneda. Only the verification uses this objectwise choice.

It remains to identify the evaluation map after the exterior product. Consider the square
\[
 \begin{array}{ccc}
 X^*\otimes_{R_1}W(Z)&\longrightarrow&\Hom_{R_1}(X,W(Z))\\
 {\scriptstyle\mu}\big\downarrow&&\big\downarrow{\scriptstyle\nu}\\
 (X\boxtimes Z)^*\otimes_D L&\longrightarrow&\Hom_D(X\boxtimes Z,L).
 \end{array}
\]
The horizontal maps are evaluation and the lower dual is over $D$. The left vertical map is the tensor isomorphism
\[
 \mu(\phi\otimes l\otimes\psi)=
 (-1)^{|l||\psi|}(\phi\boxtimes\psi)\otimes l,
 \qquad
 (\phi\boxtimes\psi)(x\boxtimes z)
   =(-1)^{|\psi||x|}\phi(x)\boxtimes\psi(z).
\]
Termwise duality applies because only finitely many terms contribute in each total degree of $X\boxtimes Z$. The right vertical map is $\Hom_{R_1}(X,\lambda_Z)$ followed by tensor--Hom adjunction. Maps out of $X\otimes_{R_1}D\otimes_{R_2}Z$ are determined by their values on $x\otimes1\otimes z$, and the iterated Hom uses products. Thus $\nu$ is a quasi-isomorphism.

Tensor symmetry and evaluation make both vertical maps dg natural, with a homogeneous map $a$ acting on the dual by $\phi\mapsto(-1)^{|a||\phi|}\phi a$. On $x\boxtimes z$ both paths give $(-1)^{(|l|+|\psi|)|x|}\phi(x)\psi(z)l$. Indeed the exponent along the lower path is $|l||\psi|+|l|(|x|+|z|)+|\psi||x|$, which agrees modulo two on each nonzero term since $|\psi|+|z|=0$. This proves compatibility of the two evaluation arrows as maps of dg modules.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high}]
Lemma~\ref{lem:restriction} gives the quasi-isomorphism on restriction to $R$. To compute the fibre \eqref{eq:fibre}, apply \eqref{eq:restbim}, Lemma~\ref{lem:variance} and \eqref{eq:post} successively. We obtain
\begin{align}
 \RHom_{\B^e}(\Delta_\B,F_R)
 &\simeq\RHom_{\T^e}(\Delta_\T,F_R|_{\T^e})\notag\\
 &\simeq\RHom_{\T_D}(h_L,F_D(-,L)|_{\T_D})
 \simeq L^*\otimes_D L .\label{eq:computed}
\end{align}
In $k[[x,y]]$ the regular sequence defining $D$ has length $2c$. The diagonal module $R$ is cut out by the regular sequence $x-y,f(y)$ of length $n+c$. Koszul duality and adjunction therefore give $\RHom_D(R,D)\simeq R[-d]$. The unique cohomology module has the diagonal $D$-action, as one can check over $k[[x,y]]$. Since $L$ is $K$-flat, \eqref{eq:computed} represents $(R\Lt_D R)[-d]$, which has no cohomology above $d$. The homotopy cartesian square of Section~\ref{sec:graph} proves the theorem.
\end{proof}

\subsection{Restriction to the closed point}\label{sec:pts}

The same Koszul tower compares $\D_Q$ with the full dg subcategory on the closed point for any complete local complete intersection $Q$. By Lemma~\ref{lem:finite} idempotents already split in $\Dsg(Q)$, so we can take $\Pp_Q$ inside the Vogel model. Write $q_Q:\B_Q\to\D_Q$ for the projection. For the hypersurface case see Bi \cite[Theorem~A and Lemma~2.2]{Bi}.

\begin{proposition}\label{prop:pts}
The projection induces a Morita equivalence
\[
 \T_Q/(\T_Q\cap\Perf(Q))\longrightarrow\Pp_Q.
\]
The restricted Yoneda functor from $\D_Q$ to right $\Pp_Q$-modules is quasi-fully faithful in the derived sense. Restriction $\CC(\D_Q)\to\CC(\Pp_Q)$ is a quasi-isomorphism preserving braces.
\end{proposition}
\begin{proof}
First let $X$ have finite-length cohomology and $L'$ be perfect. We claim that every map $X\to L'$ in the bounded derived category factors through a perfect complex with finite-length cohomology. The endomorphism module of $X$ is finite and supported at the closed point, as we see by resolving the source by degreewise finite free modules and taking a bounded finite target. Thus some power of $\m_Q$ kills $\id_X$. For $r$ large the unit $X\to X\otimes K_r$ splits. Indeed at each successive cone the next multiplication is obtained by tensoring a zero morphism on $X$. Extend $X\to L'$ across the split map. Its adjoint $X\to L'\otimes K_r^*$ followed by evaluation at the unit of $K_r$ gives the desired factorization.

Given a roof $X\leftarrow X'\to Y$ with $X,Y\in\T_Q$ and perfect cone of the left arrow, apply the factorization to the map from $X$ to this cone. Taking the fibre of the first factor refines the roof to one in $\T_Q$ with cone in $\T_Q\cap\Perf(Q)$. Refining denominators which kill a morphism proves faithfulness in the same way. This is the criterion of Drinfeld \cite[Lemma~12.5]{Drinfeld}. Applying it in all shifts gives quasi-full faithfulness of the induced functor from the supported dg quotient to $\Pp_Q$ \cite[Theorem~3.4]{Drinfeld}. The image generates up to summands, proving Morita equivalence. In particular restriction along $\T_Q\to\Pp_Q$ is fully faithful on derived modules, also with an additional dg variable, by \cite[Propositions~4.6(ii) and~1.6.3]{Drinfeld}.

For the second assertion consider the map given by postcomposition
\[
 \D_Q(X,Y)\longrightarrow\RHom_{\mathcal P_Q}(h_X,h_Y),
 \qquad h_X=\D_Q(-,X)|_{\mathcal P_Q}.
\]
Both the ordinary Hom complex and the complex of finite-component maps have finite cohomology modules in each degree. The same holds for their quotient, so Lemma~\ref{lem:tower} applies. Tensoring by a bounded finite free complex preserves the finite-component ideal and commutes with the products and sums along the diagonals. Both tensor adjunctions therefore descend to the quotient, and Hom commutes with tensoring in the target by such a complex. The tensor functors preserve $\Pp_Q$, and $X\otimes K_r^*$ belongs to $\Pp_Q$. As in Lemma~\ref{lem:restriction}, precomposition adjunction and Yoneda give
\[
 \RHom(h_X,h_{Y\otimes K_r})\simeq
 \RHom(h_{X\otimes K_r^*},h_Y)\simeq
 \D_Q(X,Y)\otimes_Q K_r .
\]
Under these identifications postcomposition after tensoring with $K_r$ becomes the identity. The adjunctions commute with the transitions and with the maps into the towers. Taking homotopy limits in the second variable proves quasi-full faithfulness of restricted Yoneda. Restricting bimodules first in the contravariant variable and then in the covariant one, as in Lemma~\ref{lem:restriction}, shows that
\[
                   \CC(\D_Q)\longrightarrow\CC(\mathcal P_Q)
\]
is a quasi-isomorphism. As a restriction to a full dg subcategory it preserves braces.
\end{proof}

\subsection{Endomorphisms of the completed diagonal}\label{sec:full}

Theorem~\ref{thm:high} suffices for localization. To understand the comparison in low degrees, apply Proposition~\ref{prop:pts} over both $R$ and $D=R\widehat\otimes_k R$. For the diagonal $D$-module $R$ put
\[
                 H_\Delta^i=\Hom_{\Dsg(D)}(R,R[i]).
\]
The product is shifted composition. The following result over the completed tensor square is the analogue of Keller's comparison \cite[Theorem~1.1]{KelSing} for the ordinary enveloping algebra.

\begin{proposition}\label{prop:full}
There is an isomorphism of graded algebras
\[
             \HH^*_k(\D_R)\simeq H^*_\Delta.
\]
Under the identification $\HH_k^*(R)\simeq\Ext_D^*(R,R)$ constructed below, the map of Theorem~\ref{thm:high} on cohomology is the map on diagonal endomorphisms induced by the quotient functor.
\end{proposition}

\begin{proof}
Keep the free resolution $L\to R$ over $D$. Put $\T=\T_R$ and
\[
 M(X,Y)=\D_R(q_RX,q_RY) \quad(X,Y\in\T).
\]
By Proposition~\ref{prop:pts} and full faithfulness of restriction along the quotient in both variables we have
\[
 \HH^*(\D_R)\simeq\HH^*(\mathcal P_R)
                \simeq\Ext_{\T^e}^*(M,M).
\]
Apply the equivalence of Lemma~\ref{lem:variance} to the restriction of \eqref{eq:eval} to $\T^e$. The square in its proof compares the two evaluation arrows by dg module maps. Taking cones identifies the arrow $\Delta_\T\to M$ with
\[
 \B_D(-,L)|_{\T_D}\longrightarrow
                   \D_D(q_D(-),q_DL)|_{\T_D}
\]
since the maps from the cones to the quotients in \eqref{eq:eval} are quasi-isomorphisms. Write $h_{q_DL}=\D_D(-,q_DL)|_{\Pp_D}$. Proposition~\ref{prop:pts} for $D$ gives
\begin{align*}
 \Ext_{\T^e}^*(M,M)
 &\simeq\Ext_{\T_D}^*(q_D^*h_{q_DL},q_D^*h_{q_DL})\\
 &\simeq\Ext_{\mathcal P_D}^*(h_{q_DL},h_{q_DL})
 \simeq H^*\D_D(q_DL,q_DL)=H^*_\Delta.
\end{align*}
The last isomorphism is inverse to postcomposition. Thus the product is shifted composition in the displayed order. In particular no opposite algebra occurs.

For the ordinary diagonal the comparison of derived Hom complexes also follows from Shaul \cite[Corollary~4.3]{Shaul}, with the maximal ideal and the complete module $R$. To identify the map induced by the quotient we use the same functors in both calculations. Omitting the quotients above gives
\[
 \HH^*(R)\simeq\HH^*(\B_R)\simeq\HH^*(\T_R)
 \simeq \Ext_{\T_D}^*(\B_D(-,L),\B_D(-,L))
 \simeq\Ext_D^*(R,R),
\]
by Lemmas~\ref{lem:restriction}--\ref{lem:variance}. For a quotient $q$ write $u:\Delta_\B\to(q,q)^*\Delta_\D$ for the projection in \eqref{eq:eval}. The image $b'$ of a diagonal endomorphism $b$ of degree $i$ is characterized by
\[
                 (q,q)^*b'\circ u=u[i]\circ b.
\]
Indeed extension in both variables takes the diagonal to the diagonal and restriction is fully faithful, so this equation is the adjunction formula. The two actions on Keller's graph agree precisely for this class. Restrict to $\T_R$ and apply the comparison of arrows above. For a morphism $a:L\to L[i]$ the equation becomes naturality of postcomposition by $a$ and $q_Da$ with respect to the quotient projection. Uniqueness for $\T_R\to\Pp_R$ proves the assertion.
\end{proof}

We will use Proposition~\ref{prop:full} to compute products in Section~\ref{sec:excess}. To recover the equations we return to the actual cochain maps \eqref{eq:cochainmaps}, which carry the operations \eqref{eq:operad}.

\section{Reconstruction from the dg category}\label{sec:assembly}

A presentation of $R$ gives a list of operators to invert in \eqref{eq:Koszul}. Starting from the category alone, we can choose any sufficient list of positive even classes. By Lemma~\ref{lem:cover}, the high-degree comparison of Theorem~\ref{thm:high} will then identify the derived sections.

\begin{theorem}\label{thm:puncture}
Fix the operations \eqref{eq:operad}. For a minimal complete intersection presentation $R=P/(f)$ with $c\ge1$ the cdga
\[
                   \Zc(\D_R)=\cech^+\big(\F(\D_R)\big)
\]
exists and is equivalent to $Z_f$. Its equivalence class depends only on the $k$-linear dg Morita class of $\D_R$.
\end{theorem}
\begin{proof}
A Morita bimodule gives a triangular dg category as in Section~\ref{sec:graph}. Both restrictions on Hochschild cochains are quasi-isomorphisms by Keller \cite[\S4.6(b)]{KelMor}. They preserve the brace operations, so rectification and unitalization as in Section~\ref{sec:hk} give equivalences of cdgas. Thus the dg Morita class determines $\F$ up to equivalence.

Apply the same construction to \eqref{eq:cochainmaps}. Before we adjoin a unit, inclusion of letters identifies the induced cohomology maps with those of Theorem~\ref{thm:high}. Unitalization adds one copy of $k$ in degree zero. By Theorem~\ref{thm:hk} we get
\[
 k\times C_f\simeq\F(R)\xleftarrow{\sim}\F(\B_R)
              \xleftarrow{\sim}\F(\G)\longrightarrow\F(\D_R),
\]
where the last map induces an isomorphism in cohomology in all degrees greater than $d$. The list of elements $(0,t_a)$ of $k\times C_f$ is sufficient by the finiteness argument following \eqref{eq:Koszul}, valid also for $c=1$. Transport their cohomology classes through the equivalences and take their images in $H^*\F(\D_R)$. Lemma~\ref{lem:cover} applies at every step, and every nonempty localization kills the extra field factor. Thus
\[
          \Zc(\D_R)\simeq\cech^+(k\times C_f)
                     \simeq\cech(C_f;t)=Z_f .
\]
Lemma~\ref{lem:cover} gives independence of the list. Since the calculation works for any normalized choice in \eqref{eq:operad}, all such choices give equivalent cdgas on this class of categories.
\end{proof}

\subsection{The whole singularity category}

\begin{proof}[Proof of Theorem~\ref{thm:unmarked}]
Suppose $\D_R\simeq_{\mathrm{Morita},k}\D_S$. Restriction to compact objects gives a triangle equivalence $D_R\simeq D_S$. By Proposition~\ref{prop:recognition}, $S$ is a complete intersection with the same dimension and embedding codimension as $R$. Choose minimal presentations $R=P/(f)$ and $S=P'/(g)$. We have now proved the implications
\[
 \D_R\simeq_{\mathrm{Morita},k}\D_S
 \ \Longrightarrow\ Z_f\simeq Z_g
 \ \Longrightarrow\ (A_f,T_f)\cong(A_g,T_g)
 \ \Longrightarrow\ R\cong S .
\]
For the first implication use Theorem~\ref{thm:puncture}. Both presentations have at least two equations, so Theorem~\ref{extraction:theorem} gives the second. Proposition~\ref{prop:contact} gives the last. Conversely, a ring isomorphism induces a dg equivalence by extension of scalars.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ambient}]
Proposition~\ref{prop:dense} proves the triangulated assertion. Thus a dg embedding $\D_S\to\D_R$ induces an equivalence on the homotopy categories of perfect dg modules. Represent the quasi-functor on cofibrant models by derived tensor with its bimodule. Since morphisms into shifts compute the cohomology of the morphism complexes, this functor is a quasi-equivalence. Hence the embedding is a dg Morita equivalence, and Theorem~\ref{thm:unmarked} gives $S\cong R$. Extension of scalars proves the converse.
\end{proof}

\subsection{The closed point}

Restriction $\CC(\D_R)\to\CC(\Pp_R)$ is a quasi-isomorphism preserving braces by Proposition~\ref{prop:pts}. If we start with an equivalence of the two closed-point categories, we must still check that the second ring has at least two equations.

\begin{corollary}\label{cor:point}
Let $R$ be a complete local complete intersection of embedding codimension $b\ge2$ and let $S$ be any complete local ring. If $\Pp_S$ and $\Pp_R$ are dg Morita equivalent over $k$, then $S\cong R$.
\end{corollary}
\begin{proof}
Tate's formula and \eqref{eq:tail} give $P_R\ne0$, so $S$ is singular. Applying Proposition~\ref{prop:growth} to $P_S\to P_R\subseteq D_R$ shows that $S$ is a complete intersection with $1\le a\le b$. For the reverse inequality let $X\in P_S$ correspond to $k_R$. Tate's formula over $S$ and thick closure in each variable give $\dim_k\End^i(X)=O(i^{a-1})$, including the bounded case $a=1$. For $k_R$ these dimensions grow as a positive constant times $i^{b-1}$. Thus $b\le a$.

Choose minimal presentations $R=P/(f)$ and $S=P'/(g)$. For $Q=R,S$, Proposition~\ref{prop:pts} identifies the cdgas obtained from $\Pp_Q$ and $\D_Q$ by rectification and localization. The given equivalence therefore yields $Z_f\simeq Z_g$ by Theorem~\ref{thm:puncture}. As in Theorem~\ref{thm:unmarked}, Theorem~\ref{extraction:theorem} and Proposition~\ref{prop:contact} give $R\cong S$.
\end{proof}

The same conclusion holds if we enlarge either closed-point category. Once the ring is known to be Gorenstein, Lemma~\ref{lem:finite} recognizes the closed-point category inside any such enlargement.

\begin{corollary}\label{cor:interval}
Let $R,S$ be as in Theorem~\ref{thm:unmarked}. For $Q=R,S$ let $\Cat_Q$ be the full dg subcategory on any thick subcategory of $D_Q$ containing $P_Q$. If $\Cat_R$ and $\Cat_S$ are dg Morita equivalent over $k$, then $R\cong S$.
\end{corollary}
\begin{proof}
The inclusion $P_R\subseteq H^0\Cat_R$ makes $\Cat_R$ nonzero, so $S$ is singular. Restrict the induced triangle equivalence $H^0\Cat_S\to H^0\Cat_R$ to $P_S$ and apply Proposition~\ref{prop:growth}. Now both rings are Gorenstein. As in Matsui \cite[Proposition~4.6]{Mats}, Lemma~\ref{lem:finite} singles out the closed-point categories on both sides. The equivalence on perfect dg modules restricts to a quasi-equivalence of the corresponding full dg subcategories. Apply Corollary~\ref{cor:point}.
\end{proof}

\section{What do the low-degree Hochschild groups recover?}\label{sec:excess}

For an isolated singularity of positive dimension, $\HH^0_k(\D_R)$ and $\HH^2_k(\D_R)$ give exactly the pair \eqref{eq:target}. Along a singular curve there can be further classes, as in Section~\ref{sec:nodes}. We will locate them in the cone of the evaluation map and compute which of them are products of odd classes. We use $H_\Delta^*=\HH^*_k(\D_R)$ via Proposition~\ref{prop:full}. Put $A=A_f$, $T=T_f$, $\Omega^a=\bigwedge^a\coker(J^t)$ and $V_a=\Hom_R(\Omega^a,R)$.

\subsection{The trace on the Tate resolution}
Use coordinates $x,y$ on the two factors of $D=R\widehat\otimes_k R$. We need divided differences satisfying
\[
 f_j(x)-f_j(y)=\sum_i b_{ji}(x,y)(x_i-y_i),\qquad
 b_{ji}(x,x)=\partial_i f_j(x).
\]
Take $b_{ji}=\int_0^1(\partial_i f_j)(y+\tau(x-y))\,d\tau$, integrating coefficientwise. This choice is symmetric in $x,y$. We use the Tate resolution of the diagonal in the form
\begin{equation}\label{eq:tate}
 Q=K\otimes_D\Gamma_D(u_1,\ldots,u_c),\quad
 K=\bigwedge_D(e_1,\ldots,e_n),\quad
 de_i=x_i-y_i,\quad du_j=z_j=\sum_i b_{ji} e_i .
\end{equation}
The $e_i$ have degree $-1$ and the $u_j$ degree $-2$, with $d u_j^{[r]}=z_j u_j^{[r-1]}$ for $r>0$. For the polynomial construction see Buchweitz--Roberts \cite[Corollary~3.5, \S\S3.6--3.7 and Proposition~7.1]{BR}.

For nested complete intersection ideals, Kustin--\c Sega \cite[Definitions~3.2, 4.4 and Proposition~4.3]{KS} and Eisenbud--Schreyer \cite[Proposition~2.1 and Theorem~2.2]{ES} use exterior pairings to compare a resolution with its dual. Here we must check which functional generates the dualizing module of the diagonal. Let $\vol$ extract the coefficient of $e_1\cdots e_n$ and let $a_0$ denote the part of $a\in Q$ of divided-power degree zero. Define a functional of degree $d$ by
\[
 \eta(a)=\vol(z_1\cdots z_c\,a_0).
\]

\begin{lemma}\label{lem:trace}
The augmentation $Q\to R$ is a free resolution. The functional $\eta$ is a cocycle and multiplication followed by $\eta$ gives a quasi-isomorphism
\[
 L\colon Q[-d]\longrightarrow Q^\vee=\Hom_D(Q,D),\qquad
 L(sa)(b)=\eta(ab),
\]
where $sa$ has degree $|a|+d$.
\end{lemma}
\begin{proof}
Over $C=R_y[[x_1,\ldots,x_n]]$ the sequences $(x_i-y_i)$ and $(f_j(x))$ are regular with quotients $R$ and $D$ respectively. For the first translate the variables. For the second use the flatness proved before Lemma~\ref{lem:external}. Tensor their two Koszul resolutions over $C$. With $d w_j=f_j(x)$ in the second resolution, the elements $w_j-z_j$ are cycles in the tensor product. Augmenting in the two directions takes these cycles to $w_j$ and $-z_j$. Consequently
\[
 H^*(K)=\bigwedge_R([z_1],\ldots,[z_c]).
\]
Now filter $Q$ by divided-power degree. After taking Koszul homology we get the tensor product over $R$ of the complexes on one pair $u_j,z_j$ with $d u_j^{[r]}=z_j u_j^{[r-1]}$. Each splits as $R$ in degree zero and contractible pairs. The filtration is finite in each degree, proving that $Q$ resolves $R$.

The $z_j$ are cycles in $K$, and $\vol$ vanishes on Koszul boundaries. Differentiating a divided power introduces a repeated $z_j$ in the trace. Thus $\eta\,d_Q=0$, and the Leibniz rule gives $d_{Q^\vee} L(sa)=(-1)^d L(s\,d_Qa)$. Derived adjunction and the two regular sequences give
\[
 \RHom_D(R,D)[-c]\simeq
 \RHom_D(R,\RHom_C(D,C))\simeq\RHom_C(R,C)\simeq R[-n].
\]
Thus it suffices to check the image of the class of $1$ under $L$. Restriction to $K$ maps $H^d(Q^\vee)\simeq R$ to $H^d(K^\vee)\simeq H^{-c}(K)\simeq R$, where the middle identification is Koszul duality by $\vol$. It takes $[\eta]$ to the generator $[z_1\cdots z_c]$ up to sign. A surjection between free rank-one $R$-modules is invertible, so $[\eta]$ generates $H^d(Q^\vee)$.
\end{proof}

\subsection{The evaluation map}

Apply Chen--Wang \cite[Theorem~4.3 and Corollary~4.4]{CW} to the two diagonal modules over $D$. In the notation of Proposition~\ref{prop:full} the exact sequence is
\begin{equation}\label{eq:cw}
 \Tor^D_{d-i}(R,R)\xrightarrow{\nu_i}\Ext_D^i(R,R)
 \longrightarrow H_\Delta^i\longrightarrow
 \Tor^D_{d-i-1}(R,R)\xrightarrow{\nu_{i+1}}\Ext_D^{i+1}(R,R).
\end{equation}
Negative Tor groups are zero. For a related cone description see Liu--Zeng \cite[Proposition~3.9]{LZ}. We identify the arrows and the shifts. In the Vogel model the first map of complexes in \eqref{eq:eval} is
\[
 Q^\vee\otimes_D Q\ \longrightarrow\ \Hom_D(Q,Q),\qquad
 \lambda\otimes a\longmapsto
 \big(b\longmapsto(-1)^{|a||b|}\lambda(b)a\big).
\]
The source uses direct sums along the diagonals and the target uses products. The quotient computes morphisms in the singularity category. Projection induces the map $\Ext_D^i(R,R)\to H_\Delta^i$ given by the quotient functor. All maps are $R$-linear via the first factor of $D$.

Precompose this inclusion with $L\otimes1$ and augment the target copy of $Q$ in $\Hom_D(Q,Q)$. These changes are quasi-isomorphisms on the source and target respectively, since $Q$ is bounded above and free, hence $K$-flat and $K$-projective. The composite factors through the quasi-isomorphism $Q[-d]\otimes_D Q\to Q[-d]\otimes_D R$. The resulting map to $\Hom_D(Q,R)$ is
\begin{equation}\label{eq:norm}
 sa\otimes r\longmapsto
 \big(b\longmapsto r\,\overline{\eta(ab)}\big).
\end{equation}
The bar denotes reduction along the diagonal. Only degree zero in the augmented factor contributes, so the evaluation sign is $+1$. The source has $i$th cohomology $\Tor^D_{d-i}(R,R)$, giving the indexing of \eqref{eq:cw}. Formula~\eqref{eq:norm} vanishes on positive divided-power degree in either input. On exterior powers it is the pairing
\begin{equation}\label{eq:wedge}
 (\alpha,\beta)\longmapsto
 \vol(df_1\wedge\cdots\wedge df_c\wedge\alpha\wedge\beta)
\end{equation}
on the free module with basis $dx_i$. In particular the image has no component of positive polynomial degree on the cochain side.

\subsection{The weights of the evaluation cone}

The cone of \eqref{eq:norm} computes $H_\Delta^*$. We compare it with the twists of $\K=\K_f$ on $X=\PP_R^{c-1}$. Write $Q_j$ for the $j$th symmetric power complex of $[R^n\xrightarrow{J}R^c]$ in degrees $-1,0$, and set $Q_j=0$ for $j<0$. In the next formula duals are over $R$. Jiang's projective pushforward \cite[Theorem~5.6(2) and Remark~5.9]{Jiang}, with virtual rank $-d$, gives the generalized Eagon--Northcott complex
\[
 \RG(X,\K(j))\simeq \Cone(Q_{d-j}^\vee[d]\longrightarrow Q_j).
\]
The two complexes can meet only in degree $-j$ and only if $0\le j\le d$. After trivializing the determinant lines, the arrow there contracts with the maximal minors. When the Koszul complex resolves the ordinary zero scheme this contraction occurs in Zhao's categorical projection lemma \cite[Definition~3.4 and Lemma~3.5]{Zhao}. We need the complex also when it has negative cohomology.

Here is a direct verification of the arrow. Assume first $c\ge2$. In each exterior length $p$ split the Laurent monomial \v Cech complexes for $\OO(j-p)$ into cohomology and contractible pairs over $k$, and extend scalars to $R$. Eliminating the pairs leaves the two rows of Section~\ref{sec:cech}. Write $i,\pi$ for inclusion and projection and choose $h$ with $d_{\check C}h+hd_{\check C}=1-i\pi$, zero on the chosen representatives. For the signed Koszul differential $\delta$ the homological perturbation lemma \cite[\S\S2.1--2.4]{Crainic} gives the differential
\[
                 \pi\delta\sum_{r\ge0}(-h\delta)^ri
\]
on the two rows. Our $h$ is the negative of the homotopy in that convention. The sum is finite since $\delta$ lowers $p$.

By \v Cech degree only $r=0,c-1$ can contribute. The first term gives the row differentials. For $0\le j\le d$ the second goes from $p=j+c$ to $p=j$. Fix the $j$ indices that survive in a basis wedge of length $j+c$. Only contractions in the complementary $c$ indices contribute to its coefficient. Moving the survivors to the end reduces this coefficient to the weight-zero transgression computed in Section~\ref{sec:cech} for those $c$ columns, up to the exterior permutation sign and a common totalization sign. Thus we obtain the stated minors after one common normalization. If $c=1$ there is a single Laurent chart. Splitting the Koszul complex at $p=j$ gives the two parts of the same cone, joined by contraction with the row $J$.

Give $e_i,u_a$ weight one, counting divided powers with multiplicity. The cone of \eqref{eq:norm} joins chain weight $d-j$ to cochain weight $j$. After shifting by $[2j]$ the two complexes are $Q_{d-j}^\vee[d]$ and $Q_j$. Indeed the duals of divided powers are symmetric powers. An exterior factor of length $a$ in the chain term has degree $d-a-2(d-j-a)-2j=a-d$ before taking the cone. The differentials are the Koszul maps up to successive changes of signs, cf.\ Kontsevich \cite[\S A4, Theorem~3]{Kontsevich} for the homology calculation. The only possible joining map is \eqref{eq:wedge} in degree $-j$. Rescaling its source to match the chosen determinant lines gives
\begin{equation}\label{eq:en}
 H^i_\Delta\simeq\bigoplus_j\hyp^{i-2j}(X,\K(j))=H^i(Z_f)
                  \quad\text{as $R$-modules}.
\end{equation}
The last equality is \eqref{eq:twists}, with the same single-chart calculation for $c=1$. To compute products we will compose endomorphisms of $Q$.

\subsection{A bound in terms of the singular locus}

Put $s=\dim A$ and $\ell=d-s$. Each complex on the right of \eqref{eq:en} is exact off $V(I_c(J))$, since there $J$ is split surjective and the projective Koszul ideal is the unit ideal. For $0\le j\le d$ the free terms of its cone model, in the total degrees of $Z_f$, range from $2j-d-1$ to $2j$. The first $\ell$ degrees have zero cohomology by the depth argument of the Peskine--Szpiro acyclicity lemma \cite[Tag \texttt{00N0}]{Stacks}.

Indeed localize at a minimal prime in the support of the first nonzero cohomology module. The prime has height at least $\ell$ since $R$ is an equidimensional complete local complete intersection. The localized ring is Cohen--Macaulay. After $i$ exact steps the corresponding cokernel has depth at least $\ell-i$. For $i<\ell$ it cannot contain a nonzero kernel of finite length. For $j>d$ the cochain terms start no earlier than $j$ and the same argument applies. For $j<0$ the chain terms end no later than $j-1$.

Suppose $d\ge1$. In total degrees $i=0,1,2$ every nonzero summand satisfies $0\le2j-i\le s+1$. Indeed for $0\le j\le d$ the first possible degree is $2j-s-1$. For $j>d$ we need $i\ge j+\ell$, leaving only $d=1,j=2,\ell=0,i=2$.

In particular, if $s=0$, the only weights in degrees zero and two are zero and one respectively. The cochain complex in weight zero contributes the quotient of $R$ by the maximal minors. In weight one the term of degree two is $R^c$ modulo the columns of $J$. This gives \eqref{extraction:pieces} also for $c=1$, when $X=\Spec R$. In degree two the exterior term $V_2$ has weight two and is exhausted by the image of $\nu_2$. Thus
\[
 \HH^0_k(\D_R)\cong A,\qquad \HH^2_k(\D_R)\cong T,\qquad
 \im\bigl(\HH^0_k(\D_R)\to\End_k\HH^2_k(\D_R)\bigr)\cong R/\Ann_R T .
\]
Indeed the quotient functor takes multiplication by $r\in R$ to the same scalar on the diagonal, so the first two identifications give the ordinary $A$-action on $T$.

For $s=2$ the class of a function gives the weight-zero term $A$ in degree zero. The other contribution in this degree comes from $\ker\nu_1$ in weight one. In all three degrees the summands are
\[
 \begin{array}{c|ccc}
 i & j=0&j=1&j=2\\ \hline
 0&A&\ker\nu_1&0\\
 1&0&V_1/\im\nu_1&\ker\nu_2\\
 2&0&T&V_2/\im\nu_2 .
 \end{array}
\]
Here $\nu_i$ denotes the restriction $\Omega^{d-i}\to V_i$ of \eqref{eq:wedge}, with negative exterior powers zero. Indeed, in cochain weight $i$ and degree $i$ the cycle condition on an exterior $i$-vector is precisely that it annihilate wedges involving the $df_a$. This gives $V_i$. At the last chain position, boundaries are generated by wedges with the $df_a$, giving the quotient $\Omega^{d-i}$ at the source of $\nu_i$. For $s=1$ the same table holds with $\ker\nu_2=0$. In degree $-1$ only $\ker\nu_0$ in weight zero remains when $s=1$.

\subsection{Multiplication along a singular curve}

Suppose $s=1$. We ask whether products of odd classes account for the summands $\ker\nu_1$ and $V_2/\im\nu_2$ in the table. First we determine where the products land. The involution interchanging the factors of $D$ acts on $Q$ by negating $e_i,u_a$, since the divided differences are symmetric. It acts on endomorphisms by conjugation and preserves the finite-component ideal. The character of the trace is $(-1)^d$. Thus the cochain part of weight $j$ and the chain part of weight $d-j$ both have character $(-1)^j$, the latter because of the trace factor. The signs on $H^1_\Delta,H^{-1}_\Delta$ are therefore $-,+$ respectively. Hence
\[
             H^1_\Delta H^1_\Delta\ \subseteq\ V_2/\im\nu_2,\qquad
             H^1_\Delta H^{-1}_\Delta\ \subseteq\ \ker\nu_1 .
\]

Up to signs these maps are exterior multiplication and contraction. To see the first, lift $v\in V_1$ to a closed $D$-linear derivation of $Q$ of degree one. Choose lifts to $D$ of its values on $e_i$. We can then choose its values on $u_a$ since applying the lift to $z_a$ gives an element with zero augmentation, hence a boundary. Extend to divided powers in characteristic zero. Composing two such lifts and augmenting on exterior pairs gives exterior multiplication. The involution excludes any component in $T$.

For the second product, postcomposition on $Q^\vee\otimes_D Q$ acts on the output factor. Replace the dual factor by the shifted resolution using Lemma~\ref{lem:trace}. Up to the overall shift, products of the cycles $e_i\otimes1-1\otimes e_i$ lift the exterior basis under augmentation of the second factor. Acting on that factor by the lifted derivation and then augmenting gives contraction. The connecting map of the finite-component sequence intertwines this action up to the degree sign.

To compute these products at the generic point of a component of the singular locus, let $\p$ be its prime, $\mathfrak P$ the inverse image under $D\to R$ and $D'=\widehat{D_{\mathfrak P}}$. The map $D\to D'$ is flat and $D'\otimes_D R\simeq\widehat{R_{\p}}$. Each weight in \eqref{eq:en} involves a finite free complex, so we may extend scalars. We form the Jacobian over $k$ before doing so. In particular the columns differentiating the parameters remain present.

For compatibility with products in fixed degrees, shift the finite list of source and target objects by the same sufficiently negative integer. Truncating free resolutions then represents them in the singularity category by high syzygies, which are maximal Cohen--Macaulay. Their positive Ext to $D$ vanishes. The same holds after flat extension to $D'$, using resolutions by free modules of finite rank in each degree. Thus degree-zero morphisms between these representatives are stable Hom on both sides by Chen--Wang \cite[Proposition~4.5]{CW}. The quotient by maps factoring through free modules commutes with flat extension, being the cokernel of evaluation between finite modules. Composition is induced by module maps. This justifies base change for products without changing the ground field in the original Hochschild calculation.

\subsubsection{The product of two nodes revisited}\label{sec:local}

Return to $R=k[[x,y,u,v]]/(xy,uv)$ at the generic point of the $x$-axis. With $K=k((x))$ and $B=K[[u,v]]/(uv)$ as in Section~\ref{sec:nodes}, the parameter derivation $\partial_x$ lifts. Its exterior product with $u\partial_u$ gives the extra bivector. Under \eqref{eq:wedge} the torsion form $u\,dv=-v\,du$ gives the extra class in degree zero. It is the contraction of $dx\wedge u\,dv$ by $\partial_x$. In particular
\[
           \dim_K H_\Delta^0=\dim_K H_\Delta^2=2
\]
after extending scalars to $B$. Both extra classes are products of odd classes.

\subsubsection{A varying transverse hypersurface}\label{sec:moving}

When the transverse singularity varies along a line, both product maps can miss a linear class. Put
\[
 h=y^2+2z^2+3w^2,\quad G=y^4+z^4+w^4,\quad a=yz^2w^2,\quad b=y^2zw^2,
\]
\[
 R=k[[s,x,y,z,w]]/(sx+h,\ x^4+G+a+sb).
\]
The first equation is an irreducible quadric and the second is nonzero modulo it, so $d=3$, $c=2$. Work in the maximal-minor quotient and put $\mathfrak a=(y,z,w)$. The minor on $s,x$ gives $4x^4=sb$. Thus $G$ and the minors of $J_{h,G}$ in $y,z,w$ belong to $\mathfrak a^5$. These homogeneous quartics have no common projective zero. Indeed, if $\nabla G=\lambda\nabla h$, each nonzero coordinate has square $\lambda c_i/2$ with $c_i=1,2,3$ respectively. The fourth powers cannot sum to zero. For large $N$ we can express all monomials of degree $N$ in the ideal generated by the quartics, so $\mathfrak a^N=\mathfrak a^{N+1}$. Nakayama's lemma gives nilpotence of $\mathfrak a$ and then of $x$. Conversely the equations and minors vanish on the $s$-axis. This axis is therefore the reduced singular locus.

At its generic point put $K=k((s))$ and $S=K[[y,z,w]]$. In the completed ring eliminate $x$ to get $B=S/(F)$ with $F=G+a+sb+s^{-4}h^4$. Elimination of $dx$ leaves $ds,dy,dz,dw$ with the relation $dF$. Equivalently we split off a unit entry in $J$ by row and column operations, changing the complementary pairing by a unit. Write $K_\bullet$ for the Koszul algebra over $B$ on $(F_s,F_y,F_z,F_w)$. After this base change \eqref{eq:wedge} gives
\[
 H^1_\Delta\simeq H_1(K_\bullet),\quad
 H^{-1}_\Delta\simeq H_1(K_\bullet),\quad
 V_2/\im\nu_2\simeq H_2(K_\bullet),\quad
 \ker\nu_1\simeq H_2(K_\bullet).
\]
The first and third groups are cycles in the indicated polyvector degrees modulo boundaries. For the other two use the ambient volume to identify $p$-forms modulo $dF$ with $(4-p)$-vectors modulo Koszul boundaries. The kernel condition becomes the cycle equation. Both products under consideration now become multiplication in Koszul homology. Powers of the determinant of a basis change do not affect their images.

Let $Q'=S/(F_y,F_z,F_w)$ with maximal ideal $\mathfrak q$. The three initial cubics form a regular sequence. Successive quotients by elements with nonzerodivisor initial form give
\[
 \gr Q'=K[y,z,w]/(y^3,z^3,w^3),\qquad \mathfrak q^7=0.
\]
Put $p=[F]$, $q=[F_s]$ in $Q'$. The Koszul algebra on $(F,F_s,F_y,F_z,F_w)$ over $S$ projects quasi-isomorphically both to $K_\bullet$ and to $K_{Q'}(p,q)$, by regularity of $F$ and of the three partials in $y,z,w$ respectively. The Euler relation in $y,z,w$ gives $p=-[a+sb]/4$, and $q=[b]$ since $h^4$ has order eight. A change of generators replaces $(p,q)$ by $([a],[b])$.

The degree-five symbols of $a,b$ are independent. Thus $F_s\notin(F,F_y,F_z,F_w)$, so the parameter derivation does not lift. The ideal $([a],[b])$ has dimension three, with the additional socle monomial $y^2z^2w^2$. After splitting off the unit entry, both $A$ and $T$ are isomorphic to $Q'/(p,q)$ and have dimension $27-3=24$. The degree-two Koszul homology is
\[
 0:_{Q'}(a,b)=K\cdot[w]\oplus\mathfrak q^2
\]
where $[w]$ is the class of $w$. Indeed multiplication of a linear form by $a,b$ reads its $y,z$ coefficients in the socle. Independence in degree five forces both coefficients of every one-cycle to lie in $\mathfrak q$. Thus determinants of pairs of cycles lie in $\mathfrak q^2$. Conversely,
\[
 (z,0),\ (w,0),\ (0,y),\ (0,w),\ (y,-z)
\]
are cycles whose determinants give the six quadratic monomials modulo $\mathfrak q^3$. The products span a $Q'$-submodule since either factor can be multiplied by a scalar. Nakayama's lemma now gives both product images equal to $\mathfrak q^2$, of dimension $23$. Each misses the class $[w]$ in the $24$-dimensional annihilator. Thus $H^0_\Delta$ and $H^2_\Delta$ both have dimension $48$ after base change, and dividing out by the indicated odd products leaves dimension $25$ in each degree.

\subsection{The associative dg algebra of the diagonal}\label{sec:assoc}

The products above come from composition on the Tate resolution. Could we use this associative dg algebra directly in the reconstruction argument by replacing it with a commutative model? The next example explains why the choice of operations in Section~\ref{sec:hk} matters.

\begin{proposition}\label{prop:associative}
For $R=k[[x,y,s]]/(x^3,y^2)$, the dg algebra of Vogel endomorphisms of the diagonal is not quasi-isomorphic as an associative dg algebra to a commutative dg algebra.
\end{proposition}
\begin{proof}

On the resolution $Q$ in \eqref{eq:tate} put $r=x_1-x_2$, $z=(x_1+x_2)/2$, using subscripts for the two copies. Let $t$ lower the divided exponent corresponding to $x^3$ by one, and let $m,q$ denote exterior multiplication and contraction in the $x$ direction. The divided difference for $x^3$ is $3z^2+r^2/4$. In the endomorphism algebra, with differential the graded commutator with $d_Q$, we have
\[
 dm=r,\quad dq=t(3z^2+r^2/4),\quad
 m^2=q^2=0,\quad mq+qm=1 .
\]
The operator $t$ is closed and commutes with all the operators shown.

We will distinguish the Vogel quotient from commutative dg algebras by maps out of a fixed free associative dg algebra. Let $F$ have free generators $a_1,\ldots,a_5$ with
\[
 |a_j|=j+1,\quad d a_j=\sum_{i=1}^{j-1}(-1)^{i-1}a_i a_{j-i}.
\]
In $d^2$ the two terms for each ordered triple cancel. The same cancellation makes $w=\sum_{i=1}^5(-1)^{i-1}a_i a_{6-i}$ a cycle. Define a map $F\to\End_D(Q)$ by
\[
 a_1=zt,\qquad a_2=t(q/3-trm/12),\qquad a_4=t^3m/36,\qquad
 a_3=a_5=0.
\]
Indeed $da_2=(zt)^2$, $a_2^2=-t^3r/36$ and $da_4=-a_2^2$. These operators take $w$ to $-t^4/108$ and hence $a_1w$ to $-zt^5/108$. The latter class survives in the Vogel quotient. Indeed augmentation gives the monomial $-xt^5/108$ in the polynomial part of the ordinary cochain complex. The boundaries in that part form the ideal $(x^2t,y t_2)$, where $t_2$ corresponds to $y^2$. The map to the quotient induces an isomorphism in degree ten by \eqref{eq:cw}.

In any graded commutative dg target of a map from $F$, the images of $a_3,a_5$ are closed and $[a_1]^2=[a_1a_3]=0$ by the equations for $a_2,a_4$. In this target $w=2a_1a_5+a_3^2$ and $a_1w=d(2a_2a_5+\tfrac12a_4a_3)$.

It remains to see that existence of a map from $F$ with nonzero image of $[a_1w]$ is invariant under associative dg quasi-isomorphisms. Through a surjective quasi-isomorphism we can lift successively on the five generators by acyclicity of the kernel. For a general quasi-isomorphism $D_1\to D_2$ take the pullback $D_1\times_{D_2,\mathrm{ev}_0}D_2[u,du]$. Projection to $D_1$ and evaluation at one to $D_2$ are surjective quasi-isomorphisms, since polynomial integration contracts the kernel at zero and the two evaluations agree on cohomology. This proves the proposition.
\end{proof}

\section{Fully faithful functors from the closed point}\label{sec:operators}

We return to Theorem~\ref{thm:point}. Let $R$ be a complete intersection of embedding codimension $b\ge2$, $S$ a singular complete local ring and $F:P_S\to D_R$ a fully faithful triangle functor. Put $M=F(k_S)$. By Proposition~\ref{prop:growth}, $S$ is a complete intersection, $1\le a=\ecodim S\le b=\ecodim R$ and $\im F=\gen{M}\subseteq P_R$. For $a\ge2$, Corollary~\ref{cor:dimension} gives $\dim S=\dim R$. To apply Corollary~\ref{cor:point} in the dg case, we need to prove $\gen{M}=P_R$.

Choose $N\in\Db(\mathrm{mod}\,R)$ representing $M$. We determine the support of $N$ using cohomology operators chosen on the target. We impose no compatibility on $F$.

\subsection{Cohomology operators}
Choose
\[
 R=A/(f_1,\ldots,f_b),\qquad A=k[[x_1,\ldots,x_n]],\qquad
 f_j\in (x)^2,\qquad \Op=k[\chi_1,\ldots,\chi_b],\quad|\chi_j|=2,
\]
where $f$ is a regular sequence. For $L\in\Db(\mathrm{mod}\,R)$ put $E(L)=\Ext_R^*(k_R,L)$. We identify $\Op$ with the polynomial subalgebra of $E(k_R)$ used by Liu--Pollitz \cite[\S\S2.1--2.3]{LP}, writing their homological degree $-2$ as cohomological degree two.

\begin{lemma}\label{lem:act}
There are commuting natural transformations $\chi_j:\id\to[2]$ on $\Db(\mathrm{mod}\,R)$, compatible with shifts, whose values at $k_R$ give the indicated operators. They descend to $D_R$. As a graded $\Op$-module $E(k_R)$ is free of rank $2^n$, and \eqref{eq:tail} is $\Op$-linear in the range of the isomorphism.
\end{lemma}
\begin{proof}
Use the resolution $Q$ of the diagonal over $D=R\widehat\otimes_k R$ from \eqref{eq:tate} and Lemma~\ref{lem:trace}, with $c=b$. Write $x$ for the right variables, $y$ for the left, and $w_j$ for the divided-power generators. Thus $Q=D\otimes\bigwedge(e_1,\ldots,e_n)\otimes\Gamma(w_1,\ldots,w_b)$, with $de_i=x_i-y_i$ and $dw_j=\sum_i b_{ji}(x,y)e_i$. The divided differences $b_{ji}$ belong to $(x,y)$ by minimality.

Let $\delta_j:Q\to Q[2]$ lower the $j$th divided exponent by one, giving zero at exponent zero. These chain maps commute. The roofs
\[
                   R\xleftarrow{\sim} Q\xrightarrow{\delta_j}Q[2]
                            \xrightarrow{\sim}R[2]
\]
give morphisms over the ordinary tensor square $R\otimes_k R$ by restriction of scalars. Derived tensor on the left with a complex of right modules gives the natural transformations $\chi_j$. Naturality for the morphisms inverted in the Verdier quotient gives descent to $D_R$. Since the degree is even, precomposition and postcomposition with the operators agree on shifted Hom. This also proves compatibility with \eqref{eq:tail}.

By the flatness calculation in Section~\ref{sec:quot}, $Q$ is bounded above and termwise flat over the left copy of $R$. At $k_R$ we can therefore set $y=0$. We obtain the minimal resolution $K_R\otimes\Gamma(w)$, where $K_R$ is the Koszul dg algebra on the $x_i$. This resolution is also semifree over $K_R$, filtered by divided-power degree. Applying $\Hom_{K_R}(-,k_R)$ gives zero differential and the basis dual to the divided monomials. Composites of the $\delta_j$ followed by augmentation represent this basis. They generate $\Ext^*_{K_R}(k_R,k_R)$ as a polynomial algebra. Forgetting to $R$ gives exactly the subalgebra of \cite[\S2.3]{LP}. Applying $\Hom_R(-,k_R)$ adds the dual exterior basis, giving rank $2^n$.
\end{proof}

\subsection{The dimension of the support}
Write $\V(L)=\Supp_{\Op} E(L)$. We use affine cones, whose inclusions can equivalently be tested on homogeneous primes \cite[\S1.7]{LP}. The modules $E(L)$ are finite over $\Op$. Indeed each $x_i$ acts by zero on $E(-)$ because it kills $k_R$. The triangles of the successive Koszul factors therefore give an injection
\[
                    E(L)\hookrightarrow E(L\otimes_R K_R).
\]
The right side is finite over $\Op$ by Lemma~\ref{lem:act} and d\'evissage, since $L\otimes_R K_R$ has bounded finite-length cohomology. The left side is finite by noetherianity.

\begin{lemma}\label{lem:lower}
We have $\dim\V(N)\ge a$. If $\V(N)=\Spec\Op$, then $\gen{M}=P_R$.
\end{lemma}
\begin{proof}
If $\dim\V(N)\le a-1$, the Hilbert polynomial in each parity gives $\dim_k E(N)^i=O(i^{a-2})$. For $a=1$ this bound would mean eventual vanishing. By \eqref{eq:tail} the same bound holds for $\dim_k\Hom_{D_R}(k_R,M[i])$. Closing the first variable under shifts, cones and summands gives the bound for $\dim_k\End^i(M)$ since $M\in P_R$. This contradicts \eqref{eq:growth}.

Now suppose $\V(N)=\Spec\Op$. Apply Liu--Pollitz \cite[Theorem~3.1]{LP} to $k_R,N$ in $\Db(\mathrm{mod}\,R)$. The ring $R$ is locally a complete intersection. At the maximal ideal $\V(k_R)=\Spec\Op=\V(N)$, and at every other prime $k_R$ localizes to zero. Thus $k_R\in\gen{N}_{\Db(\mathrm{mod}\,R)}$. Passing to the quotient gives $P_R\subseteq\gen{M}$, as desired.
\end{proof}

\subsection{The linear equations of the support}

Assume $a\ge2$ for the rest of this section. When $a=b$ Lemma~\ref{lem:lower} already proves generation. To exclude $a<b$ we need the equations of $\V(N)$. They come from the action of the target operators on $M$. Full faithfulness identifies its graded endomorphism ring with the stable cohomology algebra of $k_S$. Put
\[
     \widehat E_S=\bigoplus_{i\in\Z}\End^i_{D_S}(k_S),\qquad
                       E_S=\Ext_S^*(k_S,k_S).
\]
The products are shifted composition. Resolve $k_S$ by a complex of free modules of finite rank in each degree. Its Vogel endomorphism complex computes both the stable algebra of Avramov--Veliche \cite[\S1.3]{AV} and the graded endomorphisms in $D_S$ by Chen--Wang \cite[Theorem~3.13(2) and Proposition~4.1]{CW}. These identifications respect both products and the comparison from $E_S$.

\begin{lemma}\label{lem:bivector}
There is a graded algebra retraction $\pi:\widehat E_S\to E_S$ with square-zero kernel. Write $Z^2(E_S)$ for the elements of degree two commuting with all of $E_S$. There is a $k$-linear projection
\[
                   Z^2(E_S)\longrightarrow W,\qquad \dim_k W=a ,
\]
whose kernel consists of nilpotent elements.
\end{lemma}
\begin{proof}
Avramov--Veliche \cite[Proposition~8.5]{AV} give the retraction for $a\ge2$. Let $V=E_S^1$ and take for $W$ the span of the central degree-two generators in Sj\"odin's presentation \cite[Theorem~5]{Sj}, cf.\ \cite[\S8.2]{AV}. In this presentation $E_S$ is generated by $V,W$ with $W$ central and
\[
                 xy+yx=B(x,y)\in W \qquad (x,y\in V)
\]
for a symmetric bilinear map $B$. The ordered square-free products of a basis of $V$ form a free basis over $\Sym W$. Indeed the relations give spanning and Tate's series gives equality of dimensions. In particular
\[
           E_S^2=W\oplus\bigwedge\nolimits^2 V,\qquad
            x\wedge y\longmapsto (xy-yx)/2 .
\]
Let $V_0=\{x:B(x,V)=0\}$. We claim that the central part of the second summand is $\bigwedge^2 V_0$. For $z\in V$ we have
\[
                 [xy,z]=xB(y,z)-B(x,z)y
\]
for the ordinary commutator. Since $V\otimes W\to E_S^3$ is injective, a central bivector has zero contraction with every functional $\lambda B(-,z)$ for $z\in V$ and $\lambda\in W^\vee$. These functionals span the annihilator of $V_0$. In a basis adapted to $V_0$, the simultaneous kernel is precisely $\bigwedge^2 V_0$. Its image lies in the positive-degree part of the exterior algebra on $V_0$ and hence consists of nilpotent elements. Projection onto $W$ proves the assertion.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:linear}
The support $\V(N)$ is a linear subspace of dimension $a$. Each linear equation of this subspace acts nilpotently on $M$.
\end{lemma}
\begin{proof}
Evaluation at $M$ followed by full faithfulness gives a unital graded ring homomorphism
\[
              \Op\longrightarrow \End^*_{D_R}(M)
                             \xrightarrow{\ \sim\ }\widehat E_S .
\]
Here the iterated shift isomorphisms of $F$ identify the products. The image of $\Op$ is central by Lemma~\ref{lem:act}. Composing in degree zero with $\pi$ gives a field embedding $\sigma:k\to k$. It is surjective. Indeed $\End_{D_R}(M)$ is finite dimensional over $k$, so its quotient $E_S^0=k$ is finite over the algebraically closed field $\sigma(k)$.

In degree two, composition with $\pi$ and the projection of Lemma~\ref{lem:bivector} gives a $\sigma$-semilinear map $\psi:\Op^2\to W$. Put $L=\ker\psi$. For $\ell\in L$ some power of $\ell_M$ vanishes, since its image in $E_S$ is nilpotent and $\ker\pi$ is square-zero. By naturality this power kills $\Hom^*_{D_R}(k_R,M)$ and hence the high-degree part of $E(N)$ by \eqref{eq:tail}. Since $E(N)$ is bounded below, a further power takes every degree into that range. Thus $\V(N)\subseteq V(L)$ and
\[
           a\le\dim\V(N)\le\dim V(L)=\operatorname{rank}\psi\le a ,
\]
where the first inequality is Lemma~\ref{lem:lower}. The linear space $V(L)$ is irreducible, so equality of dimensions gives $\V(N)=V(L)$. Its linear equations are exactly the elements of $L$.
\end{proof}

\subsection{Thickenings in a normal direction}\label{sec:normal}

A natural transformation can vanish on a generator and have arbitrarily large nilpotence order on its thick closure. For example, multiplication by $t$ vanishes on $k$ in $\Db(\mathrm{mod}\,k[t])$ and has order $q$ on $k[t]/(t^q)$. Suppose $a<b$ and choose a nonzero linear equation $v$ of the support in Lemma~\ref{lem:linear}. We know that a power of $v$ vanishes on $M$. We will thicken the support in the $v$ direction and use two independent parameters on the support to bound the action of $v$ on these thickenings.

\subsubsection{Extension across the origin}

\begin{lemma}\label{lem:uniform}
Let $A_q=k[u_1,\ldots,u_a,v]/(v^q)$, with all variables of degree two, $a\ge2$ and $q\ge1$. Let $G$ be a direct sum of $r$ graded shifts of $A_q$. Write $G_{\ge m}=\bigoplus_{i\ge m}G^i$. For each integer $m$, any degree-zero $A_q$-linear endomorphism of $G_{\ge m}$ extends uniquely to such an endomorphism of $G$. If it is nilpotent, its $r$th power is zero.
\end{lemma}
\begin{proof}
Inverting $u_1$ or $u_2$ makes the inclusion $G_{\ge m}\to G$ an isomorphism. The two localized endomorphisms agree on the overlap. Inside $G_{u_1u_2}$ we have
\[
                           G_{u_1}\cap G_{u_2}=G .
\]
Indeed we can check this coefficientwise in the basis $1,v,\ldots,v^{q-1}$ over $k[u_1,\ldots,u_a]$. The intersection gives the unique extension and respects composition. In particular the extension of a nilpotent endomorphism is nilpotent.

Order the free generators by degree. A degree-zero map takes each generator to a combination of generators of no higher degree. On blocks of equal degree its entries are in $k$. If the map is nilpotent, these diagonal blocks are nilpotent scalar matrices. Triangularizing them makes the entire matrix strictly triangular of size $r$, independently of $q$.
\end{proof}

\subsubsection{From scalar actions to cohomology operators}

To apply this bound we will transport the action of $S$ through $F$. For $X\in P_S$ put
\[
                     H^j_F(X)=\Hom_{D_R}(k_R,F(X)[j]).
\]
An element $s\in S$ acts by postcomposition with $F(s\id_X)[j]$. Each such endomorphism is $k$-linear on the target group and commutes with the action of $\Op$ by precomposition. The map from $S$ to the ring of endomorphisms need not be $k$-linear. Write $v_Y$ for the value of a homogeneous operator $v\in\Op$ on $Y\in D_R$.

\begin{lemma}\label{lem:transfer}
Fix positive integers $p,r$ and $v\in\Op^2$ with $v_M^p=0$. There exists $B$ depending only on $p,r$ and the embedding dimension of $S$ with the following property. Suppose $X\in P_S$ and $s^r H^j_F(X)=0$ for every $s\in\m_S$ and $j\ge m$. Then $v^B$ kills $H^j_F(X)$ for $j\ge m$.
\end{lemma}
\begin{proof}
Let $s_1,\ldots,s_e$ minimally generate $\m_S$. Put $d_i=2^{i-1}r$ for $1\le i\le e+1$. Represent $X$ by a maximal Cohen--Macaulay module $U$ and let $X_i$ be the image in $D_S$ of
\[
                  U\otimes_S K_S(s_1^{d_1},\ldots,s_i^{d_i}),
                       \qquad 0\le i\le e .
\]
The triangles
\[
               X_{i-1}\xrightarrow{s_i^{d_i}}X_{i-1}
                         \longrightarrow X_i\longrightarrow X_{i-1}[1]
\]
show that all $X_i$ belong to $P_S$ since $X_0=X$. We claim that $s^{d_{i+1}}$ kills $H^j_F(X_i)$ for every $s\in\m_S$ and $j\ge m$. This holds by hypothesis for $i=0$. The long exact sequence expresses $H^j_F(X_i)$ as an extension of subquotients of $H^j_F(X_{i-1})$ and $H^{j+1}_F(X_{i-1})$. The maps commute with the $S$-actions because they do so before applying $F$. Thus doubling the exponent suffices. In particular $s_i^{d_i}$ acts by zero on $H^j_F(X_{i-1})$ for $j\ge m$. The second arrows therefore induce an injection of graded $\Op$-modules
\[
              H^{\ge m}_F(X)\ \lhook\joinrel\longrightarrow\ H^{\ge m}_F(X_e).
\]
All tensor products were formed on the source side.

The complex representing $X_e$ has cohomology in $[-e,0]$. The Koszul homotopies show that the ideal $(s_1^{d_1},\ldots,s_e^{d_e})$ kills this cohomology. The ideal contains $\m_S^D$ for $D=1+\sum_{i=1}^e(d_i-1)$. Each cohomology module therefore has a filtration of length at most $D$ by sums of copies of $k_S$. Taking cohomological truncations expresses $F(X_e)$ as an iterated extension with at most $(e+1)D$ factors, each a finite sum of shifts of $M$.

In a triangle $A\to C\to A'\to A[1]$ the equalities $v_A^j=0$ and $v_{A'}^l=0$ imply $v_C^{j+l}=0$, by the argument of Linckelmann \cite[Proposition~2.9]{Lin}. Indeed $v_C^l$ factors through $A[2l]$ by naturality and exactness, and the next $j$ powers kill this factor. It follows that $v^B$ vanishes on $F(X_e)$ for $B=p(e+1)D$. By naturality it kills $H^*_F(X_e)$, so the injection gives the required bound.
\end{proof}

\subsection{Generation at the closed point}
\begin{proof}[Proof of the triangulated assertion of Theorem~\ref{thm:point}]
It remains to prove $a=b$ and $\gen{M}=P_R$. Suppose $a<b$. By Lemma~\ref{lem:linear} we can choose coordinates such that
\[
 \Op=k[u_1,\ldots,u_a,v_1,\ldots,v_{b-a}],\qquad
                      \V(N)=V(v_1,\ldots,v_{b-a}).
\]
Put $v=v_1$ and choose $p$ with $v_M^p=0$. For $q\ge1$ start with $k_R$ in $\Db(\mathrm{mod}\,R)$ and successively take cones of the operators
\[
                        v_2,\ldots,v_{b-a},v^q .
\]
For an operator of degree $j$ on the current object $Z$ take the cone of $Z[-j]\to Z$. Write $Y_q$ for the final object. It has finite-length cohomology. Since the displayed operators form a regular sequence on the free module $E(k_R)$, Lemma~\ref{lem:act} and the Hom sequences of the cones give
\begin{equation}\label{eq:cones}
 E(Y_q)=E(k_R)\otimes_{\Op} A_q,\qquad
 A_q=k[u_1,\ldots,u_a,v]/(v^q),\qquad
 \operatorname{rank}_{A_q} E(Y_q)=r=2^n .
\end{equation}
Injectivity at each step removes the kernel term of the long exact sequence, so the free generators keep their original degrees.

Thus $Y_q$ has support $\V(N)$ at the maximal ideal and vanishes at every other prime. Liu--Pollitz \cite[Theorem~3.1]{LP} gives $Y_q\in\gen{N}_{\Db(\mathrm{mod}\,R)}$. Passing to $D_R$, we get $\bar Y_q\cong F(X_q)$ for some $X_q\in P_S$. The image therefore contains these thickenings for every $q$.

For each $q$ choose $m=m(q)$ so that \eqref{eq:tail} identifies $H^{\ge m}_F(X_q)$ with the corresponding truncation of \eqref{eq:cones}. Every $s\in\m_S$ acts nilpotently on $X_q$, since $\End(X_q)$ is finite dimensional and the image of $S$ is a local quotient. Its transported action on the truncation is $A_q$-linear because it commutes with precomposition and $\Op\to A_q$ is surjective. By Lemma~\ref{lem:uniform}, $s^r$ kills this truncation for every $s\in\m_S$.

Lemma~\ref{lem:transfer} supplies a single $B$ such that $v^B$ kills $H^{\ge m(q)}_F(X_q)$ for all $q$. Choose $q>B$. In \eqref{eq:cones} multiplication by $v^B$ is nonzero on $u_1^j$ times any free generator for arbitrarily large $j$. Thus it is nonzero above the threshold $m(q)$, a contradiction. We conclude that $a=b$, and Lemma~\ref{lem:lower} gives $\im F=P_R$.
\end{proof}

\begin{proof}[Proof of the dg assertion of Theorem~\ref{thm:point}]
The triangulated assertion identifies the image of a dg embedding $\Pp_S\to\D_R$ with $P_R$. Comparing morphisms into all shifts, as in Theorem~\ref{thm:ambient}, gives a dg Morita equivalence $\Pp_S\simeq_{\mathrm{Morita},k}\Pp_R$. Corollary~\ref{cor:point} gives $S\cong R$. Conversely a ring isomorphism identifies the two closed-point dg categories. Compose this equivalence with $\Pp_R\to\D_R$.
\end{proof}

\section{Hypersurfaces}\label{sec:geometry}

We consider two questions in codimension one. First, when $S$ is a hypersurface, which subcategories of $D_R$ can occur as the image of $P_S$? This is the only singular source left by Proposition~\ref{prop:growth} and Theorem~\ref{thm:point}. We will see that the image is supported at one point of the space of cohomology operators. We then turn to isolated hypersurfaces and ask how to reconstruct such a singularity from an ordinary stable endomorphism algebra.

For a space $Z$ let $\Spcl(Z)$ be the lattice of specialization-closed subsets, and for a triangulated category $\Cat$ let $\Thick(\Cat)$ be the lattice of thick subcategories.

\subsection{The associated hypersurface}
Use the presentation $R=A/(f_1,\ldots,f_b)$ of Section~\ref{sec:operators}. Consider the diagram
\[
 Y=V\Big(\sum_{j=1}^b T_j f_j\Big)\ \subset\ \PP^{b-1}_A,\qquad
 \Spec R\xleftarrow{\ \pi\ }\PP^{b-1}_R\xrightarrow{\ i\ }Y .
\]
The $T_j$ are homogeneous coordinates. Since $A$ is excellent, $\Sing Y$ is closed \cite[Tag \texttt{07QS}]{Stacks}. Write $\D_Y$ for the dg singularity category of coherent sheaves on $Y$, with the same convention on perfect dg modules. The functor
\begin{equation}\label{eq:orlov}
                    \Phi=i_*\pi^*:\D_R\xrightarrow{\ \sim\ }\D_Y
\end{equation}
is a dg Morita equivalence. On homotopy categories this is Orlov's theorem \cite[Theorem~2.1]{Orlov} in the generality of Burke--Walker \cite[Theorem~A.4 and Remark~A.5]{BW}. The base $\Spec A$ is regular noetherian of finite dimension and $f$ is a regular section. Both ambient schemes are regular, so the relative singularity categories there agree with the absolute ones. The schemes have ample line bundles and enough locally free sheaves. We use the usual identification of bounded coherent derived categories \cite[Tag \texttt{08E0}]{Stacks}.

For the dg assertion, $\pi$ is flat and $i$ is a regular closed immersion. On the chart $T_l=1$ we can replace $f_l$ in the regular sequence by $\sum T_j f_j$. The remaining $b-1$ equations then cut out $i$ in $Y$. Thus the exact functor $i_*\pi^*$ on coherent sheaves preserves perfect complexes and induces a functor on dg quotients \cite{Drinfeld}. Full faithfulness in all shifts gives quasi-full faithfulness, and the image generates.

\begin{proposition}\label{prop:lattice}
There are order isomorphisms
\[
              \Thick(D_R)\ \cong\ \Thick(H^0\D_Y)
                    \ \cong\ \Spcl(\Sing Y).
\]
For an irreducible closed subset $V\subset\Sing Y$ with its reduced structure, $\gen{\OO_V}$ corresponds to $V$. In particular $\gen{k(p)}$ corresponds to $\{p\}$ for any closed point $p\in\Sing Y$. The analogous assertion holds for any affine complete local hypersurface.
\end{proposition}
\begin{proof}
The first isomorphism follows from \eqref{eq:orlov}. For the second apply Stevenson \cite[Theorem~7.7, Corollary~7.9 and Lemma~7.11]{Stev}. The equation of $Y$ is a regular section of $\OO(1)$ on the regular scheme $\PP_A^{b-1}$. This line bundle is ample since the base is affine. Hence all localizing subcategories in the stable derived category are submodules, and those generated by compact objects correspond to specialization-closed subsets.

By Krause \cite[Theorem~1.1]{Kr} the compact objects of the stable derived category give the idempotent completion used here. Passing to compact objects gives the classification \cite[Theorem~3.4]{KellerDG}, cf.\ \cite[Theorem~3.1 and Corollary~10.5]{Stev} and \cite[Remark~2 and Corollary~5]{KrStev}. Stevenson's Lemma~7.11 identifies the support of $\OO_V$ with $V$. For an affine hypersurface use the trivial ample line bundle on its affine regular ambient scheme.
\end{proof}

\subsection{Which points give embeddings?}\label{sec:hyper}

Since $Y$ is projective over a local base, its closed points are precisely the closed points of the fibre $\PP_k^{b-1}$ over $\n=(x)\subset A$. Every point of this fibre is singular on $Y$ because $f_i\in\n^2$. For a closed point $p$ of the fibre set
\[
                       B_p=\widehat{\OO}_{Y,p}.
\]
On the chart $T_l=1$, if $p$ has coordinates $\lambda_j$ for $j\ne l$, then
\begin{equation}\label{eq:completed}
 B_p=k[[x_1,\ldots,x_n,(t_j)_{j\ne l}]]
       \big/\Big(f_l+\sum_{j\ne l}(\lambda_j+t_j)f_j\Big).
\end{equation}
The equation is nonzero of order at least two. Thus $B_p$ is a singular hypersurface of dimension $n+b-2$.

\begin{lemma}\label{lem:excision}
The functor taking a complex to its completed stalk at $p$ induces a dg Morita equivalence from the full dg subcategory of $\D_Y$ on $\gen{k(p)}$ to $\Pp_{B_p}$.
\end{lemma}
\begin{proof}
The completed stalk functor is exact and preserves perfect complexes. Orlov \cite[Lemma~2.1]{OrComp} identifies the full subcategory of $\Db(\Coh Y)$ with cohomology supported at $p$ with the bounded derived category of coherent sheaves supported there. These sheaves are the finite-length $B_p$-modules, since each is defined on a finite infinitesimal neighbourhood of $p$ and completion leaves these neighbourhoods unchanged. Apply the same lemma on $\Spec B_p$.

This equivalence identifies the supported perfect complexes. Indeed perfection can be tested at $p$ since the other stalks vanish. Faithfully flat completion detects perfection, for instance by testing eventual Tor vanishing with the residue field. By Orlov \cite[Lemma~2.6]{OrComp} the quotients by the supported perfect complexes embed fully faithfully in the respective singularity categories. Both schemes are separated noetherian of finite dimension with enough locally free sheaves. By d\'evissage, on each side the skyscraper generates the supported category under shifts and cones. Taking summands gives the required thick subcategories. The exact functors on complexes induce the comparison on dg quotients, and full faithfulness in every shift gives the dg assertion.
\end{proof}

\begin{theorem}\label{thm:hyp}
Let $S$ be a singular complete local hypersurface. The images in $H^0\D_Y$ of dg embeddings $\Pp_S\to\D_R$ followed by $\Phi$ are exactly the subcategories
\[
                \gen{k(p)}\qquad
           (p\in\PP^{b-1}(k),\quad \Pp_S\simeq_{\rm Morita}\Pp_{B_p}).
\]
For fully faithful triangle functors $P_S\to D_R$ the same image description holds with the condition $P_S\simeq P_{B_p}$ as triangulated categories.

For dg embeddings the permitted points are exactly those for which the two hypersurface equations become formally contact equivalent after adjoining hyperbolic pairs to the equation of smaller dimension.
\end{theorem}
\begin{proof}
A singular local hypersurface has just one closed point in its singular locus. By Proposition~\ref{prop:lattice}, $P_S$ is the unique minimal nonzero thick subcategory of $D_S$. Its fully faithful image is again minimal since every thick subcategory of the image pulls back to one in the source. Every point of $\Sing Y$ specializes to a closed point. Hence its minimal nonempty specialization-closed subsets are the closed singletons. Thus the image is $\gen{k(p)}$ for a unique $p$, and Lemma~\ref{lem:excision} identifies the induced dg category with $\Pp_{B_p}$.

Conversely, compose an equivalence $\Pp_S\simeq\Pp_{B_p}$ with the inverse equivalence of Lemma~\ref{lem:excision}, the inclusion in $\D_Y$ and $\Phi^{-1}$. This realizes the indicated image. The same proof with triangle equivalences gives the assertion for triangle functors. The criterion in terms of equations is Bi's hypersurface theorem \cite[Theorem~A]{Bi}. A hyperbolic pair replaces $g$ by $g+uv$ in two new variables.
\end{proof}

\begin{example}\label{ex:sharp}
For $R=k[[s,x,y]]/(x^2,y^2)$ take $p=[1:1]$. The equation in \eqref{eq:completed} is $x^2+(1+t)y^2$. Set $u=x+\sqrt{-1}\sqrt{1+t}\,y$ and $v=x-\sqrt{-1}\sqrt{1+t}\,y$. The change of coordinates is invertible since $\sqrt{1+t}$ is a unit. It gives $B_p\cong k[[s,t,u,v]]/(uv)=S$. Thus Lemma~\ref{lem:excision} gives the embedding of the introduction, with $\dim S=3$ and $\dim R=1$. A fully faithful triangle functor on the whole category would be an equivalence by Proposition~\ref{prop:dense}, contradicting Proposition~\ref{prop:recognition}.

We can see here why Lemma~\ref{lem:uniform} needs two parameters. Over $k[u,v]/(v^q)$, multiplication by $v/u$ is a degree-zero endomorphism of the truncation in degrees at least $2q$, since every monomial in that range is divisible by $u$. Its $(q-1)$st power takes $u^q$ to $uv^{q-1}\ne0$, while its $q$th power vanishes. The nilpotence index is $q$ even in rank one.
\end{example}

\begin{example}\label{ex:strata}
For integers $m\ge0$ and $b\ge2$ take
\[
                R=k[[s_1,\ldots,s_m,x_1,\ldots,x_b]]/(x_1^2,\ldots,x_b^2).
\]
The minimal nonzero thick subcategories of $D_R$, with their induced dg structures, have exactly $b$ distinct dg Morita classes. Indeed let $p$ have $h$ nonzero homogeneous coordinates. After permuting variables and rescaling by square roots of units we obtain the equation
\[
                   x_1^2+\cdots+x_h^2+\sum_{j=h+1}^b t_j x_j^2
\]
in $m+2b-1$ variables, with $b-1$ parameters $t_j$ in all. For fixed $h$ the equations agree. For different $h$ the quadratic ranks differ. The dimensions are equal, so Bi \cite[Theorem~A]{Bi} distinguishes the dg categories. Yet all these hypersurfaces have the same reduced singular locus, cut out by the $x_i$. Where some $x_i$ is a unit, use the partial with respect to $x_i$ if $i\le h$ and with respect to $t_i$ if $i>h$. Along $(x)$ the equation has order at least two.
\end{example}

\subsection{Reconstruction from stable endomorphism algebras}\label{sec:stable}

We now prove Theorem~\ref{thm:stable}. A derived equivalence of two ordinary algebras identifies one of them with the endomorphism algebra of a tilting complex over the other. Can we realize the resulting endomorphism algebra by a cluster tilting object over the first hypersurface? We construct such an object for tilting complexes of arbitrary length. We then recover a dg Morita equivalence and apply Theorem~\ref{thm:puncture} with a single equation.

Let $Q$ be an isolated hypersurface singularity of odd dimension $d$ and put $\Cat=\CM(Q)$. By Buchweitz's equivalence and Lemma~\ref{lem:finite}, $\Cat=D_Q=P_Q$. Indeed maximal Cohen--Macaulay modules are locally free off the closed point, so their stable morphism spaces have finite length. Auslander--Reiten duality gives the Serre functor $[d-1]$, and hypersurface periodicity gives $[2]\simeq\id$ \cite[Section~1]{BIKR}. Since $d$ is odd, $[2]$ is also a Serre functor and $\Cat$ is $2$-Calabi--Yau.

Fix a cluster tilting object $T$ in $\Cat$ and put $A=\End_{\Cat}(T)$. Serre duality makes $A$ symmetric \cite[Theorem~1.7(a)]{BIKR}. Let $\mathrm K_A=\mathrm K^b(\proj A)$ be the homotopy category of bounded complexes of finite projective right modules. A tilting complex $P$ generates $\mathrm K_A$ under shifts, cones and summands and satisfies $\Hom_{\mathrm K_A}(P,P[i])=0$ for $i\ne0$. The functor $F=\Cat(T,-)$ identifies $\add T$ with $\proj A$. Choose a functorial period $[2]\simeq\id$ for the calculation. For $V,W\in\add T$ periodicity and rigidity give
\begin{equation}\label{eq:stable-rows}
          \Cat(V,W[q])\cong
          \begin{cases}
             \Hom_A(FV,FW)&q\text{ even},\\
             0&q\text{ odd}.
          \end{cases}
\end{equation}

\subsubsection{Lifting a tilting complex}

Represent objects of $\Cat$ by dg Yoneda modules over $\D_Q$. In a matrix on $\bigoplus_i V_i[-i]$ the entries from position $i$ to position $i+p$ have offset $p$. By a twist we mean a matrix $\delta$ of degree one satisfying $\partial\delta+\delta^2=0$, where $\partial$ is the differential on the endomorphism complex before twisting.

\begin{lemma}\label{lem:stable-lift}
Let $P\in\mathrm K_A$ be tilting. Fix $V_i\in\add T$ with identifications $FV_i\simeq P^i$. The sum $\bigoplus_i V_i[-i]$ admits a twist with strictly positive offsets whose offset-one component lifts $d_P$. For every such twist the totalization $X$ satisfies
\[
               \End_{\Cat}(X)\simeq\End_{\mathrm K_A}(P),
                        \qquad \Cat(X,X[1])=0 .
\]
\end{lemma}
\begin{proof}
Write $L_p^n$ for the matrices of total degree $n$ and offset $p$. Each entry has internal degree $n-p$. We use ordinary matrix composition and differential $(-1)^i d_{V_i}$ on $V_i[-i]$. Thus $\partial$ preserves offsets, and composition adds them.

Choose a closed $\delta_1\in L_1^1$ lifting $d_P$. On internal cohomology
\[
 E_1^{p,q}=H^{p+q}(L_p,\partial)=\bigoplus_i\Cat(V_i,V_{i+p}[q])
\]
the commutator with $\delta_1$ squares to zero because $d_P^2=0$. By \eqref{eq:stable-rows} only even rows occur. Functoriality of the period identifies the row differential with $h\mapsto d_Ph-(-1)^p h d_P$, since $p+q$ and $p$ have the same parity. The row cohomology is therefore
\begin{equation}\label{eq:stable-row-cohomology}
 E_2^{p,2j}=\Hom_{\mathrm K_A}(P,P[p]),\qquad E_2^{p,2j+1}=0 .
\end{equation}
The tilting condition leaves only column zero. We have computed these groups using $\delta_1$ alone, before constructing the higher components of the twist.

We seek $\delta=\sum_{s\ge1}\delta_s$ with $\delta_s\in L_s^1$. At offset two, $d_P^2=0$ allows us to solve $\partial\delta_2=-\delta_1^2$. Suppose $r\ge3$ and $b=\sum_{s<r}\delta_s$ solves the equations below offset $r$. Set $C=\partial b+b^2$. The identity $\partial C+[b,C]=0$ gives
\[
               \partial C_r=0,\qquad [\delta_1,C_r]=-\partial C_{r+1}.
\]
Thus $[C_r]$ is a row cocycle in bidegree $(r,2-r)$. Since this column vanishes in \eqref{eq:stable-row-cohomology}, we can choose a $\partial$-closed $z\in L_{r-1}^1$ such that $C_r+[\delta_1,z]$ is an internal boundary. Adding $z$ to $b$ changes $C_r$ by $[\delta_1,z]$ and leaves all lower equations unchanged, since $2r-2>r$. Add $\delta_r$ to cancel the remaining boundary. There are only finitely many offsets, so this constructs a twist.

For any such twist the resulting dg module is a finite iterated extension of the $V_i[-i]$, hence represents an object $X$ of $\Cat$. Filter its dg endomorphism algebra by matrices of offsets at least $p$, allowing negative $p$ as well. The differential is $\partial+[\delta,-]$. The filtration is finite and multiplicative. Its spectral sequence has second page \eqref{eq:stable-row-cohomology} and converges in total degree $p+q$ to $\Cat(X,X[p+q])$. The single surviving column gives odd-degree vanishing and the algebra isomorphism in degree zero.
\end{proof}

\subsubsection{The derived equivalence class}

Pass to basic representatives by taking one copy of each indecomposable summand. This preserves the additive closure and changes the endomorphism algebra only up to Morita equivalence.

\begin{proposition}\label{prop:stable-partners}
The basic finite-dimensional algebras derived equivalent over $k$ to $A$ are precisely $\End_{\Cat}(X)$ for basic cluster tilting objects $X$ in $\Cat$.
\end{proposition}
\begin{proof}
Let $B$ be basic with $A\der B$. By Rickard's theorem \cite[Theorem~6.4]{Rickard} there is a tilting complex $P$ over $A$ with endomorphism algebra $B$. Lemma~\ref{lem:stable-lift} gives a rigid $X$ with $\End_{\Cat}(X)\cong B$. Since $B$ is basic, so is $X$. The number of indecomposable summands of $X$ is $\rank K_0(\mathrm K_B)=\rank K_0(\mathrm K_A)$, the number for $T$. Thus $X$ is cluster tilting by the summand criterion \cite[Corollary~4.5(b)]{AIR}. In our Frobenius setting this follows from Buan--Iyama--Reiten--Scott \cite[Theorem~I.1.8(b),(c)]{BIRS}. A rigid object extends to a cluster tilting object, and all basic cluster tilting objects have the same number of summands. For the triangulated version see Zhou--Zhu \cite[Theorem~2.6 and Proposition~3.5(2)]{ZZ}.

Conversely take a basic cluster tilting object $X$. Complete a minimal right $\add T$-approximation to a triangle
\[
                  V_{-1}\xrightarrow{a} V_0\longrightarrow X
                      \longrightarrow V_{-1}[1].
\]
Such approximations exist by Hom-finiteness. Rigidity of $T$ and surjectivity of $FV_0\to FX$ give $\Cat(T,V_{-1}[1])=0$, hence $V_{-1}\in\add T$. The two-term complex $FV_{-1}\xrightarrow{Fa}FV_0$ in degrees $-1,0$ is silting by Adachi--Iyama--Reiten \cite[Theorem~4.7]{AIR}. Thus it generates and has no positive self-extensions. Since $A$ is symmetric the identity is a Serre functor on $\mathrm K_A$, so negative self-extensions vanish as well. The cone of $a$ is a twisted lift of this tilting complex and represents $X$. Lemma~\ref{lem:stable-lift} and Rickard's theorem prove the converse.
\end{proof}

Mizuno \cite[Theorem~4.1]{Miz} gives the two-term correspondence on objects, and Yang \cite[Theorem~3.16]{Yang} identifies the endomorphism algebras. The converse also follows from Kortegaard \cite[Theorem~A]{Kort}. The forward implication realizes the endomorphism algebra of a tilting complex of arbitrary length. In this cluster tilting setting it gives the exhaustiveness conclusion of August \cite[Corollary~3.14]{August} without assuming finiteness of the set of basic maximal rigid objects.

\subsubsection{Returning to the hypersurface}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Take $T=M$ and $B=\sEnd_{Q'}(M')$, replacing both objects by basic representatives. Suppose $A\der B$. Proposition~\ref{prop:stable-partners} gives a cluster tilting object $X$ over $Q$ with $\End_{\Cat}(X)\cong B$. The approximation triangle in the preceding proof exists for every target. Taking approximations by $\add X$ shows that $X$ generates $D_Q=P_Q$. Likewise $M'$ generates $D_{Q'}=P_{Q'}$.

Write $U_X,U_{M'}$ for the dg endomorphism algebras in the respective dg singularity categories. By generation and dg Yoneda the perfect categories of these dg algebras identify with $D_Q$ and $D_{Q'}$, with free modules corresponding to $X$ and $M'$. The free modules are $2\Z$-cluster tilting objects since the corresponding additive closures are stable under $[2]$. For either dg algebra $U$ the pair in the derived Auslander--Iyama correspondence is
\[
                        (H^0U,H^{-2}U)\simeq(B,B).
\]
Indeed, for $h:X\to X[-2]$ the action is $bhc=b[-2]\circ h\circ c$. A functorial period identifies this bimodule with the regular bimodule, and the same calculation applies to $M'$. The algebra $B$ is basic and finite dimensional with separable semisimple quotient over $k$. Injectivity in the correspondence of Jasso--Muro \cite[Theorem~A]{JM}, in the dg formulation of \cite[Theorem~4.2.1]{JKM}, gives a zigzag of quasi-isomorphisms $U_X\simeq U_{M'}$. By generation this yields $\D_Q\simeq_{\mathrm{Morita},k}\D_{Q'}$.

We can now use Theorem~\ref{thm:puncture} with $c=1$. Write $Q=k[[x_0,\ldots,x_d]]/(f)$. In \eqref{eq:Koszul} invert the sole operator $t$. Set $\eta=0$ and reduce modulo $f$ by the Koszul resolution of $Q$ as in Section~\ref{sec:cech}. With $\epsilon_i=t^{-1}\xi_i$ we obtain
\begin{equation}\label{eq:stable-Tjurina}
       \Zc(\D_Q)\simeq
       \operatorname{Kosz}_Q(\partial_0 f,\ldots,\partial_d f)
                   \otimes_k k[t,t^{-1}],
       \qquad |\epsilon_i|=-1,\quad |t|=2 .
\end{equation}
Since the singularity is isolated, the partial derivatives generate an $\m_Q$-primary ideal by the formal Jacobian criterion. Over the infinite field $k$, prime avoidance gives $d$ independent linear combinations forming a system of parameters. They are a regular sequence since $Q$ is Cohen--Macaulay. Complete the combinations to an invertible change of the $d+1$ Koszul generators. Resolving the regular sequence leaves one further equation, so the Koszul cohomology is concentrated in degrees $0,-1$. The Laurent powers of $t$ have even degrees. Hence
\[
 H^0\Zc(\D_Q)\simeq Q/(\partial_0 f,\ldots,\partial_d f)=A_f .
\]
Here $T_f$ is the regular $A_f$-module. Thus the same commutative model as in higher codimension gives the Tjurina algebra recovered by Hua--Keller \cite[Theorem~5.9]{HK}. The dg Morita equivalence identifies the two Tjurina algebras. Since the two equations involve the same number of variables, the formal Mather--Yau theorem \cite[Proposition~2.1 and Theorem~1.2]{GP} gives $Q\cong Q'$.

Conversely, transport $M'$ along a ring isomorphism to a cluster tilting object over $Q$. Its endomorphism algebra is unchanged, so Proposition~\ref{prop:stable-partners} gives the required derived equivalence.
\end{proof}

\begin{corollary}[Donovan--Wemyss conjecture {\cite{DonW,JKM}}]\label{cor:curve-point}
Let $p_i:X_i\to\Spec Q_i$ be projective crepant resolutions with smooth source of isolated compound Du Val threefold singularities. Their ordinary contraction algebras satisfy
\[
              \Lambda_{\mathrm{con}}(p_1)\der\Lambda_{\mathrm{con}}(p_2)
                         \quad\Longleftrightarrow\quad Q_1\cong Q_2 .
\]
\end{corollary}
\begin{proof}
Each $Q_i$ is a hypersurface of dimension three. Wemyss's correspondence \cite[Corollary~4.14]{Wem}, as stated in \cite[Theorem~1.3.1]{JKM}, identifies the contraction algebras with stable endomorphism algebras of basic cluster tilting objects. Theorem~\ref{thm:stable} gives the equivalence.

More explicitly, suppose the two algebras are derived equivalent. By Proposition~\ref{prop:stable-partners} a cluster tilting object over $Q_2$ realizes $\Lambda_{\mathrm{con}}(p_1)$. Wemyss's converse gives a resolution $p'_2$ with $\Lambda_{\mathrm{con}}(p'_2)\cong\Lambda_{\mathrm{con}}(p_1)$. This is the reduction of Jasso, Keller and Muro \cite[Corollary~1.3.3]{JKM}, obtained there from August's theorem. With $B=\Lambda_{\mathrm{con}}(p_1)$ the pair $(B,B)$ identifies the two $2\Z$-derived contraction algebras as in \cite[Theorem~3.1.1]{JKM}. Formula~\eqref{eq:stable-Tjurina} then recovers the base in fixed dimension.
\end{proof}

\section{The graded centre at the closed point}\label{sec:centres}

What can one recover from $P_R$ after forgetting its dg enhancement? We will recover the seminormalization of the projectivized singular scheme with its polarization and projection to the seminormalized singular locus.

Let $R=A/(f)$, $A=k[[x_1,\ldots,x_n]]$, be a minimal complete intersection presentation with $c\ge1$ equations. For an essentially small triangulated category $\Cat$ write $\Ze(\Cat)$ for the nonnegative even part of its graded centre, with degrees halved. Thus
\[
 \Ze(\Cat)=\bigoplus_{j\ge0}\{\alpha:\id_\Cat\to[2j]\text{ natural}:
                              \alpha_{X[1]}=\alpha_X[1]\}.
\]
Naturality and compatibility with shifts make shifted composition commutative. We use restriction and passage to quotients as in Krause--Ye \cite[Proposition~2.3]{KY}. Put $\Gam=\Ze(P_R)_{\red}$. The nilradical is homogeneous, as we see by successively removing the highest homogeneous component of a nilpotent element.

With $A_f=R/I_c(J)$ and $T_f=\coker J$ as in \eqref{eq:target}, write
\[
        L=\Sym_{A_f}T_f,\qquad
        \Sigma_R=\Proj_R\Sym_R T_f=\Proj L .
\]
The two presentations of $\Sigma_R$ give the same $\OO(1)$ since $I_c(J)$ annihilates $T_f$ and all positive symmetric powers agree. Using $A_f$ in degree zero removes the vertices of the affine cone over the regular locus. Write $\Sing R=\Spec (A_f)_{\red}$ for the reduced singular locus. For $c\ge2$ the dg reconstruction of Section~\ref{sec:assembly} gives the full polarized scheme. The following comparison uses only the triangulated category.

\begin{theorem}\label{thm:subintegral}
Restriction is an isomorphism $\Ze(D_R)\to\Ze(P_R)$. Scalars and the Eisenbud operators induce a finite subintegral inclusion of graded rings
\begin{equation}\label{eq:gradedmain}
                    L_{\red}\ \lhook\joinrel\longrightarrow\ \Gam .
\end{equation}
In particular the map of affine spectra is a homeomorphism inducing isomorphisms of residue fields at every point.
\end{theorem}

Subintegrality means bijectivity on spectra with unchanged residue fields. We check this even at the vertices of the fibres and at nonhomogeneous primes.

\begin{corollary}\label{cor:semigeometry}
The triangulated category $P_R$ determines the diagram of schemes
\[
  (\Spec L)^{\sn}\longrightarrow(\Sing R)^{\sn},
     \qquad \Sigma_R^{\sn}\longrightarrow(\Sing R)^{\sn}
\]
and the pullback of $\OO_{\Sigma_R}(1)$ to $\Sigma_R^{\sn}$. Here $X^{\sn}$ denotes the seminormalization of the reduction. At the point corresponding to $\p\in\Sing R$ it determines the reduced projective fibre with its polarization
\[
                 \big(\PP_{\kappa(\p)}^{\,\ecodim R_\p-1},\OO(1)\big).
\]
In particular it recovers $\ecodim R_\p$ at every singular prime.
\end{corollary}

A $k$-linear equivalence also preserves the $k$-structures. To recover the polarized fibre we take the fibre of the intrinsic projection before seminormalization and then reduce it.

Matsui \cite[Theorem~4.4 and Corollary~4.13]{Mats} proves a homeomorphism and a localization result for singular equivalences of excellent Gorenstein local rings that are locally hypersurfaces off the closed point. Liu \cite[Theorem~4.6]{Liu} identifies the vanishing locus of the annihilator of a strongly generated singularity category. Liu--Zeng \cite[Theorem~1.1]{LZ} construct a finite cover of the singular locus from a dg category. We use natural transformations of triangle functors. We first extend them from $P_R$ to $D_R$. Evaluation on a strong generator gives a finite algebra, whose fibres we then compute using stable cohomology of the local residue fields.

\subsection{Extending natural transformations}

Here ordinary inverse limits of morphism groups take the place of the homotopy limits in Proposition~\ref{prop:pts}.

\begin{lemma}\label{lem:extend}
For any complete noetherian Gorenstein local ring the restriction of the nonnegative even graded centre to the thick closure of the residue field is an isomorphism.
\end{lemma}
\begin{proof}
For this proof $R$ is any complete noetherian Gorenstein local ring and $k$ denotes its residue field. As in the proof of Lemma~\ref{lem:finite}, all morphism groups are finite over $R$ and all idempotents split. Choose generators $b_1,\ldots,b_e$ of the maximal ideal. For $X\in D_R$ and positive integers $r_i$ set
\[
             X(\mathbf r)=X\otimes_R K_R(b_1^{r_1},\ldots,b_e^{r_e})
\]
with the Koszul complex in nonpositive degrees. Tensoring by a perfect complex descends to the singularity category. Each $X(\mathbf r)$ belongs to $P_R$ by finite-length cohomology. The units in degree zero give maps $i_{\mathbf r}:X\to X(\mathbf r)$. They commute with the transitions which multiply the $i$th exterior generator by $b_i$ when decreasing $r_i$ by one.

For all $U,X\in D_R$ these maps give an isomorphism
\begin{equation}\label{eq:limit}
             \Hom(U,X)\longrightarrow\varprojlim_{\mathbf r}\Hom(U,X(\mathbf r)).
\end{equation}
For a single $b$ the cone triangle gives an exact sequence
\[
 0\to\Hom(U,X)/b^r\to\Hom(U,X\otimes K_R(b^r))
     \to (0:_{\Hom(U,X[1])}b^r)\to0 .
\]
The transitions on the right multiply by $b$. Since the annihilators stabilize in a finite module, every compatible sequence on the right vanishes. The limit on the left is $\Hom(U,X)$ by completeness and closedness of $b^r\Hom(U,X)$, as in Lemma~\ref{lem:tower}. This proves \eqref{eq:limit} for one element. Iterating and commuting inverse limits proves the general case.

Given a transformation $\alpha$ of degree $j$ on $P_R$, the compatible maps $\alpha_{X(\mathbf r)}i_{\mathbf r}$ define a unique $\alpha_X:X\to X[2j]$ by \eqref{eq:limit}. Composing with all $i_{\mathbf r}[2j]$ proves naturality and compatibility with suspension. For $X\in P_R$ naturality of the given transformation for $i_{\mathbf r}$ shows that we recover its original component. The same argument gives uniqueness, and restriction preserves shifted composition.
\end{proof}

\subsection{Eisenbud operators and finite generation}

Return to the complete intersection $R$ and let $C=R[t_1,\ldots,t_c]$, with $t_i$ of degree one. Consider the homomorphism
\begin{equation}\label{eq:operators}
                           C\longrightarrow\Ze(D_R)
\end{equation}
of cohomology operators due to Eisenbud \cite[\S1]{Eis}. For the derived and singularity categories see Burke--Walker \cite[\S4.1]{BW}. We give the construction because a presentation can cease to be minimal after localization. We compute the supports below using this action. Its explicit calculation at local residue fields will suffice, independently of the choice of operators in Section~\ref{sec:operators}.

Use bounded-above free resolutions of finite rank in each degree. Lift the graded modules and differentials to $A$ and write $\widetilde d^2=\sum_i f_i\widetilde t_i$. Comparing the two expressions for $\widetilde d^3$ shows that the reductions $t_i$ are chain maps to the second shift. Indeed all relations among the $f_i$ are Koszul, so the coefficients of a relation belong to $(f)$.

Lift a degree-zero chain map $h$ between resolutions and write $\widetilde d'\widetilde h-\widetilde h\widetilde d=\sum_i f_i u_i$. Apply $\widetilde d'$ on the left and $\widetilde d$ on the right and add. We find that $t_i'h-ht_i$ is nullhomotopic with homotopy $\bar u_i$. This proves naturality and, by taking $h$ to be the identity, independence of the lifts. A shift changes the sign of the differential and leaves its square unchanged. Naturality descends through the morphisms inverted in the Verdier quotient. Localizing the lifts computes the localized operators. For a change of equations $f'=Uf$ with $U$ invertible, comparing the two expressions for the square gives $t=U^t t'$ up to homotopy in column notation.

\begin{lemma}\label{lem:gfinite}
For any $X,Y\in D_R$ the graded module
\[
                 H(X,Y)=\bigoplus_{j\ge0}\Hom_{D_R}(X,Y[2j])
\]
is finite over $C$. If $G$ is a strong generator of $D_R$ and $D$ denotes the image of $\Ze(D_R)$ in $H(G,G)$, then $D$ is a commutative finite $C$-algebra and $\Gam=D_{\red}$.
\end{lemma}
\begin{proof}
Take maximal Cohen--Macaulay representatives of $X,Y$. Ordinary Ext agrees with shifted stable Hom in positive degrees, and ordinary Hom surjects onto stable Hom in degree zero. These maps are induced by the quotient and commute with the operators. Gulliksen's finite generation theorem \cite{GulOp} applies since $A$ is regular. For the comparison of operators see Avramov--Sun \cite{AS}, Avramov \cite[Theorem~9.1.4, Construction~9.1.5 and Proposition~9.1.6]{Avr} and the discussion before \cite[Corollary~3.18]{BW}. A simultaneous change of sign of the operators does not affect finiteness. Taking the even summand and passing to the stable quotient proves the first assertion.

Aihara--Takahashi \cite[Corollary~5.3]{AT} give a strong generator $G$. The image $D$ is a $C$-submodule of $H(G,G)$, hence finite. Nilpotence of the evaluation kernel is due to Linckelmann \cite[Proposition~2.9]{Lin}, cf.\ Krause--Ye \cite[Remarks~2.2(iv)]{KY}. Indeed if two homogeneous transformations vanish on $U$ and $W$ respectively in a triangle $U\to V\to W\to U[1]$, their product vanishes on $V$. The second transformation on $V$ factors through a shift of $U$, and the first kills this factor, as in Lemma~\ref{lem:transfer}. Choose a uniform bound $m$ on the number of successive factors made from sums, shifts and summands of $G$. A product of $m$ transformations vanishing on $G$ then vanishes on every object by induction. Applying Lemma~\ref{lem:extend} gives $\Gam=D_{\red}$.
\end{proof}

\subsection{The cone at a singular prime}

Fix $\p\in\Spec R$. Write $\rfr$ for its inverse image in $A$ and put $K=\kappa(\p)$, $H=R_\p$, $A'=A_{\rfr}$. We use cohomological degrees in Ext, so a degree-one operator of $C$ acts in degree two.

\subsubsection{Minimal equations after localization}
We first compute the embedding codimension of $H$. We have
\begin{equation}\label{eq:rank}
 r=\rank_K(J\bmod\p)
      =\dim_K\operatorname{span}([f_1],\ldots,[f_c])
                 \ \text{in }\rfr A'/\rfr^2 A',
 \qquad \ecodim H=c-r .
\end{equation}
Indeed the Leibniz rule defines a gradient map $\rfr A'/\rfr^2 A'\to K^n$. To show it is injective, lift a system of parameters $u_1,\ldots,u_s$ of $A/\rfr$. This ring is finite over $k[[u_1,\ldots,u_s]]$, by successively expanding in the parameters with coefficients in lifts of a basis modulo $(u)$. The map from this power series ring is injective by dimension.

For each $x_i$ take its separable minimal polynomial over $\Frac k[[u]]$ and clear denominators. The resulting relation belongs to $\rfr$. Modulo the span of the $du_j$ its gradient is the class of a scalar multiple of $dx_i$ with nonzero coefficient, by separability. Thus the gradient map has rank at least $n-s=\operatorname{ht}\rfr$, the dimension of its source. Quotienting $A'$ by the regular sequence $f$ lowers the embedding dimension by $r$ and the dimension by $c$, proving \eqref{eq:rank}. In particular $\Sing R=\Spec (A_f)_{\red}$.

Suppose $\p$ is singular. Lift row operations over $K$ to a change of generators over $A'$ of the form
\[
        f'=Uf=(h_1,\ldots,h_r,g_1,\ldots,g_a)^t,\qquad a=c-r>0,
\]
where the $h_i$ extend to a regular system of parameters $h_1,\ldots,h_r,y_1,\ldots,y_e$ and the $g_l$ lie in the square of the maximal ideal. Modulo the $h_i$ the $g_l$ give a minimal complete intersection presentation of $H$. Write
\[
 g_l=\sum_i y_i b_{li}+\sum_{j=1}^r h_j a_{lj},
       \qquad b_{li}=\sum_m b_{lim} y_m,\qquad a_{lj}\in\rfr A'.
\]
We can do this by putting every quadratic monomial involving an $h_j$ into the second sum.

\begin{lemma}\label{lem:res}
On the residue field $K$ in the bounded derived category of $H$, the operators for $f'$ act by
\[
                 (0,\ldots,0,\theta_1,\ldots,\theta_a),
\]
where the $\theta_l$ generate a polynomial subalgebra $U_K$ of $E=\Ext_H^*(K,K)$. In particular the map $K[t_1,\ldots,t_c]\to U_K$ has kernel generated by the entries of $J^t t$ reduced at $\p$. This identifies $U_K$ with $L\otimes_{A_f} K$.
\end{lemma}
\begin{proof}
We compute on a resolution to identify the variables of Sj\"odin's presentation \cite[Theorem~5]{Sj}, cf.\ \cite[\S8.2]{AV}. Over $H$ take the Tate resolution
\[
    F=\bigwedge_H(\epsilon_1,\ldots,\epsilon_e)
        \otimes_H\Gamma_H(w_1,\ldots,w_a),\qquad
    d=\sum_i y_i\iota_i+\sum_{l,i} b_{li} E_i\delta_l .
\]
Here $|\epsilon_i|=-1$, $|w_l|=-2$, $E_i$ is exterior multiplication by $\epsilon_i$, $\iota_i$ is contraction and $\delta_l$ lowers the $l$th divided exponent by one. We reduce the coefficients to $H$.

For exactness tensor the Koszul resolutions on $y$ and on $g$ over $A'/(h)$. Subtracting $\sum_i b_{li}\epsilon_i$ from the generator with differential $g_l$ gives a cycle. The two augmentations identify the homology of the Koszul complex on $y$ over $H$ with the exterior algebra over $K$ on these $a$ classes. Filter by divided-power degree as in Lemma~\ref{lem:trace}. After taking Koszul homology, each one-variable factor splits as $K$ and contractible pairs, and the filtration is finite in each total degree. Since the entries of $d$ belong to the maximal ideal, the resolution is minimal.

Lift the differential by the same formula over $A'$. The exterior relations give
\[
       \widetilde d^2
           =\sum_l g_l\delta_l-\sum_j h_j\Big(\sum_l a_{lj}\delta_l\Big).
\]
The coefficients of $h_j$ vanish after composition with the augmentation to $K$ since the $a_{lj}$ belong to the maximal ideal. For $g_l$ the class is $\theta_l=[\delta_l]$. Products of the lowering maps followed by augmentation are dual to the divided monomials, hence independent. This proves polynomiality.

By injectivity of the gradient map, the image of $J$ over $K$ consists of the evaluations of the $[f_i]$ against linear functionals on $\rfr A'/\rfr^2 A'$. In the new coordinates it is the span of the first $r$ basis vectors. Under $t=U^t t'$ the forms in $t^tJ$ become those in $(t')^t UJ$, which generate exactly the ideal of the first $r$ variables. This gives the kernel and the identification with the fibre of $L$.
\end{proof}

\subsubsection{Even central classes}
Write $\widehat E=\bigoplus_{d\in\Z}\Hom_{\Dsg(H)}(K,K[d])$. Let $Z_+(\widehat E)$ consist of the nonnegative even elements commuting with all homogeneous elements of $\widehat E$, with degrees halved. In particular we require commutation with odd elements as well.

\begin{lemma}\label{lem:character}
There is an isomorphism of graded $K$-algebras
\[
             Z_+(\widehat E)_{\red}\ \simeq\ U_K
\]
taking each $\theta_l$ to itself.
\end{lemma}
\begin{proof}
We first identify $E$ over the particular subalgebra $U_K$. On the Tate resolution the degree-one endomorphisms
\[
                   D_i=\iota_i-\sum_{l,m} b_{lim} E_m\delta_l
\]
are cycles by $dD_i+D_id=0$. They commute with the lowering maps and satisfy
\[
           D_iD_j+D_jD_i=-\sum_l(b_{lij}+b_{lji})\delta_l .
\]
These relations present $E$ as a Clifford algebra over $U_K$, with the coefficients on the right read in $K$. Indeed, compose the ordered square-free products of the $D_i$ and monomials in the lowering maps with augmentation. Their pairing with the exterior and divided-power basis is triangular in each total degree. The term using only contractions gives the dual basis up to sign. A term using exterior multiplication must have shorter exterior input and higher divided-power input to survive augmentation. This gives a basis of $\Hom_H(F,K)$ and identifies the central polynomial generators.

The finite-component quotient of the endomorphism complex identifies the product in $\widehat E$ with stable cohomology multiplication \cite[\S1.3]{AV}, \cite[Theorem~3.13(2) and Proposition~4.1]{CW}. For $a\ge2$ Avramov--Veliche \cite[Proposition~8.5]{AV} give a retraction $\widehat E\to E$ with square-zero kernel. For $a=1$ they give $\widehat E=E[\theta_1^{-1}]$ \cite[Proposition~8.4]{AV}. Indeed the lowering map is invertible in the tail of the resolution, so its cone is perfect. Since $\RHom_H(K,H)\simeq K[-\dim H]$, the ordinary comparison is an isomorphism in high degrees by Chen--Wang \cite[Theorem~4.3]{CW}. Freeness over $U_K$ then gives injectivity before localization.

In both cases we have mapped the stable central classes, with nilpotent kernel, to even central elements of a Clifford algebra over $U_K$ or, for $a=1$, over $K[\theta_1^{\pm1}]$. Pass to the fraction field of $U_K$. The ideal generated by the radical of the symmetric form is nilpotent since radical vectors anticommute with every vector and square to zero. Choose an orthogonal basis in the nondegenerate quotient. An even basis monomial commutes with a basis vector outside it. Its commutator with a basis vector occurring in it is a nonzero scalar times the monomial with that vector deleted. For a fixed vector the resulting monomials are independent. Hence every even central element is a scalar modulo this nilpotent ideal.

We recover the scalar by taking the trace of left multiplication in the full Clifford algebra and dividing by $2^e$. Indeed the algebra has rank $2^e$ and a nilpotent has trace zero. The scalar description makes this prescription multiplicative on central elements. In the original homogeneous free basis every diagonal entry has the degree of the given homogeneous element. The normalized trace therefore lies in $U_K$ and has the required degree, since even in the Laurent case we use only nonnegative degrees. If the scalar is zero, freeness gives nilpotence before passage to the fraction field. A square-zero kernel preserves this implication. Finally the $\theta_l$ are central in $\widehat E$ because they act by natural transformations. The map is thus surjective with kernel the nilradical.
\end{proof}

\subsection{From the residue field to the global centre}

Choose a strong generator $G$ and write $D$ for the image algebra of Lemma~\ref{lem:gfinite}. We use $D_\p=D\otimes_R R_\p$ for $\p\in\Spec R$. To pass from the calculation at $\p$ to the whole centre, we must show that evaluation on the local residue field detects every prime of this algebra over $\p$.

Localization gives
\begin{equation}\label{eq:localization}
     \Hom_{D_R}(X,Y)_\p
                 \ \simeq\ \Hom_{\Dsg(R_\p)}(X_\p,Y_\p).
\end{equation}
For maximal Cohen--Macaulay representatives, ordinary Hom commutes with localization. So does its submodule of maps through finite free modules, the image of $\Hom_R(X,R)\otimes_R Y$. Moreover every finite module over $R_\p$ lifts by a finite presentation. Buchweitz's equivalence on both sides gives \eqref{eq:localization} and essential surjectivity, cf.\ Matsui \cite[Lemma~4.12]{Mats}. Thus each transformation in $\Ze(D_R)$ acts on the localized category. Naturality on fractions makes its value independent of the chosen lift of an object under the given identification. If $\p$ is regular, localization of $H(G,G)$ gives $D_\p=0$.

At a singular prime $\p$ evaluate the localized transformation on $K=\kappa(\p)$. Shift compatibility gives central elements of $\widehat E$. The map to $U_K$ of Lemma~\ref{lem:character} kills the nilpotent kernel of evaluation on $G$. Since $R\setminus\p$ acts by units on $K$, we obtain
\begin{equation}\label{eq:gamma}
              \gamma_\p:D_\p\longrightarrow U_K .
\end{equation}
This map is surjective by Lemma~\ref{lem:res}. The composite
\[
            C_\p\longrightarrow D_\p\xrightarrow{\gamma_\p}U_K
\]
is the quotient by $\p C_\p$ and the linear forms in $J^t t$.

\begin{lemma}\label{lem:fibre}
Every prime of $D$ above $\p$ contains the contraction of $\ker\gamma_\p$. In particular the quotient map in \eqref{eq:gamma} identifies the reduction of $D\otimes_R K$ with $U_K$.
\end{lemma}
\begin{proof}
Let $\q$ be any prime of $D$ above $\p$, possibly nonhomogeneous. Choose generators $a_1,\ldots,a_l$ of $\p$ and put
\[
 G_i=G\otimes_R K_R(a_1,\ldots,a_i),\qquad
                         H_i=H(G,G_i),\qquad G_0=G .
\]
Let $D$ act on $H_i$ by precomposition. The module $H_i$ is finite over $C$, hence over $D$. The inclusion $D\subseteq H_0$ gives $(H_0)_\q\ne0$. The cone triangles induce injections of $D$-modules
\[
                  H_{i-1}/a_iH_{i-1}\ \lhook\joinrel\longrightarrow\ H_i .
\]
The injections hold in each degree. Thus they are injections of the underlying ungraded modules, which we can localize at $\q$. Since every $a_i$ maps into $\q$, repeated application of Nakayama's lemma gives $(H_l)_\q\ne0$.

The kernel of \eqref{eq:gamma} is homogeneous. Write a homogeneous element of it as $\alpha_G/s$ with $\alpha\in\Ze(D_R)$ homogeneous and $s\in R\setminus\p$. Lemma~\ref{lem:character} says that the localized transformation acts nilpotently on $K$. The objects on which a fixed homogeneous transformation acts nilpotently form a thick subcategory by the triangle factorization in Lemma~\ref{lem:gfinite}. Since the localized Koszul complex gives finite-length cohomology, $(G_l)_\p\in\gen{K}$. Thus some power of $\alpha$ vanishes on $(G_l)_\p$.

Naturality identifies precomposition by this power on $(H_l)_\p$ with postcomposition by its zero value on $(G_l)_\p$. Hence $\alpha_G$ acts nilpotently on the nonzero module $(H_l)_\q$, forcing $\alpha_G\in\q$. This proves the first assertion on homogeneous elements and so on the whole kernel. The primes of the fibre are the primes of $D_\p$ containing $\p D_\p$. Since $U_K$ is reduced, the kernel modulo $\p D_\p$ is precisely the nilradical of the fibre.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:subintegral}]
Lemma~\ref{lem:extend} gives the restriction isomorphism, and Lemma~\ref{lem:gfinite} proves finiteness of $C\to D_{\red}=\Gam$. Its image on spectra is $V(I_c(J),J^t t)\subseteq\Spec C$. Indeed over regular primes both spaces are empty. Over each singular prime Lemmas~\ref{lem:res} and~\ref{lem:fibre} identify the reduced fibre with
\[
              \Spec U_K=\Spec\big(K[t_1,\ldots,t_c]/(J^t t)\big)
\]
by the given map from $C$. Killing nilpotents in $D$ before taking a fibre does not change its reduction. Since $\Gam$ is reduced, the kernel in $C$ is the radical of the ideal defining $L$. On every reduced fibre over $\Spec R$ the resulting finite inclusion $L_{\red}\to\Gam$ induces an isomorphism. This gives a bijection on points with unchanged residue fields, since a point has the same residue field in the fibre and the total space.
\end{proof}

\subsection{Projectivization and seminormalization}
\begin{proof}[Proof of Corollary~\ref{cor:semigeometry}]
Start with the intrinsic diagram
\[
        \Spec\Gam\longrightarrow\Spec\Gam_0,
       \qquad \Proj\Gam\longrightarrow\Spec\Gam_0 .
\]
The degree-zero inclusion $(A_f)_{\red}\to\Gam_0$ is finite subintegral. Indeed $\Gam$ is finite over $L_{\red}$, and the reduced fibre of $\Gam$ at any singular prime is the graded polynomial algebra of Lemma~\ref{lem:fibre}. Its component of degree zero is the residue field. Reduction commutes with taking degree zero for nonnegatively graded commutative algebras.

The map $\Proj\Gam\to(\Sigma_R)_{\red}$ is finite subintegral as well. The opens defined by the $t_i$ cover $\Proj\Gam$ since $\Gam/(t)\Gam$ is bounded above by module finiteness. On the chart where $t_i$ is invertible the rings are the degree-zero parts of the localizations. Equivalently we may set $t_i=1$ in the graded rings since each localization is Laurent polynomial over its degree-zero part. This is a base change of the finite subintegral map. Such a base change remains finite and bijective on points with unchanged residue fields, since each original fibre is Artinian local with residue field the base field of that fibre. The chart rings here are reduced. Trivializing by $t_i$ identifies $\OO_{\Proj\Gam}(1)$ with the pullback of $\OO_{\Sigma_R}(1)$.

A finite subintegral map is a universal homeomorphism inducing isomorphisms on residue fields. It becomes an isomorphism on seminormalizations \cite[Tag \texttt{0EUS}, parts (3)--(4)]{Stacks}. Functoriality gives the whole diagram with its line bundle. To compute the reduced fibre of $\Proj\Gam$ over $\Spec\Gam_0$ we may first reduce the fibre over $\Spec A_f$, since the degree-zero fibre algebra is Artinian local with unchanged residue field. By Lemma~\ref{lem:fibre} and \eqref{eq:rank} we obtain the polarized projective space of dimension $\ecodim R_\p-1$.
\end{proof}

\begin{corollary}\label{cor:loc}
A triangle equivalence $D_R\simeq D_S$ between singularity categories of complete local complete intersections induces a homeomorphism between their singular loci. At corresponding singular primes $\p,\p'$ it induces a triangle equivalence $\Dsg(R_\p)\simeq\Dsg(S_{\p'})$.
\end{corollary}
\begin{proof}
For regular rings both loci are empty. Otherwise Theorem~\ref{thm:subintegral} in degree zero gives the homeomorphism. Set $Z_0=\Ze(D_R)_0$. Its localization at $R\setminus\p$ is local since its reduction is finite subintegral over the local ring of $\Sing R$ at $\p$. Thus localization of morphisms at the unique prime of $Z_0$ above $\p$ agrees with localization over $R$ at $\p$, giving $\Dsg(R_\p)$ by \eqref{eq:localization}.

Its distinguished triangles are precisely the triangles isomorphic to localized triangles. To see this, represent a first arrow by a fraction, absorb the denominator into an automorphism of the source and complete the numerator to a triangle before localizing. The given equivalence transports the action of the centre and therefore induces the required triangle equivalence.
\end{proof}

\section{Supports and the action on the space of directions}\label{sec:support}

Let $R$ have embedding codimension $c\ge1$ as in Section~\ref{sec:centres}. Avramov--Buchweitz \cite{AB} study support over a local complete intersection using cohomology operators. Burke--Walker \cite[Theorem~3.2 and \S8]{BW} interpret the operators and the support on the hypersurface of Section~\ref{sec:geometry}. For support defined by a central action see Benson--Iyengar--Krause \cite{BIK}, and for reconstruction from classifying support data see Matsui \cite[Theorem~2.13]{Mats}. We will recover the support of each object of $P_R$ using the intrinsic action of its graded centre.

For $X\in D_R$ define
\[
        \sigma(X)=V_+\big(\Ann_{\Ze(D_R)}\id_X\big)
                               \subseteq\Proj\Gam .
\]
The annihilator consists of transformations with zero component on $X$. We identify the underlying spaces before and after reduction. For $X\in P_R$ the definition uses only $P_R$ by Lemma~\ref{lem:extend}.

\begin{proposition}\label{prop:support}
Under $|\Proj\Gam|\cong|\Sigma_R|$, the closed set $\sigma(X)$ is the stable support of $X$ in the sense of Burke--Walker. The assignment $\mathcal I\mapsto\bigcup_{X\in\mathcal I}\sigma(X)$ identifies the lattice of thick subcategories of $D_R$ with the lattice of specialization-closed subsets of $\Proj\Gam$. The subcategory $P_R$ corresponds to the closed fibre.
\end{proposition}
\begin{proof}
The image of $\sigma(X)$ in $\Proj C$ is the vanishing set of the contraction of its defining ideal, by finiteness after reduction and lying over on the charts of the $t_i$. Since radicals commute with contraction, it suffices to compute the annihilator of $\id_X$ in $C$. By precomposition this is the annihilator of all nonnegative shifted endomorphisms, in both parities. In high degrees they agree with ordinary Ext for a finite maximal Cohen--Macaulay representative of $X$. Inverting any $t_i$ removes the discrepancy in low degrees. We obtain precisely the stable support of Burke--Walker \cite[Definition~3.21]{BW}.

Recall the associated hypersurface
\[
                       Y=V\Big(\sum_i t_i f_i\Big)\subset\PP_A^{c-1}.
\]
Its singular locus is $|\Sigma_R|$. Indeed the gradient injection in the proof of \eqref{eq:rank} extends to the primes of each polynomial chart. Supplement minimal generators of the maximal ideal of the local base by lifts of minimal generators of the maximal ideal of the local polynomial fibre. The latter have independent gradients in the fibre variables by the ordinary Jacobian criterion in characteristic zero. All these gradients are therefore independent, and the chosen elements generate the maximal ideal. The hypersurface equation lies in its square precisely where the equation and all partials vanish. On the chart $t_l=1$ the fibre derivatives give $f_i=0$ for $i\ne l$, the equation gives $f_l=0$ and the base derivatives give $J^t t=0$.

Now apply Proposition~\ref{prop:lattice}, also for $c=1$ when $Y=\Spec R$. Since $A$ is regular noetherian of finite dimension, Burke--Walker \cite[Corollary~3.20 and \S8.1]{BW} identify the support just computed with Stevenson's support under \eqref{eq:orlov}. Finally $\m_R$ kills $k$, and Lemmas~\ref{lem:res} and~\ref{lem:character} show that all $c$ polynomial directions survive on $k$. Hence $\sigma(k)$ is the entire closed fibre.
\end{proof}

\begin{corollary}\label{cor:proj}
A triangle equivalence $P_R\simeq P_S$ for two singular complete local complete intersections identifies the closed fibres by a projective semilinear isomorphism carrying the supports of objects to the supports of their images. For a $k$-linear equivalence this isomorphism is projective linear. The equivalence also induces an order isomorphism between the lattices of thick subcategories of the two whole singularity categories.
\end{corollary}
\begin{proof}
Using its iterated shift isomorphisms, the equivalence identifies the graded centres and the ideals of transformations vanishing on specified objects. By Theorem~\ref{thm:subintegral} each reduced degree-zero ring is local with residue field $k$. By Lemma~\ref{lem:fibre} the reductions of the graded fibres at the closed points are polynomial rings on generators of degree one. The degree-one isomorphism is semilinear over the isomorphism of residue fields. Apply $\Proj$ to the inverse of the transport of transformations so that points go in the direction of the equivalence. The annihilators of Proposition~\ref{prop:support} then give the assertion on supports.

Transporting specialization-closed subsets along the homeomorphism of projective spectra gives the order isomorphism for the whole categories.
\end{proof}

\subsection{What the reduced centre distinguishes}
\begin{example}\label{ex:squares}
Return to $R=k[[s,x,y]]/(x^2,y^2)$ from Example~\ref{ex:sharp}. Here $A_f=R/(xy)$ and
\[
          L=A_f[t_1,t_2]/(xt_1,yt_2),\qquad L_{\red}=k[[s]][t_1,t_2].
\]
Since $L_{\red}$ is normal, \eqref{eq:gradedmain} is an isomorphism. Indeed the reduced finite subintegral extension has a unique minimal prime, so it is a domain, and its fraction field is unchanged. Thus the reduced even centre gives $\PP^1_{k[[s]]}$ with its polarization. The original scheme $\Sigma_R$ has ring $k[[s,y]][t_2]/(y^2,yt_2)$ on the chart $t_1=1$, with a nilpotent supported along $t_2=0$. The chart $t_2=1$ has the corresponding nilpotent in the other direction.
\end{example}

For comparison with Section~\ref{sec:excess}, allow $m\ge1$ parameters and put
\[
 R=k[[s_1,\ldots,s_m,x,y]]/(x^2,y^2),\qquad K=\operatorname{Frac}k[[s]].
\]
Here $s=(s_1,\ldots,s_m)$. The ring has dimension $m$, embedding codimension two and is nonreduced at every point. At the generic point of its reduction both rows of $J$ vanish over the residue field. In the notation of Section~\ref{sec:excess} we have
\[
 A=R/(xy),\qquad T=R/(x)\oplus R/(y).
\]
Their ranks over $k[[s]]$ are three and four. The $m$ parameter columns in \eqref{eq:en} give exterior factors of total degree one and differential zero. For the contribution from $B=K[x,y]/(x^2,y^2)$ set
\[
 a(j)=\begin{cases}j+3&j\ge0,\\2-j&j<0.\end{cases}
\]
Then
\[
 \dim_K(H^i_\Delta\otimes_{k[[s]]}K)=
                \sum_{p=0}^m\binom mp\,a(i-p).
\]
Indeed apply the cone calculation in dimension zero to $B$. For the dual numbers the chain and cochain complexes alternate zero with multiplication by twice the variable. Both homology and cohomology have dimension two in degree zero and one at every positive index. The tensor product for the two variables has dimension $j+3$ at index $j>0$. In degree zero the evaluation map on $B$ is multiplication by $4xy$, with kernel and cokernel of dimension three. For $j<-1$ we get ordinary homology at $-j-1$. This gives $a(j)$ and proves the formula after adding the exterior factors. For $m=1$ the dimensions over $K$ in degrees zero and two are therefore $6$ and $9$ respectively.

\begin{example}\label{ex:jump}
Can the closed-point category distinguish one direction in the closed fibre by the geometry at a nonclosed prime? Take
\[
             R=k[[s,x,y]]/(x^2,y^2-sx).
\]
Modulo $x^2$ we have $(y^2-sx)(y^2+sx)=y^4$, a nonzerodivisor. The two equations therefore form a regular sequence. The reduction is $k[[s]]$. Both points are singular, since the Jacobian has rank one at the generic point and zero at the closed point. Modulo $(x,y)$ the only nonzero entry of $J$ is $-s$ in the second row. Hence
\begin{equation}\label{eq:jump}
                   L_{\red}=k[[s]][t_1,t_2]/(s t_2).
\end{equation}
Indeed $x,y$ are nilpotent and the indicated quotient is reduced.

To see that \eqref{eq:gradedmain} is again an isomorphism, express \eqref{eq:jump} as the fibre product of $k[[s]][t_1]$ and $k[t_1,t_2]$ over $k[t_1]$ by setting $s$ and $t_2$ respectively to zero. In any finite reduced subintegral extension the induced extensions on the two reduced components are finite birational and hence trivial by normality. Reducedness embeds the extension into the product of its two component rings. The components of each element agree on the intersection, since each point there has a unique lift with unchanged residue field and the intersection is reduced. Thus the element belongs to the fibre product.

This gives $\Gam=L_{\red}$. Its projective spectrum consists of $\Spec k[[s]]$ and $\PP^1_k$ meeting at $[1:0]$. The point $[1:0]$ is the unique closed direction in the closure of the fibre over the generic point of $\Spec\Gam_0$. Every triangle autoequivalence of $P_R$ therefore fixes it.
\end{example}

\begin{example}\label{ex:conjugate}
For an isolated singularity $A_f$ is Artinian and all entries of $J$ lie in the maximal ideal. Thus $L_{\red}=k[t_1,\ldots,t_c]$, and normality gives $\Gam=L_{\red}$. Thus all isolated complete intersections of the same embedding codimension have isomorphic reduced even centres.

The semilinearity in Corollary~\ref{cor:proj} is necessary even in this case. Take
\[
 R_z=k[[x_1,x_2,x_3,x_4]]/
       \left(\sum_i x_i^2,\ x_2^2+2x_3^2+zx_4^2\right),
                             \qquad z=2\sqrt{-1}.
\]
The first quadric is irreducible by its rank and the second is independent of it, so the pair is regular. The four coefficients $0,1,2,z$ of the second quadric are distinct. Dependence of the two gradients forces at most one coordinate to be nonzero, and then the first equation forces all to vanish. Thus the singularity is isolated.

Transport by coefficient conjugation $R_z\to R_{\bar z}$ gives an additive triangle equivalence of the singularity categories preserving their closed-point subcategories. Conjugating the lifted differentials in \eqref{eq:operators} identifies the operators in these ordered presentations and conjugates the coefficients. The resulting map of closed fibres is complex conjugation. It fixes $0,1,\infty$ and moves $\sqrt{-1}$, so it is not projective linear over $\C$.

An isomorphism of complete local $\C$-algebras would identify the quadratic relation spaces of the associated graded rings, hence the pencils and their singular parameters up to projectivity. Write $q_0,q_1$ for the displayed quadrics. The singular parameters of $q_1-\lambda q_0$ are $0,1,2,z$. Their cross ratio in this order is $2(z-1)/z=2+i$, where $i=\sqrt{-1}$. Reordering gives
\[
                  2+i,\quad -1-i,\quad (2-i)/5,\quad
                 (-1+i)/2,\quad (3-i)/2,\quad (3+i)/5.
\]
None equals the conjugate value $2-i$. Thus $R_z$ and $R_{\bar z}$ are not isomorphic as complete local $\C$-algebras.
\end{example}

\subsection{Ranks of the quadratic terms}

Return to Theorem~\ref{thm:point}, so $b\ge2$. For a minimal presentation $f$ of $R$ write $f_j^{(2)}$ for the quadratic term of $f_j$. On the closed fibre of $\Sigma_R$ consider the function
\[
                 r_f([t])=\rank\Big(\sum_{j=1}^b t_j f_j^{(2)}\Big).
\]

\begin{proposition}\label{prop:ranks}
Let $a\ge2$. A dg embedding $\Pp_S\to\D_R$ induces a projective linear isomorphism of closed fibres preserving the functions $r_g,r_f$ for minimal presentations $g,f$ of $S,R$, respectively. In particular it identifies the reduced rank strata.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:point} the embedding gives a dg Morita equivalence onto $\Pp_R$, and the dimensions and embedding codimensions agree. The induced map of closed fibres is projective linear by Corollary~\ref{cor:proj}. Use the coordinates of \eqref{eq:operators} for both presentations. By Propositions~\ref{prop:lattice} and~\ref{prop:support}, the minimal thick subcategory supported at a closed point $p$ corresponds under \eqref{eq:orlov} to $\gen{k(p)}$. Its induced dg category is Morita equivalent to $\Pp_{B_p}$ by Lemma~\ref{lem:excision}.

Thus the completed hypersurfaces at corresponding points have dg Morita equivalent closed-point categories. They have the same dimension $n+b-2$, where $n$ is the common embedding dimension of $R,S$. Thus Bi \cite[Theorem~A]{Bi} gives formal contact equivalence without adding variables.

In \eqref{eq:completed} a parameter times an equation has order at least three. Thus the quadratic rank of this completed hypersurface is $r_f(p)$, and likewise for $g$. A formal change of variables and multiplication by a unit preserve the rank. Equality at closed points identifies the reduced locally closed rank strata over $\C$.
\end{proof}

\begin{corollary}\label{cor:diag}
Suppose that after a choice of coordinates the equations are diagonal quadrics
\[
                          f=\sum_{i=1}^n c_i x_i^2,\qquad c_i\in k^b .
\]
The image of the group of $k$-linear dg Morita autoequivalences of $\Pp_R$ in $\PGL_b(k)$ is precisely the stabilizer of the multiset of hyperplanes $V(c_i^t t)$ for $c_i\ne0$.
\end{corollary}
\begin{proof}
The rank at $[t]$ counts the nonzero entries $c_i^t t$. The rank-drop locus gives the union of the hyperplanes, and the drop at a general point of each gives its multiplicity. Proposition~\ref{prop:ranks} therefore gives one inclusion.

Conversely, let $T_0\in\GL_b(k)$ represent a projectivity preserving the multiset. With $U=T_0^t$ we can write
\[
                 Uc_i=d_i c_{\pi(i)},\qquad d_i\in k^\times
\]
for a permutation $\pi$ fixing the zero columns, if any. The substitution $\varphi(x_{\pi(i)})=\sqrt{d_i}\,x_i$ gives $\varphi(f)=Uf$ and descends to an automorphism of $R$. Extend scalars along this automorphism. Applying $\varphi$ to a lifted differential square $\widetilde d^2=f^t\widetilde t$ gives $f^t U^t\varphi(\widetilde t)$. Comparison with the target operators in \eqref{eq:operators} shows that the transported column of operators is $U^{-t}t$ in the target presentation, where $U^{-t}=(U^t)^{-1}$. By the annihilator description of support the map on points is $[t]\mapsto[U^t t]=[T_0t]$.
\end{proof}

For Example~\ref{ex:strata} the image consists of the projective monomial matrices. For a diagonal pencil with distinct singular parameters it is the projective stabilizer of their unordered set. For a net of quadrics whose determinant is a smooth quartic with trivial projective automorphism group, Proposition~\ref{prop:ranks} forces every dg Morita autoequivalence to act trivially on the parameter plane.

\subsection{Pencils with moving discriminant}\label{sec:pencils}

The rank function on a pencil records its singular members. What does their motion contribute to the absolute Jacobian? We end with two families in which the singular members vary independently after three have been fixed. Here $b$ denotes the number of parameters, either one or two. Both families have embedding codimension two. Put $N=3+b$ and denote the two quadrics below, in order, by $q_1,q_2$.
\[
 \begin{split}
  (\lambda_1,\lambda_2,\lambda_3)&=(0,1,2),\qquad
   \lambda_{3+i}=2+i+s_i\quad(1\le i\le b),\\
  R&=k[[s_1,\ldots,s_b,x_1,\ldots,x_N]]/
          \left(\sum_i x_i^2,\ \sum_i\lambda_i x_i^2\right).
 \end{split}
\]
The pairwise differences of the $\lambda_i$ are units. Eliminating the first two squares gives a finite free algebra of rank four over the power series ring in $s,x_3,\ldots,x_N$. Thus $R$ is a complete intersection of dimension $N+b-2$. In $A=A_f$ the minors in two $x$-columns kill every $x_ix_j$ for $i\ne j$. The first equation then kills every $x_i^3$. Hence the reduced singular locus is $x=0$, of dimension $b$, and $J$ has rank zero over its residue fields.

At the generic point of this singular locus let $K=\Frac k[[s_1,\ldots,s_b]]$. In the rest of the calculation we work after completion there. The transverse germ is the vertex of the cone over a smooth intersection of two quadrics over $K$, since dependence of the gradients forces at most one nonzero coordinate. The determinant of the pencil gives the unordered configuration of the $\lambda_i$ up to projective transformation. Once three ordered points have been normalized to $0,1,2$, the remaining $b$ coordinates are algebraically independent over $k$. Forgetting the ordering is finite. Thus the configurations have $b$ independent moduli even up to formal isomorphism of transverse germs over $K$, since such an isomorphism identifies their pencils of quadratic terms.

In the relative Tjurina module the relations $x_i(e_1+\lambda_i e_2)=0$ kill the mixed terms. The squares $x_i^2e_2$ satisfy exactly the three Vandermonde relations with rows $1,\lambda,\lambda^2$. Since the first three columns of this matrix are independent, the $b$ parameter columns $x_{3+i}^2 e_2$ of the absolute Jacobian form a basis in $x$-degree two. In particular no nonzero $K$-linear combination of the parameter derivatives $\partial_{s_i}$ lifts to a $k$-derivation of the transverse algebra. The absolute module $T=T_f$ has dimension $2+N$. The minors involving a parameter impose no further relations in $A$, whose dimensions in $x$-degrees zero to two are $1,N,N-2$.

For one moving point we thus get $\dim_K A=7$ and $\dim_K T=6$. The two corresponding Hochschild groups have dimensions $14$ and $12$. The table gives both cases after completion at the generic point, with the last two columns measuring the difference from $A$ and $T$.
\[
\begin{array}{@{}ccccc cc@{}}\toprule
 b&A&T&H^0_\Delta&H^2_\Delta&
     \text{excess in degree zero}&\text{excess in degree two}\\ \midrule
 1&7&6&14&12&7&6\\
 2&9&7&37&31&28&24\\ \bottomrule
\end{array}
\]

\subsubsection{The relative Koszul complex}

Use the graded transverse ring $B=K[x_1,\ldots,x_N]/(q_1,q_2)$, of dimension $e=N-2$. Its projective Koszul algebra $\K_0$ on $\PP^1_B$ has columns $2x_i(t_1+\lambda_i t_2)$. For each twist its hypercohomology modules have finite length at the vertex, so completion there has no effect. Write $M_j=\hyp^0(\K_0(j))$. The cone description of Section~\ref{sec:excess} gives
\[
 M_0=B/I_2(J_q),\qquad
 M_j=\Sym_B^j\coker J_q\quad(j\ge1).
\]
For $j\ge1$ the part of $M_j$ of $x$-degree zero has basis the $j+1$ monomials of degree $j$ in $t_1,t_2$. In $x$-degrees one and two we have the $N$ linear classes $x_i t_2^j$ and the squares $x_i^2t_2^j$ modulo the rows $1,\lambda,\ldots,\lambda^{j+1}$, respectively. These rows leave $\max(0,N-j-2)$ independent squares. Indeed the $t_1$-relation reduces each pure power of $x_i$ times a monomial in $t$ to this form. Mixed terms vanish, and the two equations give precisely the stated rows. Multiplying the first equation by $x_i$ kills $x_i^3$.

For $j=-1$ the last term of the upper \v Cech row is $B^N$ in total degree zero on the projective complex. Each pair of exterior indices gives two independent relations among $x_i e_h,x_h e_i$ from the rows $1,\lambda$. Thus $M_{-1}$ has basis $e_i,x_i e_i$, of $x$-degrees one and two, where $e_i$ denotes the corresponding exterior letter. In particular $(x)^2 M_{-1}=0$.

For $-1\le j\le e+1$ the only possible hypercohomology degrees of $\K_0(j)$ are $-1,0$. Indeed the two-row complex has free terms only in degrees $[-e-1,0]$, including at the end twists, and is exact off the vertex. Apply the depth argument of Section~\ref{sec:excess}. Duality gives
\begin{equation}\label{eq:relative}
 \hyp^{-1}(\K_0(j))=M_{e-j}^{\,*}
 \quad\text{with complementary $x$-degrees summing to four}.
\end{equation}
Here $*$ denotes the vector space dual, and multiplication by a polynomial acts by its transpose on the opposite groups. Give each relative Koszul letter $x$-degree one. The two quadrics give $B$ the graded canonical module $B(4-N)$. Duality on the projective line pairs complementary twists into $H^1(\OO(-2))=B$. Together with exterior multiplication on complementary Koszul terms it gives
\[
 \RHom_B(\RG\K_0(j),B(4-N)[e])
       \simeq\RG\K_0(e-j)(4)[-1].
\]
Indeed a monomial of degree $a\ge0$ on $\PP^1$ pairs with its inverse times $1/(t_1t_2)$ in $H^1(\OO(-a-2))$. This perfect pairing is compatible with multiplication by the $t_i$ and hence with the Koszul differentials. The complementary exterior lengths sum to $N$, giving the internal shift $N+4-N=4$ and the cohomological shift $1-N+e=-1$.

On a bounded complex with finite-length graded cohomology the left side takes the graded $K$-dual and reverses cohomological degree. Indeed Koszul adjunction replaces $B(4-N)[e]$ by $S(-N)[N]$ over $S=K[x_1,\ldots,x_N]$. In computing derived Hom from a complex supported at the origin we can replace the target by its local cohomology, since derived Hom to any localization at $x_i$ vanishes. The inverse monomials in the top \v Cech term identify its only cohomology, in degree zero, with the graded dual of $S$. Graded Hom into that dual computes vector space duality by adjunction. Both pairings are balanced for polynomial multiplication, giving \eqref{eq:relative} with the stated transpose action.

\subsubsection{The parameter columns}

For $j=1,2$ the last two columns of the table are the dimensions of $\hyp^{-2}(\K_f(j))$ by Section~\ref{sec:excess}. Filter the Koszul complex by the number $a$ of parameter letters. The first page has terms
\[
 \bigwedge^a K^b\otimes\hyp^q(\K_0(j-a))
 \quad\text{in degree }q-a.
\]
The twists lie in $[-1,e+1]$. The differential decreases $a$ by one and multiplies by $u_i=x_{3+i}^2t_2$. Giving the parameter letters $x$-degree two makes the differential homogeneous for the total $x$-degree.

For $b=1$ the only contribution in degree $-2$ is the kernel at $a=1,q=-1$. By \eqref{eq:relative} it has dimension
\[
 \dim M_{e-j+1}-\operatorname{rank}(u_1:M_{e-j}\to M_{e-j+1}).
\]
For $j=1$ the target has no square classes, so the rank is zero. For $j=2$ the selected square is nonzero, giving rank one. The two dimensions are $7$ and $6$.

For $b=2$ the positions $(a,q)=(1,-1),(2,0)$ contribute. At $(1,-1)$ the incoming map is dual to multiplication $M_{e-j+1}^{\oplus2}\to M_{e-j+2}$, which vanishes since the target has no square classes. The outgoing map is dual to $M_{e-j}\to M_{e-j+1}^{\oplus2}$. For $j=1$ it vanishes as well. For $j=2$ it has rank two. The two selected squares in $M_2$ are each nonzero by Vandermonde, and multiplying a linear form in $t$ evaluates it at two distinct roots up to nonzero constants. This leaves dimensions $18$ and $16$ respectively.

At $(2,0)$ the source is $M_{j-2}$ and the two components are multiplication by the $u_i$ up to sign. For $j=1$ the kernel is all of $M_{-1}$, of dimension ten. For $j=2$ it is the positive-degree part of $M_0$, of dimension eight. The only possible higher differential from either kernel goes to a subquotient of $\hyp^{-1}(\K_0(j))$. By \eqref{eq:relative} the latter has $x$-degrees at most four. Both kernels start in degree five after adding the parameter letters. The differential therefore vanishes. This gives $18+10=28$ and $16+8=24$.

The accompanying calculation \texttt{moving\_pencils.py} checks the four dimensions at rational tuples of distinct roots. It forms the absolute columns before specialization, eliminates the first two squares, computes the ranks in both rows and across the map of minors over $\mathbb Q$, and checks that successive maps compose to zero. The proof over $K$ uses no specialization of formal series.

With two moving points the categorical groups thus have dimensions $37$ and $31$ at the generic point by Proposition~\ref{prop:full}, while $A_f,T_f$ have dimensions $9$ and $7$. The proof of Theorem~\ref{thm:unmarked} recovers the pair before this base change. The maps in Proposition~\ref{extraction:linear} need only detect its two linear quotients at the closed point.

\medskip
\noindent\textbf{Disclosure.} I used ChatGPT and OpenAI Codex extensively to develop and revise the mathematical arguments, check references, write the computational tests and draft most of the exposition. I used Pharos for automated review of the proofs. The five Python scripts in the supplementary files check finite examples. The proofs in the paper are independent of these computations.

\end{document}